\documentclass[a4paper,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype,array,booktabs,enumitem,tikz}
\usepackage[hmargin=1.75cm,vmargin=2.5cm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=magenta,bookmarksnumbered=true]{hyperref}
\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\G}{\mathbb G}
\newcommand{\HH}{\mathbb H}
\newcommand{\K}{\mathbb K}
\newcommand{\Pol}{\mathcal O}
\newcommand{\Cu}{C_{\mathrm u}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\HI}{\operatorname{HopfIm}}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\qs}[1]{\mathbb S_{#1}}
\newcommand{\coll}[1]{\widetilde{#1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\fix}{\operatorname{fix}}
\newcommand{\mc}[1]{\mathcal M(#1)}
\newcommand{\Hs}[1]{\mathsf H_{#1}}
\newcommand{\Labab}{\vcenter{\hbox{\begin{tikzpicture}[x=0.31em,y=0.31em,line width=.4pt]
  \draw (0,0)--(0,2.1)--(2,2.1)--(2,0);
  \draw (1,0)--(1,1.3)--(3,1.3)--(3,0);
  \foreach \i in {0,1,2,3}{\fill (\i,0) circle (.52pt);}
\end{tikzpicture}}}}

\newcommand{\T}{\mathbb T}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\States}[1]{\mathcal S(\Cu(#1))}
\newcommand{\PP}[1]{\mathbb P_{#1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}

\makeatletter
\def\l@part{\@tocline{-1}{5pt plus1pt}{0pt}{}{\bfseries}}
\makeatother
\allowdisplaybreaks[1]
\title[Exotic quasi-subgroups and the ergodic theorem]{Exotic quasi-subgroups and the ergodic theorem\\for random walks on compact quantum groups}

\author{J.P.~McCarthy}
\address{Department of Mathematics\\Munster Technological University\\Cork\\Ireland}
\email{jp.mccarthy@mtu.ie}
\newcommand{\manuscriptdate}{13 December 2026}
\date{\manuscriptdate}

\hypersetup{pdftitle={Exotic quasi-subgroups and the ergodic theorem for random walks on compact quantum groups},pdfauthor={J.P. McCarthy},
  pdfsubject={Generation by convolution, measurement and convergence to Haar},
  pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1}
\begin{document}
\begin{abstract}
Do the classical permutations and any one genuinely quantum permutation
generate the quantum permutation group? For every $N\geq6$ there is a
truly quantum permutation which, together with the classical
permutations, generates by convolution a quasi-subgroup which strictly
contains the classical state space and is strictly contained in the
full state space of $S_N^+$. Its invariant state is non-Haar.
Conditioning this state on any generator $u_{ij}$ taking the value $1$
takes it outside the quasi-subgroup. For a quantum permutation group
an idempotent is Haar if and only if every such conditioning of positive
probability belongs to its quasi-subgroup.

On the universal algebra of a compact quantum group, the Hopf image
of the GNS representation of the invariant state of a quasi-subgroup
is the smallest quantum subgroup containing that quasi-subgroup.
Its state space is the smallest quasi-subgroup containing the original
quasi-subgroup and stable under wave-function collapse.

A random walk on a compact quantum group converges weak-$*$ to Haar
if and only if the driving state belongs to no proper quasi-subgroup
and no non-trivial classical quotient carries it to a point mass.
For an irreducible walk the projections in a cyclic partition have,
after cyclic relabelling, the coproduct of the point indicators on
the corresponding cyclic group. The group of limit states is described
for an arbitrary walk. ChatGPT developed the new arguments under the
author's research direction.
\end{abstract}
\maketitle
\begin{center}
\begin{minipage}{.95\linewidth}
\small\noindent\textbf{Verification status (\manuscriptdate).}
The new mathematical arguments were developed by ChatGPT under the
author's research direction. The manuscript awaits the author's complete
personal verification of the proofs and references before conventional publication.
The declaration at the end of the paper describes the development of the work.
\end{minipage}
\end{center}
\tableofcontents

\clearpage
\section*{Introduction}\label{sec:intro}

What is generated by the classical permutations and a single
non-classical quantum permutation $\varphi$? In \emph{A state-space
approach to quantum permutations} \cite[\S6.3, pp.~28--29]{state}
it was proposed to make $\varphi$ lazy, convolve on the left by
classical Haar and take Ces\`aro means. With $\varepsilon$ the
identity permutation and $\star$ denoting convolution, put
\[
  \phi:=w^*\text{-}\lim_{n\to\infty}
  \left[\frac1n\sum_{k=1}^n
    \left(h_{S_N}\star\frac{\varepsilon+\varphi}{2}\right)^{\star k}\right].
\]
Three possibilities were considered. This idempotent could be Haar on
$S_N^+$, Haar on a strictly intermediate quantum subgroup, or a non-Haar
idempotent. Maximality of $S_N$ in $S_N^+$ would rule out the second
possibility. What of the third?

In \emph{Analysis for idempotent states on quantum permutation groups}
\cite{analysis}, the states $\rho$ satisfying
$\rho\star\phi=\phi=\phi\star\rho$ form the quasi-subgroup $\qs{\phi}$.
For genuinely quantum $\varphi$, by \cite[Theorem~4.7 and (10)]{analysis},
\[
                      S_N\subsetneq\qs{\phi}\subseteq S_N^+,
\]
where $\qs{\phi}$ is generated by $h_{S_N}$ and $\varphi$.
These are state-space inclusions. Here $S_N^+$ denotes the state space
of $C(S_N^+)$ and $S_N$ consists of the states factoring through the
abelianisation $\pi_{\mathrm{ab}}\colon C(S_N^+)\twoheadrightarrow C(S_N)$.
These states are precisely the convex combinations of the evaluations
at ordinary permutations.

The averaging procedure in \cite{analysis} first forms the Ces\`aro
limit $\phi_\varphi$ of the convolution powers of $\varphi$, then takes
the Ces\`aro limit for $h_{S_N}\star\phi_\varphi$.
Lemma~\ref{lem:fixed} and the calculation following it show that this
gives the same $\phi$. Equality on the right for every genuinely quantum
$\varphi$ would imply the Maximality Conjecture of Banica and Bichon
\cite[Theorem~1.1 and Conjecture~12.1]{bb}.

\smallskip\noindent
\emph{The punctured cube.}
The third possibility occurs on six labels. Delete the vertex $111$
of the cube and put $X_3:=\{0,1\}^3\setminus\{111\}$. Take the seven
remaining vertices as an orthonormal basis $(\delta_x)_{x\in X_3}$
of $\ell^2(X_3)$.
Let $s_i$ change bit $i$, fixing the vertex which would otherwise
be sent to $111$. Each $s_i$ is an involution. Denoting also by $s_i$
the corresponding permutation matrix, put
\[
 P_i=\frac{1+s_i}{2},\qquad
 B(P_i)=\begin{pmatrix}P_i&1-P_i\\1-P_i&P_i\end{pmatrix}
 \qquad(1\leq i\leq3).
\]
Each $P_i$ is a projection. Thus the three blocks along the diagonal
give a $6\times6$ magic unitary. By universality there is a representation
$\pi_3\colon C(S_6^+)\to B(\ell^2(X_3))$ with
\[
       (\id\otimes\pi_3)u=\operatorname{diag}(B(P_1),B(P_2),B(P_3)).
\]
At the opposite vertex $o=000$ take the vector state
\[
                \varphi_3(f)=\langle\delta_o,\pi_3(f)\delta_o\rangle .
\]
Any two toggles commute on $\delta_o$. This can fail one step nearer
the puncture. For example $s_1s_2(001)=011$ whilst $s_2s_1(001)=101$.

Let $\phi_3$ be the invariant state of the quasi-subgroup generated by
$h_{S_6}$ and $\varphi_3$. For the number of fixed points
$\chi=\sum_{i=1}^6 u_{ii}$ the three sixth moments are
\[
             h_{S_6}(\chi^6)=203,\qquad
             \phi_3(\chi^6)=199,\qquad
             h_{S_6^+}(\chi^6)=132.
\]
Theorem~\ref{main:A} gives, for $N\geq2r\geq6$, a non-Haar idempotent
$\phi_r$ with $S_N\subsetneq\qs{\phi_r}\subsetneq S_N^+$.
The state $\varphi_r$ at the origin is mixed. Its truly quantum part
$\varphi_r^Q$, together with $h_{S_N}$, generates the same quasi-subgroup.
For the walk obtained by averaging the origin state on both sides,
Proposition~\ref{prop:loss} gives convergence of the ordinary powers,
\[
       \psi_r=h_{S_N}\star\varphi_r\star h_{S_N},\qquad
       \psi_r^{\star n}\xrightarrow{w^*}\phi_r .
\]

\smallskip\noindent\emph{Measurement and generation.}
Suppose that a permutation is chosen uniformly from a subgroup of
$S_N$. Whenever the event that it maps $j$ to $i$ has positive
probability, conditioning on this event leaves the distribution
supported on the subgroup. For $\phi_r$ each event $u_{ij}=1$
has probability $1/N$, yet \emph{every} such conditioning takes
$\phi_r$ outside $\qs{\phi_r}$ (Theorem~\ref{thm:all}).
Theorem~\ref{main:B} removes the group-like support hypothesis of
\cite[Theorem~2.23(ii)]{analysis}.

\newpage
Which quantum subgroup is generated by $S_N$ and $\varphi$?
By Theorem~\ref{main:C} its state space is the smallest quasi-subgroup
containing $h_{S_N}$ and $\varphi$ and stable under wave-function
collapse. The proposed proof of maximality in \cite{virtual}
awaits complete human verification. Assuming maximality, adjoining any genuinely
quantum permutation to $S_N$ generates $S_N^+$ as a quantum subgroup
(Corollary~\ref{cor:max}).

\smallskip\noindent
\emph{Random walks.}
How many shuffles are needed to mix a deck of $N$ cards?
A shuffle is a permutation. Independent shuffles with common law
$\nu$ give a random walk on $S_N$. If the deck is initially in order,
its law after $n$ shuffles is $\nu^{\star n}$. Haar probability
$h_{S_N}$ is the uniform law. Does $\nu^{\star n}$ converge to
$h_{S_N}$? If so, how quickly?
In the random transposition walk of Diaconis and Shahshahani
\cite[\S1, (1.1)]{DS1981}, two cards are chosen independently and
uniformly, with replacement. Distinct cards are interchanged.
If the same card is chosen twice the deck is left alone, so
$\nu(\{\varepsilon\})=1/N$.

Diaconis and Shahshahani \cite[\S3]{DS1981} used representation
theory to bound the total variation distance to uniformity.
The author proved the Diaconis--Shahshahani upper bound lemma for
finite quantum groups in \cite[Lemma~5.3.8]{McCarthy2017} and
\cite[Lemma~3.10]{McCarthy2019}.
Amaury Freslon \cite[Lemma~2.7]{Freslon2019} extended the lemma to
compact quantum groups of Kac type for states absolutely continuous
with respect to Haar. The bound is finite if the squared Hilbert--Schmidt
norms of the Fourier matrices of the power, weighted by the dimensions
of the irreducibles, are summable. Freslon studied cut-off on free
orthogonal and quantum permutation groups \cite[\S\S3--4]{Freslon2019}
as well as on free unitary groups, quantum reflection groups and
certain free wreath products \cite[\S\S3--4]{Freslon2018}.
For quantum random transpositions on $S_N^+$ with holding probability
$1/N$ he proved cut-off in $L^2$-operator norm
\cite[Proposition~4.7]{Freslon2019}. Freslon, Teyssier and Wang
\cite[\S3 and Theorem~4.4]{FTW2022} determined cut-off profiles for
quantum L\'evy processes and, in Fourier--Stieltjes norm, for this walk.

Here the question is qualitative. Do the ordinary convolution powers
converge weak-$*$ to Haar? If not, how do they behave?
For convergence to uniformity the shuffles of positive probability
must generate $S_N$. This is the irreducibility requirement.
For a probability measure
$\nu$ on a compact group $G$ and a closed subgroup $H\leq G$,
\[
       \nu(H)=1\quad\Longleftrightarrow\quad
       \nu\star h_H=h_H=h_H\star\nu.
\]
One implication is Haar invariance. For the other,
$(\nu\star h_H)(H)=\nu(H)$. Thus the support of $\nu$ generates
$G$ as a closed subgroup precisely when the only closed subgroup $H$
for which $h_H$ absorbs $\nu$ is $G$ itself.

On a compact quantum group the corresponding requirement for
irreducibility is that the driving
state $\varphi$ belong to no proper quasi-subgroup, equivalently
$\phi_\varphi=h$. Section~\ref{subsec:dual-S3} gives a reducible walk
on $\widehat{S_3}$ for which the Hopf image of the GNS representation
of the driving state is the whole quantum group.

There is a second obstruction to convergence to Haar. Suppose now
that the two cards must be distinct. The transpositions generate
$S_N$, yet each shuffle is odd. After $n$ shuffles the sign is
$(-1)^n$. The law on the two-element quotient alternates between
point masses, precluding convergence to uniformity. The holding
probability $1/N$ in \cite{DS1981} removes this obstruction.
By Theorem~\ref{thm:compact-ergodic}
an irreducible walk fails to converge to Haar precisely when its image
on some non-trivial classical quotient is a point mass. Equivalently,
$|\varphi(v)|=1$ for some non-trivial group-like unitary $v$.
The argument in Section~\ref{sec:peripheral} has its classical antecedent
in the proof of Kawada--It\^o \cite[Theorem~8]{ki}. For duals of
discrete groups this criterion is due to Freslon \cite[\S3.1]{Freslon2021}.

The finite ergodic theorem \cite[Theorem~4.6]{McCarthy2021} uses support
projections. Even the support of universal Haar can fail to be
group-like \cite[Corollary~2.20]{analysis}. Absorption allows any
algebra of continuous functions to be used. For an irreducible finite
walk, Theorem~4.4 of \cite{McCarthy2021} identifies a group-like
projection in a cyclic partition. Theorem~\ref{thm:cyclic-coproduct}
answers the question of \cite[\S4.3]{McCarthy2021} about the coproduct
of \emph{all} the projections. The analogue of leaving the deck
alone with positive probability is to give positive weight to the
counit. Section~\ref{sec:topologies} extends Zhang convergence
\cite[\S5.2]{McCarthy2021} to compact quantum groups with bounded counit.

For an arbitrary walk the weak-$*$ cluster states of the powers as
$n\to\infty$ form a compact group under convolution. Indeed this
intersection of closed tails is a group by results of Numakura and
Koch on compact monothetic semigroups
\cite[Theorems~3.1.1--3.1.2]{Paalman1964}.
Theorem~\ref{thm:asymptotic-group} describes its members by their
Fourier matrices, gives a sequence in the group tracking the powers
and identifies its Haar barycentre as $\phi_\varphi$. The identity
$e_\varphi$ of the group can differ both from $\phi_\varphi$ and
from the counit, even when the latter is bounded.

Finally, in answer to the question following
\cite[Corollary~5.14]{analysis}, the first classically random power
of a truly quantum permutation can be any prescribed power $m\geq2$,
already on four labels (Theorem~\ref{thm:all-classical-periods}).

\clearpage
\section*{Notation}\label{ss:notation}
\begingroup\small
\renewcommand{\arraystretch}{1.16}
\newcommand{\topic}[1]{\addlinespace[5pt]\multicolumn{2}{@{}l}{\emph{#1}}\\[2pt]}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.305\linewidth}>{\raggedright\arraybackslash}p{.663\linewidth}@{}}
\toprule
\textbf{Notation}&\textbf{Meaning}\\
\midrule
\topic{Algebras of functions and states}
$\Pol(\G),\,\Delta,\,\eps,\, S$ & Regular functions, coproduct, counit and antipode.\\
$\Cu(\G),\,C_{\mathrm r}(\G)$ & Universal and reduced completions of $\Pol(\G)$.\\
$\mathcal S(A),\ \rho\star\sigma$ & State space of $A$ and convolution $(\rho\otimes\sigma)\Delta$.\\
$\phi_{\mathbb S},\ \qs{\phi}$ & Invariant state of a Pal set and quasi-subgroup of an idempotent.\\
$\varphi,\ \phi,\ \phi_\varphi$ & State, idempotent state and Ces\`aro limit of the convolution powers of $\varphi$.\\
$\nu,\ \varphi_\nu$ & Classical probability measure and its associated state.\\
$\omega_\rho,\ p_\rho,\ \coll q\rho$ & Normal extension to $A^{**}$, its support, and conditioning by $q=1$.\\
$(\Hs\rho,\pi_\rho,\xi_\rho)$ & GNS space, representation and cyclic unit vector of $\rho$.\\
$[x]_\rho,\ N_\rho,\ I_\rho$ & Vector $\pi_\rho(x)\xi_\rho$, null left ideal and its intersection with $\Pol(\G)$.\\
$\ker\rho,\ \ker\pi_\rho$ & Linear kernel of $\rho$ and kernel of the GNS representation.\\
$M_U(\rho),\ \Fix M_U(\rho)$ & $(\id\otimes\rho)U$ and its space of fixed vectors.\\
\topic{Part I. Quantum permutations \quad Sections~\ref{sec:gen}--\ref{sec:completion}}
$C(\G)=\Cu(\G)$ & Universal completion in Part~I.\\
$\G=\mathcal S(C(\G))$ & Gelfand--Birkhoff convention for a quantum permutation group $\G\leq S_N^+$ in statements about states.\\
$\leq,\ \lneq$ & Subgroup inclusion and strict subgroup inclusion.\\
$\subseteq,\ \subsetneq$ & Inclusion and strict inclusion of sets of states.\\
$u,\ \pi_{\rm ab},\ \ev_\sigma$ & Fundamental magic unitary, abelianisation and evaluation at $\sigma\in S_N$.\\
$h_{S_N},\ h_{S_N^+}$ & Classical Haar and free Haar, respectively.\\
$p_\sigma,\ p_C,\ p_Q$ & Support of $\ev_\sigma$, sum of these supports and its complement.\\
$\Phi_d(\rho),\ \Phi(\rho)$ & Matrix for $U=u^{\otimes d}$ and the Birkhoff slice ($d=1$).\\
$\chi=\fix,\ \xi_p,\ B_d,\ C_d$ & Number of fixed points, partition vector, Bell and Catalan numbers.\\
$X_r,\ o,\ t,\ s_i$ & Remaining vertices of the cube, origin, deleted vertex and toggle of bit $i$.\\
$P_i,\ \pi_r$ & Projection $(1+s_i)/2$ on $\ell^2(X_r)$ and representation in \eqref{eq:magic}.\\
$\varphi_r,\ \varphi_r^Q$ & Quantum permutation at $o$ and its truly quantum part.\\
$\psi_r,\ \phi_r$ & $h_{S_N}\star\varphi_r\star h_{S_N}$ and its limiting idempotent.\\
\topic{Quantum subgroup generation \quad Sections~\ref{sec:completion}--\ref{sec:foundations}}
$\HI(\pi),\ \langle\K,\HH\rangle$ & Hopf image of a representation and join of quantum subgroups.\\
$\HH_\phi,\ \mc{\qs{\phi}}$ & Quantum subgroup completion and measurement closure of $\qs{\phi}$.\\
$\langle\varphi\rangle$ & Quantum subgroup generated by $\varphi$.\\
\topic{Part II. Compact quantum groups \quad Sections~\ref{sec:foundations}--\ref{sec:quantum-examples}}
$A=C(\G),\ \varphi\in\mathcal S(A)$ & Specified completion and driving state.\\
$h,\ T_\varphi$ & Haar state on $A$ and stochastic operator $(\varphi\otimes\id)\Delta$.\\
$u^\alpha,\ d_\alpha,\ M_\alpha$ & Irreducible unitary representation, its dimension, and $M_{u^\alpha}(\varphi)$.\\
$P_{\alpha,\lambda}$ & Orthogonal projection onto $\ker(M_\alpha-\lambda I)$.\\
$\PP\varphi,\ \phi_\varphi$ & Closed convex hull in the weak-$*$ topology of the positive convolution powers and their Ces\`aro limit.\\
$D_\varphi,\ \chi_\varphi$ & Group-like unitaries $v$ with $|\varphi(v)|=1$, and $v\mapsto\varphi(v)$.\\
$K=\widehat{D_\varphi}$ & Maximal deterministic classical quotient for an irreducible walk.\\
$\mathcal E_\varphi,\ K_\varphi,\ g_\varphi$ & Peripheral eigenvalues, compact parameter group and its generator.\\
$\mathcal K_\varphi,\ \rho_t,\ e_\varphi$ & Group of weak-$*$ cluster states, state with parameter $t\in K_\varphi$ and identity of the group.\\
\bottomrule
\end{tabular}
\endgroup

\clearpage
\part{Generation and exotic quasi-subgroups of the quantum permutation group}
\section{Quantum permutations and generation by convolution}\label{sec:gen}

\subsection{Quantum permutation groups}\label{ss:groups}
Write $\mathcal S(A)$ for the state space of a unital
$\mathrm C^*$-algebra $A$. In Part~I take $C(\G)=\Cu(\G)$.
For a compact quantum group $\G$, $\Pol(\G)$ denotes the Hopf $*$-algebra of regular
functions, the linear span of the matrix coefficients of the finite-dimensional
unitary representations of $\G$. Write $\Delta$, $\eps$ and $S$ for the
comultiplication, counit and antipode, respectively. Passing to the universal
$\mathrm C^*$-completion gives $C(\G)$ and the coassociative unital
$*$-homomorphism $\Delta\colon C(\G)\to C(\G)\otimes C(\G)$, with the minimal
tensor product understood. The Haar state $h_\G$ is faithful on $\Pol(\G)$.
For the generalities on compact quantum groups see Neshveyev--Tuset
\cite[\S\S1.4, 1.6--1.7]{nt}.

A quantum subgroup $\HH\leq\G$ is given by a surjective Hopf $*$-homomorphism
$\pi_{\HH}\colon\Pol(\G)\twoheadrightarrow\Pol(\HH)$, which extends to a surjection
of the universal completions. By pullback along $\pi_\HH$ identify the state space of $C(\HH)$
with a subset of the state space of $C(\G)$
\cite[Proposition~2.3]{analysis},
\[
  \mathcal S(C(\HH))\ \cong\
  \{\psi\circ\pi_{\HH}\mid\psi\in\mathcal S(C(\HH))\}
                       \subseteq\mathcal S(C(\G)).
\]
Write $\leq$ and $\lneq$ for subgroup inclusions, and $\subseteq$
and $\subsetneq$ for inclusions of sets of states.

A \emph{magic unitary} is a square matrix of projections, pairwise orthogonal
along each row and column, with each row and column summing to $\one$.
For Wang's quantum permutation group $S_N^+$, $C(S_N^+)$ is the universal
unital $\mathrm C^*$-algebra generated by the entries of an $N\times N$
magic unitary $u$, with
\[
 \Delta(u_{ij})=\sum_{a=1}^N u_{ia}\otimes u_{aj},\qquad
 \eps(u_{ij})=\delta_{ij},\qquad S(u_{ij})=u_{ji}.
\]
See Wang \cite[Theorem~3.1]{wang}, Banica \cite[Chapter~9]{banicabook}
and Freslon \cite[\S1.2]{freslon}.

\begin{definition}\label{def:qpg}
A \emph{quantum permutation group} on $N$ points is a quantum subgroup
$\G\leq S_N^+$, given by a surjective Hopf $*$-homomorphism
\[
                \pi\colon\Pol(S_N^+)\twoheadrightarrow\Pol(\G).
\]
The matrix $v=(\pi(u_{ij}))_{i,j=1}^N$ is the fundamental representation of $\G$.
Given quantum permutation groups $\G,\HH$ on $N$ points with fundamental
representations $v,w$, respectively, write $\HH\leq\G$ if there exists a
surjective Hopf $*$-homomorphism
\[
             \Pol(\G)\twoheadrightarrow\Pol(\HH),\qquad v_{ij}\longmapsto w_{ij}.
\]
Where no confusion arises the fundamental representation will also be denoted by $u$.
\end{definition}

For a quantum permutation group $\G\leq S_N^+$ the
Gelfand--Birkhoff convention of \cite{state,analysis} will be used
in Part~I. In a statement about states, $\G$ denotes
$\mathcal S(C(\G))$, identified by pullback with a subset of
$\mathcal S(C(S_N^+))$. In particular a \emph{quantum permutation}
$\varphi\in S_N^+$ is a state on $C(S_N^+)$. In cycle notation,
in sums over permutations and in actions on finite sets, $S_N$
denotes the ordinary permutation group.

\subsection{Idempotent states and quasi-subgroups}\label{ss:generate}
The convolution of states $\varphi,\psi\in\mathcal S(C(\G))$ is
$\varphi\star\psi=(\varphi\otimes\psi)\Delta$. A state $\phi$ is
\emph{idempotent} if $\phi\star\phi=\phi$. By invariance, the pullback of
$h_\HH$ along $\pi_\HH$, also denoted by $h_\HH$, is idempotent.
An idempotent of this form is a \emph{Haar idempotent}.

Convolution is jointly weak-$*$ continuous on states. Indeed, approximate
$\Delta(a)$ in norm by a finite sum $\sum_i b_i\otimes c_i$. Evaluation of
this sum gives $\sum_i\varphi(b_i)\psi(c_i)$, a continuous function of
$(\varphi,\psi)$. The error is bounded by the norm of the approximation
error, uniformly in both states.

For a compact metrisable group every idempotent probability measure is Haar on a closed
subgroup by Kawada--It\^o \cite[Theorem~3]{ki}. Pal \cite{pal} gave a non-Haar idempotent
on the Kac--Paljutkin quantum group. The null space criteria of Franz--Skalski
\cite{fs} and Franz--Skalski--Tomatsu \cite{fst} will be used in
Section~\ref{ss:null}.

\begin{definition}[\cite{analysis}, Definitions 2.7 and 2.12]\label{def:pal}
A \emph{Pal set} is a non-empty, convex, weak-$*$ closed subset of $\mathcal S(C(\G))$
closed under convolution. A \emph{quasi-subgroup} is a set of the form
\begin{equation}\label{eq:absorb}
  \qs{\phi}=\{\rho\in\mathcal S(C(\G))\mid \rho\star\phi=\phi=\phi\star\rho\},
\end{equation}
where $\phi$ is idempotent. Say that $\phi$ \emph{absorbs} such a $\rho$.
\end{definition}

The term quasi-subgroup in \cite{analysis} was inspired by the treatment of
idempotent states as compact quasi-subgroups by Kasprzak--So\l tan \cite{ks}.
Here the set in \eqref{eq:absorb} is a Pal set by \cite[Proposition~2.11]{analysis}.
The following factorisation result is due to Stefaan Vaes
\cite{Vaes2023}. His proof is reproduced in the appendix to
\cite[Proposition~6.6]{analysis}. Let $\pi\colon C(\G)\twoheadrightarrow
\Cu(\HH)$ be a surjective unital $*$-homomorphism intertwining the
coproducts. Write $h_\HH$ for the pullback of Haar along $\pi$.
For $\rho\in\mathcal S(C(\G))$,
\begin{equation}\label{eq:vaes}
 \rho=\psi\circ\pi\text{ for some }\psi\in\States{\HH}
 \quad\Longleftrightarrow\quad \rho\in\qs{h_\HH}
 \quad\Longleftrightarrow\quad \rho\star h_\HH=h_\HH .
\end{equation}
The universal target is essential \cite[Remark~1.5]{analysis}.
In particular $\qs{h_{S_N}}=S_N$ \cite[Theorem~4.6]{analysis}, and
$\qs{h}=S_N^+$ for $h=h_{S_N^+}$.

A Pal set $\mathbb S$ contains a unique state $\phi_{\mathbb S}$
absorbing all its members \cite[Theorem~2.8]{analysis}. In particular
$\phi_{\mathbb S}$ is idempotent, and $\qs{\phi_{\mathbb S}}$ is the largest Pal set
with this invariant state. For a non-empty family of states take the intersection of all
Pal sets containing the family. If $\phi$ is the invariant state of the intersection,
$\qs{\phi}$ is the smallest quasi-subgroup containing the family, called the \emph{quasi-subgroup generated} by it. Indeed, any such
$\qs{\theta}$ contains the intersection, so $\theta$ absorbs $\phi$. For $\rho\in\qs{\phi}$,
\[
   \rho\star\theta=\rho\star\phi\star\theta=\phi\star\theta=\theta,
   \qquad
   \theta\star\rho=\theta\star\phi\star\rho=\theta.
\]
In particular $\qs{\phi}\subseteq\qs{\theta}$. Also, if two idempotents generate
the same quasi-subgroup they absorb one another and so are equal.

In particular the quasi-subgroup generated by $h_{S_N}$ and $\varphi$
is the one generated by all the classically random states and $\varphi$.
A quasi-subgroup $\qs{\phi}$ of $S_N^+$ is \emph{exotic} if
$S_N\subsetneq\qs{\phi}\subsetneq S_N^+$. In contrast, an exotic quantum permutation
group would be a strictly intermediate quantum subgroup.

\subsection{Wave-function collapse}\label{ss:collapse}
Write $(\Hs\varphi,\pi_\varphi,\xi_\varphi)$ for the GNS triple of a state
$\varphi\in\mathcal S(C(\G))$, with inner products linear in the second variable. Thus
$\varphi(f)=\langle\xi_\varphi,\pi_\varphi(f)\xi_\varphi\rangle$.
Denote by $\omega_\varphi$ and $\overline\pi_\varphi$ the normal extensions of
$\varphi$ and $\pi_\varphi$ to $C(\G)^{**}$.

\begin{definition}[\cite{analysis}, Definition 2.14]\label{def:collapse}
For a projection $q\in C(\G)^{**}$ with $\omega_\varphi(q)>0$,
the state $\varphi$ conditioned by $q=1$ is given by
\begin{equation}\label{eq:first}
       (\coll q\varphi)(f)=\frac{\omega_\varphi(qfq)}{\omega_\varphi(q)}
                  \qquad(f\in C(\G)).
\end{equation}
The transition $\varphi\mapsto\coll q\varphi$ is called \emph{wave-function collapse}.
A set is \emph{stable under wave-function collapse} if it contains $\coll q\varphi$
whenever it contains $\varphi$ and the conditioning is defined.
\end{definition}
In the GNS representation of $\varphi$, the vector state giving $\coll q\varphi$
is that of $\overline\pi_\varphi(q)\xi_\varphi/\sqrt{\omega_\varphi(q)}$.

For $\sigma\in S_N$, the deterministic permutation $\ev_\sigma$ evaluates at
$\sigma$ after abelianisation $\pi_{\rm ab}\colon C(S_N^+)\to C(S_N)$. In particular
$\pi_{\rm ab}(u_{ij})=\one_{j\to i}$, the indicator of the event $\sigma(j)=i$, and
\[
    \ev_\sigma(u_{ij})=\delta_{i,\sigma(j)},\qquad
    h_{S_N}=\frac1{N!}\sum_{\sigma\in S_N}\ev_\sigma.
\]

Let $p_\sigma$ be the support of $\ev_\sigma$ in $C(S_N^+)^{**}$.
The kernel of the normal extension of a character is a weak-$*$ closed
two-sided ideal. It is cut out by a central projection $1-p_\sigma$, so
$p_\sigma C(S_N^+)^{**}=\C p_\sigma$. Distinct characters give orthogonal
such projections. Put
\[
               p_C=\sum_{\sigma\in S_N}p_\sigma,\qquad p_Q=\one-p_C.
\]

\begin{definition}[\cite{analysis}, Definition 4.5]\label{def:quantum}
A quantum permutation $\varphi$ is \emph{(classically) random} if
$\omega_\varphi(p_Q)=0$ and \emph{genuinely quantum} if $\omega_\varphi(p_Q)>0$.
In the latter case $\varphi$ is \emph{mixed} if $\omega_\varphi(p_Q)<1$ and
\emph{truly quantum} if $\omega_\varphi(p_Q)=1$.
\end{definition}
Indeed the states supported on $p_C$ are precisely the convex combinations
of the $\ev_\sigma$. For a mixed $\varphi$ its random and truly quantum parts are
$\coll{p_C}\varphi$ and $\coll{p_Q}\varphi$, respectively.

\subsection{The Birkhoff slice and tensor powers}\label{ss:matrices}
For $\G\leq S_N^+$ the \emph{Birkhoff slice} of $\rho\in \G$ is the
doubly stochastic matrix $\Phi(\rho)=(\rho(u_{ij}))_{i,j=1}^N$
\cite[before Theorem~3.1]{analysis}. Its $(i,j)$-entry is the probability
that $\rho$ maps $j$ to $i$. Extend this notation to tensor powers.
For $[N]=\{1,\ldots,N\}$ and $\mathbf i,\mathbf j\in[N]^d$, put
\[
 (u^{\otimes d})_{\mathbf i,\mathbf j}=u_{i_1j_1}\cdots u_{i_dj_d},\qquad
 \Phi_d(\rho)=\big(\rho((u^{\otimes d})_{\mathbf i,\mathbf j})\big)_{\mathbf i,\mathbf j}
               \in M_{N^d}(\C).
\]
In particular $\Phi_1=\Phi$. The order of the factors in the product is fixed.

More generally, for a unitary representation $U=(U_{ij})$ of a compact quantum
group $\G$ on a finite-dimensional Hilbert space $V$, write
\[
 M_U(\rho)=(\id\otimes\rho)U\in B(V),\qquad M_{u^{\otimes d}}(\rho)=\Phi_d(\rho).
\]
The second equality applies in the permutation case. The isometry
$L_\rho\colon V\to V\otimes\Hs\rho$, $v\mapsto v\otimes\xi_\rho$, gives
\[
 M_U(\rho)=L_\rho^*(\id\otimes\pi_\rho)(U)L_\rho,\qquad
 M_U(\rho\star\psi)=M_U(\rho)M_U(\psi).
\]
The first formula exhibits a compression of a unitary, so $M_U(\rho)$ is a
contraction. The second follows from $\Delta(U_{ij})=\sum_a U_{ia}\otimes U_{aj}$.

Write $\Fix T=\ker(1-T)$ for a numerical operator. For an idempotent $\phi$ the
contractive idempotent $M_U(\phi)$ is the orthogonal projection onto $\Fix M_U(\phi)$.
Indeed if $P$ is a contractive idempotent, $x\in\ran P$ and $y\in\ker P$,
then $\|x\|=\|P(x+ty)\|\leq\|x+ty\|$ for every $t\in\C$, so $x\perp y$.
For subgroup Haar this is the averaging projection onto the vectors fixed by
the restriction of $U$. In the notation of \cite{levels} the Tannaka--Krein Dual of
a quantum permutation group $\HH$ has
\[
 \hom_{\mathcal C_{\HH}}(k,\ell)=
 \{T\colon(\C^N)^{\otimes k}\to(\C^N)^{\otimes\ell}\text{ linear}\mid
                  Tu^{\otimes k}=u^{\otimes\ell}T\}.
\]
Here $u$ denotes the restriction to $\HH$. Identifying a column map with its
value at $1$, $\ran\Phi_d(h_\HH)=\hom_{\mathcal C_\HH}(0,d)$.
For a general idempotent $\ran\Phi_d(\phi)$ is simply a numerical fixed space.
The argument below uses no assumption that these spaces form part of a
Tannaka--Krein Dual.

The averaging in \cite[Theorem~4.7 and (10)]{analysis} can be read
off from fixed spaces. The same calculation will be used for random
walks in Part~II.
For two idempotents compare the order and join of Franz--Skalski
\cite[Lemma~5.2 and Definition~5.4]{fs} in the finite case, and the
projection order and product limit of Kasprzak--So\l tan
\cite[Lemma~2.1 and Theorem~3.1]{ks} in the locally compact case.
In (i) only one of the two states need be idempotent.

\begin{lemma}[Absorption and averaging]\label{lem:fixed}
Let $\G$ be a compact quantum group and let
$\varphi,\rho\in\mathcal S(C(\G))$.
In (i) and (ii) one may use any fixed completion as in
Section~\ref{sec:foundations}.
\begin{enumerate}
\item[(i)] For an idempotent $\phi\in\mathcal S(C(\G))$,
$\rho\in\qs{\phi}$ if and only if, for every $U$,
\begin{equation}\label{eq:fixed}
               \ran M_U(\phi)\subseteq\Fix M_U(\rho).
\end{equation}
\item[(ii)] The limit
\[
       \phi_\varphi:=w^*\text{-}\lim_{n\to\infty}\frac1n\sum_{\ell=1}^n\varphi^{\star\ell}
\]
exists. Its matrix $M_U(\phi_\varphi)$ is the orthogonal projection onto
$\Fix M_U(\varphi)$. It is the invariant state of the smallest Pal set
containing $\varphi$, and $\qs{\phi_\varphi}$ is the smallest
quasi-subgroup containing $\varphi$.
\item[(iii)] For $\K\leq\G$ the smallest quasi-subgroup containing $h_\K$ and
$\varphi$ has invariant state $\phi$ determined by
\begin{equation}\label{eq:intersection}
 \ran M_U(\phi)=\ran M_U(h_\K)\cap\Fix M_U(\varphi).
\end{equation}
Both $h_\K\star\phi_\varphi$ and $h_\K\star\varphi\star h_\K$ have convolution
Ces\`aro limit $\phi$. For the latter the convolution powers themselves converge
if every $M_U(\varphi)$ is positive.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If a contraction $T$ fixes $v$, then $\langle T^*v,v\rangle=\|v\|^2$
and $\|T^*v\|\leq\|v\|$, giving $T^*v=v$. For $T=M_U(\rho)$ and $P=M_U(\phi)$,
condition \eqref{eq:fixed} says $TP=P$. Thus $T^*P=P$, so $PT=P$ also.
The two matrix equalities in every $U$ give \eqref{eq:absorb} by density of
$\Pol(\G)$. Conversely, $\rho\star\phi=\phi$ gives $TP=P$, hence \eqref{eq:fixed}.
Starting with $PT=P$ gives the same conclusion by applying the argument to
$T^*$. Either absorption equation suffices.

(ii) For a contraction $T$ in finite dimensions,
$(\Fix T)^\perp=\ran(1-T)$, since $\Fix T=\Fix T^*$ by (i).
On this complement the average tends to zero, as
\[
       \frac1n\sum_{\ell=1}^n T^\ell(1-T)v=\frac{Tv-T^{n+1}v}{n}.
\]

Apply this calculation to $T=M_U(\varphi)$. The averages $A_n$ of the
convolution powers converge on each coefficient, hence on $\Pol(\G)$.
For $a$ in the completion and $b\in\Pol(\G)$,
\begin{equation}\label{eq:density}
 |A_n(a)-A_m(a)|\leq 2\|a-b\|+|A_n(b)-A_m(b)|.
\end{equation}
By density the averages converge on the completion. Positivity and the
value one at the unit pass to the limit $\phi_\varphi$. Its matrices are
the stated projections, so $\phi_\varphi$ is idempotent and absorbs
$\varphi$ by (i). It therefore absorbs all powers and their weak-$*$
closed convex hull, which is the smallest Pal set containing $\varphi$.
Indeed convolution multiplies the powers by adding the exponents and is
jointly continuous on states. This Pal set contains $\phi_\varphi$.
If $\theta$ also absorbs $\varphi$, then
\[
 \ran M_U(\theta)\subseteq\Fix M_U(\varphi)=\ran M_U(\phi_\varphi).
\]
Every $\rho$ absorbed by $\phi_\varphi$ fixes this last range in the
sense of (i), hence is absorbed by $\theta$. This proves minimality.

(iii) Put $Q=M_U(h_\K)$, $T=M_U(\varphi)$ and $R=M_U(\phi_\varphi)$.
The fixed space of $QR$ is the intersection of the ranges of the two projections,
by equality in $\|QRv\|\leq\|Rv\|\leq\|v\|$.
If $QTQv=v$, then $Qv=v$ and $\langle v,Tv\rangle=\|v\|^2$, so $Tv=v$.
Conversely a common fixed vector of $Q$ and $T$ is fixed by $QTQ$.
Thus both averages in (iii) have the ranges in \eqref{eq:intersection}.
The common range shows by (i) that the limiting idempotent absorbs both
generators. Any idempotent absorbing them has matrix range contained in
this intersection for every $U$, which proves minimality as in (ii).
If $T$ is positive, $QTQ$ has
spectrum in $[0,1]$ and its powers converge to the projection at $1$.
\end{proof}

For $\G\leq S_N^+$ it suffices to take the tensor powers of $u$ in this proof,
as their entries span $\Pol(\G)$. For $\K=S_N$ the two procedures
in (iii) give the same idempotent whether one averages
$h_{S_N}\star\phi_\varphi$ or $h_{S_N}\star\varphi\star h_{S_N}$.

For the procedure of \cite[\S6.3]{state} the matrix is $Q(I+T)/2$.
If $v=Q(I+T)v/2$, then $Qv=v$, so
$2\|v\|^2=\|v\|^2+\langle v,Tv\rangle$. Contractivity gives $Tv=v$.
The converse is immediate, so once again the fixed space is
\eqref{eq:intersection}.

\section{Exotic quasi-subgroups}\label{sec:cube}

\begin{mainresult}[Exotic quasi-subgroups]\label{main:A}
For each $N\geq6$ and $3\leq r\leq\lfloor N/2\rfloor$ there is a truly quantum
permutation $\varphi_r^Q$ which, together with $h_{S_N}$, generates a quasi-subgroup
$\qs{\phi_r}$ with $\phi_r$ non-Haar and
\begin{equation}\label{eq:exotic}
                    S_N\subsetneq\qs{\phi_r}\subsetneq S_N^+.
\end{equation}
The least degree of a product of entries of the fundamental magic unitary on which
$\phi_r$ differs from $h_{S_N}$ is $2r$. In particular distinct $r$ give distinct
quasi-subgroups at fixed $N$.
\end{mainresult}

Consider six labels, grouped in pairs $\{1,2\}$, $\{3,4\}$ and $\{5,6\}$. To each pair
will be associated a permutation of the \emph{seven} vertices of
$X_3=\{0,1\}^3\setminus\{111\}$. Let $s_i$ change the $i$-th bit, fixing a vertex
if changing that bit would give $111$. In cycle notation these permutations are
\[
\begin{aligned}
 s_1&=(000\ 100)(010\ 110)(001\ 101),\\
 s_2&=(000\ 010)(100\ 110)(001\ 011),\\
 s_3&=(000\ 001)(100\ 101)(010\ 011).
\end{aligned}
\]
The change of bit $1$ followed by that of bit $2$ can be compared with the
two changes in the opposite order in Figure~\ref{fig:cube}. In particular
\[
  s_1s_2(000)=110=s_2s_1(000),\qquad
  s_1s_2(001)=011,\qquad s_2s_1(001)=101 .
\]
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,vertex/.style={circle,fill=black,inner sep=1.65pt},
    edge/.style={line width=.75pt},missing/.style={densely dashed,line width=.8pt,black!65}]
 \coordinate (a) at (0,0); \coordinate (b) at (5.6,0);
 \coordinate (c) at (0,3.8); \coordinate (d) at (5.6,3.8);
 \coordinate (e) at (1.42,1.08); \coordinate (f) at (4.18,1.08);
 \coordinate (g) at (1.42,2.72); \coordinate (h) at (4.18,2.72);
 \draw[edge] (a)--(b)--(d)--(c)--cycle;
 \draw[edge] (a)--(e)--(g)--(c) (b)--(f)--(e);
 \draw[missing] (g)--(h)--(f) (h)--(d);
 \foreach \pt in {a,b,c,d,e,f,g}{\node[vertex] at (\pt) {};}
 \draw[fill=white,line width=.8pt] (h) circle (3.4pt);
 \foreach \pt/\pos/\word in {a/left/000,b/right/100,c/left/010,d/right/110,
 e/above right/001,f/above left/101,g/below right/011,h/below left/111}
    \node[\pos,font=\ttfamily] at (\pt) {\word};
 \node[below] at (2.8,0) {$s_1$};
 \node[left] at (0,1.9) {$s_2$};
 \node[above left,inner sep=1.2pt] at (.71,.54) {$s_3$};
 \begin{scope}[xshift=7.6cm,yshift=0.25cm]
 \node[anchor=west] at (-.5,3.16) {Starting at $001$};
 \foreach \y/\first/\second/\mid/\last in {2.16/2/1/011/011,.97/1/2/101/101}{
 \node[font=\ttfamily] at (0,\y) {001};
 \node[font=\ttfamily] at (1.95,\y) {\mid};
 \node[font=\ttfamily] at (3.9,\y) {\last};
 \draw[->,semithick] (.43,\y)--node[above]{$s_{\first}$}(1.52,\y);
 \draw[->,semithick] (2.38,\y)--node[above]{$s_{\second}$}(3.47,\y);
 }
 \end{scope}
\end{tikzpicture}
\caption{The outer square has third bit $0$ and the inner square third bit $1$.
The open vertex $111$ is deleted. A toggle towards it along a dashed edge
fixes the starting vertex.}\label{fig:cube}
\end{figure}

\subsection{The quantum permutation at the origin}\label{ss:origin}
The vertices on which the $s_i$ act should be distinguished from the
labels permuted by a quantum permutation. More generally take
$N\geq2r\geq6$. Write $\epsilon_i$ for the $i$-th standard
basis vector of $\mathbb F_2^r$, reserving $e_j$ for the standard basis vectors
of $\C^N$. Put $o=(0,\dots,0)$, $t=(1,\dots,1)$ and
\[
 X_r=\mathbb F_2^r\setminus\{t\},\qquad
 s_i(x)=\begin{cases}
           x+\epsilon_i & \text{if }x+\epsilon_i\ne t,\\
           x & \text{if }x=t+\epsilon_i .
         \end{cases}
\]
Write $\delta_x$, $x\in X_r$, for the standard basis vectors of $\ell^2(X_r)$,
and $s_i$ also for the permutation matrix $s_i\delta_x=\delta_{s_i(x)}$.
As $s_i=s_i^{-1}=s_i^*$, $P_i=(1+s_i)/2$ satisfies $P_i^*=P_i$ and
$P_i^2=(1+2s_i+s_i^2)/4=P_i$.

On the pair of labels $\{2i-1,2i\}$ put the block
\[
          B(P_i)=\begin{pmatrix}P_i&1-P_i\\1-P_i&P_i\end{pmatrix}.
\]
Each row and each column consists of two orthogonal projections summing to
the identity. Putting zeros off the blocks and fixing each remaining label
therefore gives an $N\times N$ magic unitary. By universality there is a unital
$*$-representation $\pi_r\colon C(S_N^+)\to B(\ell^2(X_r))$ given by
\begin{equation}\label{eq:magic}
   (\id\otimes\pi_r)u=
   \begin{cases}
      \operatorname{diag}(B(P_1),\ldots,B(P_r))& N=2r,\\
      \operatorname{diag}(B(P_1),\ldots,B(P_r),I_{N-2r})& N>2r.
   \end{cases}
\end{equation}
The quantum permutation at the origin, the driving state and its
limiting idempotent are, respectively,
\begin{equation}\label{eq:origin}
  \varphi_r(f)=\langle\delta_o,\pi_r(f)\delta_o\rangle,\qquad
  \psi_r=h_{S_N}\star\varphi_r\star h_{S_N},\qquad \phi_r=\phi_{\psi_r}.
\end{equation}
By Lemma~\ref{lem:fixed}(iii), $\qs{\phi_r}$ is the smallest quasi-subgroup
containing $h_{S_N}$ and $\varphi_r$. In particular $\phi_{\varphi_r}$ and
$\phi_r$ are defined by different averaging procedures.

Each $s_i=2\pi_r(u_{2i-1,2i-1})-1$ belongs to the image of $\pi_r$.
To get from $o$ to $x\in X_r$, change once each bit for which $x_i=1$.
At least one bit remains zero throughout, so the path avoids $t$. It follows
that each $\delta_x$ is a product of the $s_i$ applied to $\delta_o$.
Thus $\delta_o$ is cyclic and $\pi_r$ is a GNS representation of $\varphi_r$.

\subsection{The truly quantum part}
Put $m=|X_r|=2^r-1$. The range of $\overline\pi_r(p_\sigma)$ consists of
the vectors $\xi$ for which $\pi_r(f)\xi=\ev_\sigma(f)\xi$ for all $f$.
Indeed $fp_\sigma=\ev_\sigma(f)p_\sigma$ in the bidual, and conversely
the vector state of a unit vector satisfying these equations is $\ev_\sigma$,
which gives $p_\sigma$ probability one.
Thus $\overline\pi_r(p_C)$ projects onto the sum of the character spaces.

A non-zero vector in any such space satisfies $s_i\xi=\lambda_i\xi$
with $\lambda_i=\pm1$ for each $i$. Hence $|\xi(s_i x)|=|\xi(x)|$ and by
transitivity $|\xi|$ is constant and strictly positive on $X_r$.
Evaluating at the fixed vertex $t+\epsilon_i$ gives
$\xi(t+\epsilon_i)=\lambda_i\xi(t+\epsilon_i)$, so $\lambda_i=1$.
Transitivity now gives that $\xi$ itself is constant. Conversely the
constants afford $\ev_e$, since each $P_i$ acts as the identity on them.
Consequently
\[
 \overline\pi_r(p_C)\delta_o=\frac1m\one_{X_r},\qquad
 \left\|\frac1m\one_{X_r}\right\|^2=\frac1m,\qquad
 \left\|\delta_o-\frac1m\one_{X_r}\right\|^2=1-\frac1m .
\]
The two central projections give the decomposition
\begin{equation}\label{eq:mixed}
 \varphi_r=\frac1m\ev_e+\left(1-\frac1m\right)\varphi_r^Q,\qquad
 \varphi_r^Q=\coll{p_Q}\varphi_r,\qquad
 \xi_{\varphi_r^Q}=\frac{\delta_o-m^{-1}\one_{X_r}}{\sqrt{1-1/m}} .
\end{equation}
Here $\omega_{\varphi_r}(p_Q)=1-1/m$, whilst
$\omega_{\varphi_r^Q}(p_Q)=1$. Thus $\varphi_r$ is mixed and
$\varphi_r^Q$ is truly quantum. The counit $\ev_e=\eps$ belongs to every quasi-subgroup. Indeed,
$\eps\star\theta=\theta=\theta\star\eps$ for any idempotent $\theta$.
Substituting \eqref{eq:mixed} therefore gives
\[
 \varphi_r\star\theta=\theta
    \ \Longleftrightarrow\ \varphi_r^Q\star\theta=\theta .
\]
The same calculation applies on the other side. The two quantum permutations
belong to precisely the same quasi-subgroups. In particular either of them
together with $h_{S_N}$ generates $\qs{\phi_r}$.

\subsection{The first degree of disagreement with classical Haar}
Let $E_d=\Phi_d(h_{S_N})$, the orthogonal projection onto the classical fixed
space in $(\C^N)^{\otimes d}$. By Lemma~\ref{lem:fixed},
\begin{equation}\label{eq:cubeintersection}
                  \ran\Phi_d(\phi_r)=\ran E_d\cap\Fix\Phi_d(\varphi_r).
\end{equation}
Write $\chi=\fix=\sum_i u_{ii}$ for the main character, the number of fixed
points of \cite[before Definition~6.1]{analysis}. For any idempotent $\phi$,
\[
 \phi(\chi^d)=\sum_{\mathbf i\in[N]^d}\phi(u_{i_1i_1}\cdots u_{i_di_d})
             =\Tr\Phi_d(\phi)=\dim\ran\Phi_d(\phi).
\]

\begin{proposition}\label{prop:loss}
The convolution powers of $\psi_r$ converge weak-$*$ to $\phi_r$.
For $d<2r$, $\Phi_d(\phi_r)=E_d$. At $d=2r$ the codimension of
$\ran\Phi_{2r}(\phi_r)$ in $\ran E_{2r}$ is $r!-(r-1)!$. In particular,
with $B_d$ the $d$-th Bell number,
\begin{equation}\label{eq:bell}
                    \phi_r(\chi^{2r})=B_{2r}-r!+(r-1)! .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The tensor basis.}
Replace $e_{2i-1},e_{2i}$ by the symmetric and antisymmetric vectors
\[
 f_i=\frac{e_{2i-1}+e_{2i}}{\sqrt2},\qquad
 d_i=\frac{e_{2i-1}-e_{2i}}{\sqrt2}.
\]
Adding and subtracting the columns of $B(P_i)$ gives diagonal entries
$1$ and $2P_i-1=s_i$ in this basis. Denote the resulting orthonormal basis by
$\mathcal B=\{f_i,d_i\mid 1\leq i\leq r\}\cup\{e_j\mid 2r<j\leq N\}$.
Put $g(d_i)=s_i$ and $g(z)=1$ for all other $z\in\mathcal B$. On the basis
tensor $w=z_1\otimes\cdots\otimes z_d$ the corresponding diagonal entry of
$(\id\otimes\pi_r)u^{\otimes d}$ is $g(w)=g(z_1)\cdots g(z_d)$. In applying
$g(w)$ to $o$ the rightmost permutation acts first. Thus
\begin{equation}\label{eq:walk}
 \Phi_d(\varphi_r)w=\langle\delta_o,g(w)\delta_o\rangle w
           =\begin{cases}w&\text{if }g(w)o=o,\\0&\text{otherwise}.\end{cases}
\end{equation}
Each $\Phi_d(\varphi_r)$ is an orthogonal projection. It follows that
$\varphi_r$ is itself idempotent, since the entries of all the tensor
powers span $\Pol(S_N^+)$. Also
\[
  \Phi_d(\psi_r)=E_d\Phi_d(\varphi_r)E_d
     =(\Phi_d(\varphi_r)E_d)^*(\Phi_d(\varphi_r)E_d).
\]
Thus $\Phi_d(\psi_r)$ is a positive contraction. Its powers converge
to the projection in \eqref{eq:cubeintersection}, giving weak-$*$
convergence by Lemma~\ref{lem:fixed}. This calculation uses the
origin vector $\delta_o$. Replacing $\varphi_r$ by $\varphi_r^Q$ would give
the same Ces\`aro limit by \eqref{eq:mixed}, but equality of the
generated quasi-subgroups alone says nothing about positivity of the matrices.

\smallskip\noindent
\emph{The parity condition.}
The transposition $(2i-1\ 2i)$ changes the sign of $d_i$ and fixes the
other vectors of $\mathcal B$. If $d_i$ occurs $n_i$ times in $w$ then
the transposition acts on $w$ by $(-1)^{n_i}$. For $\xi\in\ran E_d$,
\[
                     \langle w,\xi\rangle=(-1)^{n_i}\langle w,\xi\rangle .
\]
Thus every $n_i$ is even whenever this coordinate is non-zero. On the full
cube the corresponding path from $o$ closes, since each bit is changed an
even number of times. A closed path visiting $t$ requires at least $r$ moves
to get there and at least $r$ to return. For $d<2r$ deleting $t$ changes
none of these paths. By \eqref{eq:walk} and \eqref{eq:cubeintersection} the
two orthogonal projections $\Phi_d(\phi_r)$ and $E_d$ have the same range.

\smallskip\noindent
\emph{The two middle toggles.}
Suppose $d=2r$. On a closed path on the full cube visiting $t$, each of
the $r$ bits must be changed exactly once in the first $r$ steps and exactly
once in the last $r$. There is no room for a stationary step. Let $a$ be
the last bit changed on the way out. On $X_r$ the $r$-th toggle fixes
$t+\epsilon_a$. There are two possibilities.
\begin{enumerate}
\item[(i)] The next toggle is $s_a$. This also fixes $t+\epsilon_a$.
The remaining $r-1$ toggles each clear one of the $r-1$ non-zero bits,
so the endpoint is $o$.
\item[(ii)] The next toggle is $s_b$ with $b\ne a$. This clears bit $b$,
which stays zero for the rest of the path. Hence all the remaining changes
are made. Bit $a$ is changed from zero to one and the other non-zero bits
are cleared. The endpoint is $\epsilon_a$.
\end{enumerate}
For example, at $r=3$ the product $(s_1s_2s_3)^2$ gives the path
\[
  000\xrightarrow{3}001\xrightarrow{2}011\xrightarrow{1}011
     \xrightarrow{3}010\xrightarrow{2}000\xrightarrow{1}100 .
\]
Reversing the order preserves the condition that each half is a permutation
of the $r$ toggles and the two middle toggles differ. Thus the same description
applies in the order of the tensor factors.

\smallskip\noindent
\emph{Counting the conditions.}
By \eqref{eq:walk} the coordinates of a classically fixed vector at the
tensors in case (ii) must vanish for it to belong to $\ran\Phi_{2r}(\phi_r)$.
These are the only additional conditions. For $\alpha\in S_r$ the permutation
of the $N$ labels taking $2i-1,2i$ to $2\alpha(i)-1,2\alpha(i)$, respectively,
takes $d_i$ to $d_{\alpha(i)}$. It fixes $\xi\in\ran E_{2r}$ under its tensor
power, so relabelling all the pairs together leaves the coordinate unchanged.
There is a unique such relabelling putting the first half in the order
$d_1,\ldots,d_r$. It suffices therefore to impose
\[
 \langle w_\tau,\xi\rangle=0,\qquad
 w_\tau=d_1\otimes\cdots\otimes d_r\otimes d_{\tau(1)}\otimes\cdots\otimes d_{\tau(r)},
 \qquad \tau\in S_r,\quad\tau(1)\ne r .
\]
Of the $r!$ permutations, $(r-1)!$ have $\tau(1)=r$.

\smallskip\noindent
\emph{Independence.}
In the notation of \cite{levels}, for a partition $p\in\mathcal P(0,d)$ put
$\delta_p(\mathbf i)=1$ if indices on the same block agree, and zero otherwise.
Indices on different blocks may agree. The partition vector is
$\xi_p=\sum_{\mathbf i\in[N]^d}\delta_p(\mathbf i)e_{i_1}\otimes\cdots\otimes e_{i_d}$.
For $\sigma\in S_r$ let $q_\sigma$ pair $r+j$ with $\sigma(j)$ for $1\leq j\leq r$.
For example at $r=3$ the identity and the transposition $(12)$ give
\[
 q_e=\begin{tikzpicture}[x=.43cm,y=.34cm,baseline=-.05cm,line width=.68pt]
 \draw (1,0)--(1,2.4)--(4,2.4)--(4,0)
 (2,0)--(2,1.65)--(5,1.65)--(5,0) (3,0)--(3,.9)--(6,.9)--(6,0);
 \foreach \i in {1,...,6}{\fill (\i,0) circle (1.22pt);\node[below,font=\scriptsize] at (\i,0) {\i};}
 \end{tikzpicture}
 \qquad\qquad
 q_{(12)}=\begin{tikzpicture}[x=.43cm,y=.34cm,baseline=-.05cm,line width=.68pt]
 \draw (2,0)--(2,1.65)--(4,1.65)--(4,0)
 (1,0)--(1,2.4)--(5,2.4)--(5,0) (3,0)--(3,.9)--(6,.9)--(6,0);
 \foreach \i in {1,...,6}{\fill (\i,0) circle (1.22pt);\node[below,font=\scriptsize] at (\i,0) {\i};}
 \end{tikzpicture}
\]
\smallskip
The pairing vectors are classically fixed, with
\[
 \xi_{q_\sigma}=\sum_{\mathbf i\in[N]^r}
 e_{i_1}\otimes\cdots\otimes e_{i_r}\otimes
 e_{i_{\sigma(1)}}\otimes\cdots\otimes e_{i_{\sigma(r)}} .
\]
The same formula holds in the real orthonormal basis $\mathcal B$.
Indeed $\sum_j e_j\otimes e_j=\sum_{z\in\mathcal B}z\otimes z$ by orthogonality,
and the pairing vector is obtained by reordering the factors of $r$ copies
of this tensor. This is a calculation in a numerical tensor product.
The permutation of the factors need not intertwine the tensor powers of
$S_N^+$. In the new basis the first $r$ factors of $w_\tau$ prescribe
$d_1,\ldots,d_r$, so
\[
             \langle w_\tau,\xi_{q_\sigma}\rangle
                     =\prod_{j=1}^r\delta_{\tau(j),\sigma(j)}
                     =\delta_{\tau,\sigma}.
\]
The coordinate functionals are therefore independent on $\ran E_{2r}$.
For example, the path displayed above excludes the coordinate
$w_e=d_1\otimes d_2\otimes d_3\otimes d_1\otimes d_2\otimes d_3$.
The vector $\xi_{q_e}$ has value one there and zero at the other
three excluded coordinates after relabelling.

Finally, two elements of $[N]^{2r}$ lie in the same $S_N$-orbit precisely
when their patterns of equal indices agree. A bijection of the labels used
in one tuple with those used in the other extends to a permutation of $[N]$.
As $N\geq2r$, every partition of $[2r]$ occurs. The sums of the standard
basis vectors over the distinct orbits form a basis for $\ran E_{2r}$,
so its dimension is $B_{2r}$. Subtracting the $r!-(r-1)!$ independent
conditions gives \eqref{eq:bell}.
\end{proof}

\subsection{The strict inclusions}
\begin{proof}[Proof of Theorem~\ref{main:A}]
As $\phi_r$ absorbs $h_{S_N}$, every member of $\qs{h_{S_N}}=S_N$ belongs
to $\qs{\phi_r}$. This inclusion is strict, since \eqref{eq:mixed} gives
$\varphi_r^Q\in\qs{\phi_r}$ with $\omega_{\varphi_r^Q}(p_Q)=1$.

Consider the crossing partition $\Labab$ with blocks $\{1,3\},\{2,4\}$ and
its partition vector
\[
             \xi_{\Labab}=\sum_{i,j=1}^N e_i\otimes e_j\otimes e_i\otimes e_j .
\]
This is a classical fixed vector. As $4<2r$, $\Phi_4(\phi_r)=E_4$, and so
$\Phi_4(\rho)\xi_{\Labab}=\xi_{\Labab}$ for every $\rho\in\qs{\phi_r}$
by Lemma~\ref{lem:fixed}(i).

Write $\sum_{x,y}$ for the sum over all ordered pairs of entries
$x=u_{ia}$, $y=u_{jb}$, with $i,j,a,b$ independently ranging over $[N]$.
Writing $\xi=\xi_{\Labab}$ for the moment, the matrix coefficient at $\xi$ is
\[
 \langle\xi,u^{\otimes4}\xi\rangle
   =\sum_{i,j,a,b=1}^N(u^{\otimes4})_{(i,j,i,j),(a,b,a,b)}
   =\sum_{i,j,a,b=1}^Nu_{ia}u_{jb}u_{ia}u_{jb}=\sum_{x,y}xyxy .
\]
On the other hand, using $x=x^*=x^2$ and $y=y^*=y^2$,
\[
 [x,y]^*[x,y]=(yx-xy)(xy-yx)=yxy+xyx-yxyx-xyxy .
\]
As $\sum_x x=N\one$, summing $yxy$ gives $\sum_y y(N\one)y=N^2\one$,
and similarly for $xyx$. Interchanging $x$ and $y$ in the sum of $yxyx$
gives the sum of $xyxy$. Therefore
\begin{equation}\label{eq:cross}
  \sum_{x,y}[x,y]^*[x,y]=2\big(N^2\one-\langle\xi,u^{\otimes4}\xi\rangle\big).
\end{equation}
For $\rho\in\qs{\phi_r}$ the expectation of the matrix coefficient is
$\langle\xi,\Phi_4(\rho)\xi\rangle=\|\xi\|^2=N^2$. Positivity of each summand
gives
\begin{equation}\label{eq:cyclic}
     \rho([x,y]^*[x,y])=\|\pi_\rho([x,y])\xi_\rho\|^2=0\qquad\text{for all }x,y .
\end{equation}
This is an assertion about the cyclic vector. For example, take the vertex
$z=t+\epsilon_1+\epsilon_2$. Then $s_1s_2z=t+\epsilon_1$ and
$s_2s_1z=t+\epsilon_2$. Thus $\pi_r([u_{11},u_{33}])=[s_1,s_2]/4$
acts non-trivially on $\delta_z$ although it kills $\delta_o$.

It follows that $[u_{11},u_{33}]$ is a non-zero regular function on $S_N^+$.
By faithfulness of $h$ on $\Pol(S_N^+)$, \eqref{eq:cyclic} excludes $h$
from $\qs{\phi_r}$, proving the second strict inclusion.

Suppose now that $\phi_r=h_\HH$ for a quantum subgroup $\HH\leq S_N^+$.
Applying \eqref{eq:cyclic} to $\phi_r$ and using faithfulness on $\Pol(\HH)$
gives $[\pi_\HH(x),\pi_\HH(y)]=0$ for every $x,y$. The restricted generators
commute, so $\HH\leq S_N$. By \eqref{eq:vaes} this contradicts the first
strict inclusion. Hence $\phi_r$ is non-Haar.

Finally, Proposition~\ref{prop:loss} gives agreement with $h_{S_N}$ below
degree $2r$. At degree $2r$ the difference of the character moments is
non-zero, so the states differ on at least one summand. Distinct first
degrees distinguish the idempotents and hence their quasi-subgroups.
\end{proof}

\begin{remark}[Six points]\label{rem:six}
For the free Haar moment use Banica--Collins
\cite[Proposition~4.1(2)]{bc}. For $r=3$ and $N=6$ the three sixth moments are
\[
 h_{S_6}(\chi^6)=B_6=203,\quad
 \phi_3(\chi^6)=B_6-3!+2!=199,\quad
 h(\chi^6)=C_6=\frac1{7}\binom{12}{6}=132 .
\]
Equivalently the fixed space for $S_6^+$ has a basis indexed by the
non-crossing partitions of six points \cite[Theorem~3.2]{bcf}, counted by
the Catalan number $C_6$. The middle number is the dimension left after
imposing four conditions on the classical fixed space. The idempotent
giving this moment is non-Haar. The construction uses three disjoint
pairs and leaves the existence question at four and five points open.
\end{remark}

\section{Measurement and Haar idempotents}\label{sec:meas}

Suppose a permutation of $N$ labels is chosen uniformly at random. Given that label
$j$ is mapped to label $i$, the conditional distribution is uniform on the
$(N-1)!$ permutations mapping $j$ to $i$. Indeed \eqref{eq:first} gives
\[
             \coll{u_{ij}}h_{S_N}=\frac1{(N-1)!}\sum_{\sigma(j)=i}\ev_\sigma .
\]
In general the $j$-th column of a magic unitary gives a measurement with
outcome $i$ of probability $\Phi(\varphi)_{ij}=\varphi(u_{ij})$. If this is
positive, the quantum permutation collapses to $\coll{u_{ij}}\varphi$.
Repeating the measurement immediately gives $i$ with probability one, since
$u_{ij}u_{aj}u_{ij}=\delta_{ia}u_{ij}$.

Consider again the origin $000$ of the punctured cube. The entries $u_{11}$ and
$u_{33}$ act as $P_1$ and $P_2$. Their commutator kills $\delta_{000}$. Now condition
$\varphi_3$ on label five being fixed. As $u_{55}$ acts as $P_3$, the new unit vector is
\[
             \frac{P_3\delta_{000}}{\|P_3\delta_{000}\|}
                    =\frac{\delta_{000}+\delta_{001}}{\sqrt2}.
\]
On the second summand $[P_1,P_2]\delta_{001}=(\delta_{011}-\delta_{101})/4$.
It follows from \eqref{eq:cyclic} that $\coll{u_{55}}\varphi_3\notin\qs{\phi_3}$.
Here the quantum permutation at the origin has been measured.

For finite quantum permutation groups it was observed in
\cite[\S6.1]{state} that, for a non-Haar idempotent, some member
of its quasi-subgroup can be measured out of it. For a universal Haar idempotent, stability
under wave-function collapse is \cite[Theorem~2.23(i)]{analysis}.
Part~(ii) of that theorem treats a non-Haar idempotent with group-like
support in the bidual. Its proof uses an entry of $u$ to measure
the invariant state itself. The following criterion dispenses with
the hypothesis on the support.

\begin{mainresult}[Haar idempotents and wave-function collapse]\label{main:B}
Let $\G\leq S_N^+$ be a quantum permutation group with fundamental magic unitary
$u$ and let $\phi\in \G$ be idempotent. The following are equivalent.
\begin{enumerate}
\item[(i)] $\phi$ is a Haar idempotent.
\item[(ii)] $\qs{\phi}$ is stable under wave-function collapse.
\item[(iii)] For every $i,j$ with $\phi(u_{ij})>0$, $\coll{u_{ij}}\phi\in\qs{\phi}$.
\end{enumerate}
\end{mainresult}

\subsection{The null space of an idempotent}\label{ss:null}
Franz--Skalski \cite[Theorem~4.5]{fs} characterised Haar idempotents
on a finite quantum group by two-sidedness of the null space.
Franz--Skalski--Tomatsu \cite[Theorem~3.3]{fst} proved the compact
quantum group version, recalled in \cite[Proposition~2.21]{analysis}.
The distinction here is between the null space in the algebra of
continuous functions and its intersection with the regular functions.

Let $\G$ be any compact quantum group. For $A=C(\G)$, $B=\Pol(\G)$
and $\varphi\in\mathcal S(A)$ put
\[
 N_\varphi=\{f\in A\mid\varphi(f^*f)=0\},\qquad
 I_\varphi=N_\varphi\cap B,\qquad
 [f]_\varphi=\pi_\varphi(f)\xi_\varphi .
\]
Thus $f\in N_\varphi$ if and only if $[f]_\varphi=0$. This makes $N_\varphi$ a
left ideal. For $f$ to be in $\ker\pi_\varphi$ it must kill \emph{every} vector
$[g]_\varphi$, or equivalently $fg\in N_\varphi$ for every $g\in A$.
In particular $\ker\pi_\varphi\subseteq N_\varphi\subseteq\ker\varphi$,
the last inclusion by Cauchy--Schwarz. The algebraic GNS space
$\pi_\varphi(B)\xi_\varphi$ is identified with $B/I_\varphi$ as
a vector space by $b+I_\varphi\mapsto[b]_\varphi$. At this stage
multiplication of these classes need not be well defined.

The criterion of Franz--Skalski--Tomatsu concerns $N_\phi$.
To test whether $\phi$ absorbs a given state $\rho$ it suffices to
compare $I_\phi$ and $I_\rho$.

\begin{lemma}[Absorption and the polynomial null space]\label{lem:null}
For an idempotent $\phi\in\mathcal S(A)$ and $\rho\in\mathcal S(A)$,
\[
       \rho\in\qs{\phi}
         \quad\Longleftrightarrow\quad \rho\star\phi=\phi
         \quad\Longleftrightarrow\quad I_\phi\subseteq I_\rho .
\]
\end{lemma}
\begin{proof}
The first equivalence follows from the proof of Lemma~\ref{lem:fixed}(i).
To prove the second, first show that the counit vanishes on $I_\phi$.

\smallskip\noindent
\emph{The algebraic counit functional.}
By Franz--Skalski \cite[\S3, (3.1)]{fs} and
Franz--Skalski--Tomatsu \cite[Proposition~3.4]{fst},
$\phi\circ S=\phi$ on $B$. Only the algebraic antipode is needed,
so no boundedness or Kac type hypothesis is required.
For $a,b\in B$, the antipode is bijective and reverses the order of multiplication, so
\[
            \phi(S(a)b)=\phi\big(S(S^{-1}(b)a)\big)=\phi(S^{-1}(b)a).
\]
Consider the bilinear pairing on the algebraic GNS space
$\pi_\phi(B)\xi_\phi$ given by
\[
        ([a]_\phi,[b]_\phi)\longmapsto\phi(S(a)b).
\]
For $y,z\in B$, $|\phi(yz)|^2\leq\phi(yy^*)\phi(z^*z)$. Thus the pairing
vanishes if $[b]_\phi=0$ by taking $y=S(a)$, $z=b$. If $[a]_\phi=0$
use $y=S^{-1}(b)$, $z=a$ instead. This proves that it is well defined.

Write $\Delta(x)=\sum_\ell a_\ell\otimes b_\ell$ for $x\in I_\phi$.
This is a finite sum in the algebraic tensor product $B\odot B$. Now
\begin{equation}\label{eq:tensor}
 \begin{aligned}
 \left\|\sum_\ell[a_\ell]_\phi\otimes[b_\ell]_\phi\right\|^2
       &=\sum_{\ell,j}\phi(a_\ell^*a_j)\phi(b_\ell^*b_j)\\
       &=(\phi\otimes\phi)\Delta(x^*x)=\phi(x^*x)=0 .
 \end{aligned}
\end{equation}
The algebraic tensor product of the two algebraic GNS spaces injects
into the Hilbert space tensor product. For instance, take orthonormal
bases of the finite-dimensional spans of the vectors in the two legs.
Equation~\eqref{eq:tensor} says that every coordinate in the resulting
tensor basis is zero. The algebraic tensor is therefore zero and the
pairing can be applied to it. As
$\sum_\ell S(a_\ell)b_\ell=\eps(x)\one$, this gives
\[
       0=\sum_\ell\phi(S(a_\ell)b_\ell)
         =\phi\big(\eps(x)\one\big)=\eps(x).
\]
Consequently $[b]_\phi\mapsto\eps(b)$ is a well-defined linear functional on
$\pi_\phi(B)\xi_\phi$.

\smallskip\noindent
\emph{From absorption to inclusion.}
If $\rho\star\phi=\phi$, replacing the first copy of $\phi$ in the tensor
in \eqref{eq:tensor} by $\rho$ gives squared norm $(\rho\star\phi)(x^*x)=0$.
Write $\eps_\phi([b]_\phi)=\eps(b)$. On the algebraic tensor product
$\id\otimes\eps_\phi$ takes $[a]_\rho\otimes[b]_\phi$ to
$\eps(b)[a]_\rho$. Applying it gives
\[
  \sum_\ell[a_\ell]_\rho\otimes[b_\ell]_\phi=0
      \quad\Longrightarrow\quad
  0=\sum_\ell[a_\ell]_\rho\,\eps(b_\ell)=[x]_\rho .
\]
Thus $x\in I_\rho$. Both uses of a linear functional above are on algebraic
tensors, so boundedness on the completed GNS spaces is immaterial.

\smallskip\noindent
\emph{From inclusion to absorption.}
Suppose $I_\phi\subseteq I_\rho$. For a unitary representation $U$ on $V$
and $v\in V$ define $x_i$ by
\[
     U(v\otimes\one)-v\otimes\one=\sum_i e_i\otimes x_i,\qquad
     x_i=\sum_j U_{ij}v_j-v_i\one .
\]
For a state $\psi$, unitarity gives
\begin{equation}\label{eq:norm}
 \begin{aligned}
 \sum_i\|[x_i]_\psi\|^2
  &=\|(\id\otimes\pi_\psi)(U)(v\otimes\xi_\psi)-v\otimes\xi_\psi\|^2\\
  &=2\|v\|^2-2\operatorname{Re}\langle v,M_U(\psi)v\rangle .
 \end{aligned}
\end{equation}
If $v\in\ran M_U(\phi)$, the right-hand side vanishes for $\psi=\phi$.
Thus every $x_i$ belongs to $I_\phi$ and hence to $I_\rho$.
Taking $\psi=\rho$ shows that the represented unitary fixes $v\otimes\xi_\rho$.
Compressing by $L_\rho^*$ gives $M_U(\rho)v=v$. As this holds for
every $v$ in the range and every $U$, \eqref{eq:fixed} gives
$\rho\in\qs{\phi}$. Here it is density of the span of all coefficients
in $A$ which gives the absorption equations on $A$.
\end{proof}

For example, consider the universal algebra of a non-coamenable compact
quantum group $\G$. Haar absorbs $\eps$. If the conclusion of the lemma
extended to the full null spaces, then $N_{h_\G}\subseteq N_\eps=\ker\eps$.
But $N_{h_\G}$ is the kernel of reduction. This would give a bounded counit
on $C_{\mathrm r}(\G)$ and hence coamenability.

\subsection{The right ideal condition}\label{ss:right}
For $\HH\leq\G$, Vaes's factorisation \eqref{eq:vaes} identifies
$\qs{h_\HH}$ with the pullback of $\States{\HH}$ along the map onto
$\Cu(\HH)$. This set is stable under wave-function collapse
\cite[Lemma~2.22 and Theorem~2.23(i)]{analysis}.

\begin{proof}[Proof of Theorem~\ref{main:B}]
This gives (i) $\Rightarrow$ (ii), and (ii) gives (iii).
Assume (iii) and put $I=I_\phi$.

\smallskip\noindent
\emph{Right multiplication by a generator.}
For $p=u_{ij}$ with $\phi(p)>0$, Lemma~\ref{lem:null} gives
\begin{equation}\label{eq:rightideal}
  \coll p\phi\in\qs{\phi}
     \ \Longleftrightarrow\
  \frac{\phi(p x^*x p)}{\phi(p)}=0\text{ for every }x\in I
     \ \Longleftrightarrow\ Ip\subseteq I ,
\end{equation}
since $p x^*x p=(xp)^*(xp)$. If $\phi(p)=0$, then $p\in I$ since
$p^*p=p$. Now $xp\in I$ for every $x\in B$ by left ideality.
Thus right multiplication by each generator preserves $I$. Starting
with $x\in I$, apply this successively to $xp_1$, $(xp_1)p_2$ and so on.
All $xp_1\cdots p_n$ belong to $I$. The generators are self-adjoint, so
these products and their linear combinations give $xB\subseteq I$.

\smallskip\noindent
\emph{The polynomial quotient.}
Franz--Skalski--Tomatsu \cite[proof of Theorem~3.3]{fst} show
that the coproduct passes to $A/N_\phi$. Here right multiplication
has only been checked on $B$, so first consider $B/I$.
For $x\in I$ and $b\in B$ one now has
$\pi_\phi(x)[b]_\phi=[xb]_\phi=0$. Since $\pi_\phi(B)\xi_\phi$ is dense,
$\pi_\phi(x)=0$. The reverse inclusion follows by applying $\pi_\phi(x)$
to $\xi_\phi$. In particular $I=\ker(\pi_\phi|_B)$ is self-adjoint.

Let $q_0\colon B\to B/I$ be the quotient map. The linear map
$L\colon B/I\to\Hs\phi$, $b+I\mapsto[b]_\phi$, is injective by the definition
of $I$. For $x\in I$, equation~\eqref{eq:tensor} gives
$(L\otimes L)(q_0\otimes q_0)\Delta(x)=0$. The algebraic tensor product of
injective linear maps is injective. Consequently
\[
                  \Delta(I)\subseteq\ker(q_0\otimes q_0)=I\odot B+B\odot I .
\]
For the last equality one may write $B$ as the vector space direct sum of
$I$ and a complement and tensor the two summands out.

\smallskip\noindent
\emph{The subgroup and its universal algebra.}
Let $J$ be the norm closure of $I$ in $A$. It is a proper closed two-sided
$*$-ideal by density of $B$ and $J\subseteq\ker\pi_\phi$. For the quotient
$q\colon A\to A/J$, $(q\otimes q)\Delta$ vanishes on $I$ and hence on $J$.
Thus $\Delta_0(q(f))=(q\otimes q)\Delta(f)$ is well defined and coassociative.
Write $D=A/J$. For $a,b\in A$,
\begin{equation}\label{eq:cancel}
\begin{aligned}
 (q\otimes q)(\Delta(a)(b\otimes\one))
   &=\Delta_0(q(a))(q(b)\otimes\one),\\
 (q\otimes q)(\Delta(a)(\one\otimes b))
   &=\Delta_0(q(a))(\one\otimes q(b)).
\end{aligned}
\end{equation}
The left sides each span a dense subspace of $D\otimes D$, by cancellation
in $A$ and surjectivity of $q\otimes q$. This proves both cancellation
conditions for $D$, which therefore defines a compact quantum group $\HH$.

Since $J\subseteq\ker\pi_\phi$, the vector state $\phi$ factors as
$\phi_0\circ q$ for a state $\phi_0$ of $D$. For any state $\psi$ on $D$ the null space
of $\psi\circ q$ contains $I$. By Lemma~\ref{lem:null}, $\phi$ absorbs
$\psi\circ q$. For example,
\[
  (\psi\star\phi_0)\circ q=(\psi\circ q)\star\phi
          =\phi=\phi_0\circ q .
\]
Surjectivity gives $\psi\star\phi_0=\phi_0$ and likewise
$\phi_0\star\psi=\phi_0$. Hence $\phi_0$ is Haar on $D$.

The entries $q(u_{ij})$ form a generating magic unitary, so $\Pol(\HH)=q(B)$.
The restriction $B\to q(B)$ extends to a surjection
$\pi_\HH\colon C(\G)\to\Cu(\HH)$. There is a canonical quotient
$\lambda\colon\Cu(\HH)\to A/J$ with $q=\lambda\circ\pi_\HH$.
The quotient $D$ need not be identified with the universal completion
to reach the conclusion. The state $\phi_0\circ\lambda$ agrees with universal Haar on the dense
algebra of regular functions. Thus
$\phi=(\phi_0\circ\lambda)\circ\pi_\HH$ is a Haar idempotent.
\end{proof}

\begin{remark}[The full and polynomial null spaces]\label{rem:ideals}
In finite dimension $I_\phi=N_\phi$, and two-sidedness is also
equivalent to invariance of the null space under $S$
\cite[Theorem~4.5]{fs}. In general, for a Haar idempotent on a
universal algebra, $N_\phi$ is the kernel of restriction followed
by reduction, since reduced Haar is faithful. The argument above
requires only right ideality of $I_\phi$.

A tracial idempotent has two-sided null space
and is therefore Haar. For compact quantum groups of Kac type the converse
also holds, since the square of the antipode is the identity on the
polynomial algebra and this passes to quantum subgroups. In particular
$S(u_{ij})=u_{ji}$ gives the Kac property for quantum permutation groups.
\end{remark}

\subsection{Measuring the invariant state of the punctured cube}
For the quantum permutations of Section~\ref{sec:cube} write
\[
       a_i=u_{2i-1,2i-1},\qquad c=[a_1,a_2],\qquad b=a_3a_4\cdots a_r .
\]
The action of $\pi_r(b)$ takes the origin to a superposition of vertices.
Only one of these vertices contributes to the commutator calculation.

\begin{proposition}\label{prop:witness}
One has $c\in I_{\phi_r}$, $cb\notin I_{\phi_r}$, and
$b^*c\in I_{\phi_r}$ whilst $S(b^*c)\notin I_{\phi_r}$.
\end{proposition}
\begin{proof}
The first assertion is \eqref{eq:cyclic}. Now
\[
 \pi_r(b)\delta_o
       =2^{-(r-2)}\!\!\sum_{x\in X_r\,:\,x_1=x_2=0}\delta_x .
\]
Indeed the last $r-2$ bits can be changed independently whilst the first two
are zero. Every such vertex occurs exactly once in the expansion of
$2^{-(r-2)}(1+s_3)\cdots(1+s_r)\delta_o$.
If any bit from $3$ to $r$ is zero, the square obtained by changing the first
two bits is complete. The only other vertex is $z=(0,0,1,\ldots,1)$, where
the two orders give $t+\epsilon_1$ and $t+\epsilon_2$. Thus
\[
             \pi_r(cb)\delta_o=2^{-r}
                \big(\delta_{t+\epsilon_1}-\delta_{t+\epsilon_2}\big),
       \qquad \varphi_r((cb)^*cb)=\frac{2}{4^r}>0 .
\]
Thus $cb\notin I_{\varphi_r}$. But $\varphi_r\in\qs{\phi_r}$, so
$I_{\phi_r}\subseteq I_{\varphi_r}$ by Lemma~\ref{lem:null}.
Consequently $cb\notin I_{\phi_r}$, giving strict positivity for
$\phi_r$ without identifying its expectation with $2/4^r$.
Finally $b^*c\in I_{\phi_r}$ by left ideality, and the antipode fixes each
$a_i$ and reverses the order of multiplication, giving $S(b^*c)=-cb$.
\end{proof}

This gives a second proof that $\phi_r$ is non-Haar and hence, by
Remark~\ref{rem:ideals}, nontracial. In fact, for $B=\Pol(S_N^+)$,
\[
         \ker(\pi_{\phi_r}|_B)\subsetneq I_{\phi_r}
                    \subsetneq\ker(\phi_r|_B).
\]
The element $c$ witnesses the first strict inclusion since
$\pi_{\phi_r}(c)[b]_{\phi_r}=[cb]_{\phi_r}\ne0$.
For the second, $\phi_r(a_1)=1/N$ and
$\phi_r((a_1-\one/N)^2)=(N-1)/N^2>0$. Thus $a_1-\one/N$ is in the
linear kernel but outside the null left ideal. The linear kernel is
invariant under $S$ since $\phi_r S=\phi_r$, whereas $b^*c$ shows that
the null left ideal fails to be invariant.

\begin{theorem}[Conditioning on any entry of the magic unitary]\label{thm:all}
For each $N\geq2r\geq6$ and each $1\leq i,j\leq N$,
\[
                \phi_r(u_{ij})=\frac1N,\qquad
                \coll{u_{ij}}\phi_r\notin\qs{\phi_r}.
\]
\end{theorem}
\begin{proof}
All entries have probability $1/N$ by agreement with $h_{S_N}$ in degree one.
To isolate the last entry in $cb$ put $x=ca_3\cdots a_{r-1}$, with $x=c$ if
$r=3$. Then $xa_r=cb$. Before using any relations, each word in the expansion of $x$ has
length $2+(r-3)=r-1$. Thus
$x^*x$ has degree at most $2r-2$. Since $\pi_{\rm ab}(c)=0$, Proposition~\ref{prop:loss}
gives $\phi_r(x^*x)=h_{S_N}(x^*x)=0$. By Lemma~\ref{lem:null} every member
of $\qs{\phi_r}$ gives zero on $x^*x$. But
\[
       (\coll{a_r}\phi_r)(x^*x)=N\phi_r((xa_r)^*xa_r)=N\phi_r((cb)^*cb)>0
\]
by Proposition~\ref{prop:witness}. Thus $\coll{a_r}\phi_r\notin\qs{\phi_r}$.

It remains to move this test to an arbitrary row and column. For
$\sigma,\tau\in S_N$ the two translations act by
\[
 (\ev_\sigma\star\rho)(u_{ij})=\rho(u_{\sigma^{-1}(i),j}),
 \qquad
 (\rho\star\ev_\tau)(u_{ij})=\rho(u_{i,\tau(j)}).
\]
Write
$\alpha_{\sigma,\tau}=(\ev_\sigma\otimes\id\otimes\ev_\tau)(\Delta\otimes\id)\Delta$.
Then
\[
 \alpha_{\sigma,\tau}(u_{ij})
 =\sum_{a,b}\delta_{i,\sigma(a)}u_{ab}\delta_{b,\tau(j)}
 =u_{\sigma^{-1}(i),\tau(j)},\qquad
 \rho\circ\alpha_{\sigma,\tau}=\ev_\sigma\star\rho\star\ev_\tau .
\]
This is a $*$-automorphism with inverse $\alpha_{\sigma^{-1},\tau^{-1}}$.
As $\qs{\phi_r}$ is closed under convolution and contains all the characters,
composition with this automorphism permutes $\qs{\phi_r}$. Both characters
are absorbed by $\phi_r$, so $\phi_r\circ\alpha_{\sigma,\tau}=\phi_r$.

Choose $\sigma,\tau$ with $\sigma(2r-1)=i$ and $\tau(j)=2r-1$.
Then $\alpha=\alpha_{\sigma,\tau}$ takes $u_{ij}$ to $a_r$, so for every $f$,
\[
  (\coll{u_{ij}}\phi_r)(f)
    =N\phi_r\big(\alpha(u_{ij}fu_{ij})\big)
    =N\phi_r(a_r\alpha(f)a_r)
    =(\coll{a_r}\phi_r)(\alpha(f)).
\]
Membership of $\coll{u_{ij}}\phi_r$ in $\qs{\phi_r}$ would give the same
for $\coll{a_r}\phi_r$ on composing with $\alpha^{-1}$.
\end{proof}

\section{Quantum subgroup completion}\label{sec:completion}
Which quantum subgroup is generated by $\varphi_r$ and $h_{S_N}$?
First identify the smallest quantum subgroup whose state space
contains a given quasi-subgroup. Section~\ref{sec:foundations}
will show how to recover its state space by measurement.

\begin{definition}\label{def:closure}
Let $\phi\in\mathcal S(C(\G))$ be idempotent.
\begin{enumerate}
\item[(i)] The \emph{quantum subgroup completion} $\HH_\phi$ of $\qs{\phi}$
is the smallest quantum subgroup $\HH\leq\G$ such that
$\qs{\phi}\subseteq\mathcal S(C(\HH))$ under pullback.
\item[(ii)] The \emph{measurement closure} $\mc{\qs{\phi}}$ is the smallest
quasi-subgroup containing $\qs{\phi}$ and stable under wave-function collapse.
\end{enumerate}
\end{definition}

Recall that the \emph{Hopf image} $\HI(\pi)$ of a unital $*$-representation
$\pi$ of $C(\G)$ is the smallest quantum subgroup through whose restriction
map $\pi$ factors. On $\Pol(\G)$ the kernel of restriction to this subgroup
is the largest Hopf $*$-ideal contained in $\ker\pi$. See Banica--Bichon
\cite[Theorems~2.14 and~2.17]{hopf} and, for the more general locally compact setting,
J\'oziak--Kasprzak--So\l tan \cite{jks}. The join $\langle\K,\HH\rangle$ of two
quantum subgroups is the smallest quantum subgroup containing both. To obtain
it, compose each restriction map with a faithful representation of the
corresponding universal algebra and take the Hopf image of the direct sum.

In particular, on $B=\Pol(\G)$ one has
\[
  \ker(\pi_{\HI(\pi)}|_B)\ \subseteq\ \ker(\pi|_B).
\]
The right-hand side is the ordinary kernel of a representation. The
inclusion can be strict, as happens in Proposition~\ref{prop:toggle}.

\begin{proposition}\label{prop:join}
The quantum subgroup completion exists and $\HH_\phi=\HI(\pi_\phi)$.
If $\qs{\phi}$ is generated by $h_\K$ and a state $\varphi$, then
\begin{equation}\label{eq:join}
                       \HH_\phi=\langle\K,\HI(\pi_\varphi)\rangle .
\end{equation}
\end{proposition}
\begin{proof}
A state $\rho$ factors through a quantum subgroup $\HH$ if and only
if $\pi_\rho$ does. Indeed, if $\rho=\psi\circ\pi_\HH$, composing the GNS
representation of $\psi$ with $\pi_\HH$ gives a cyclic representation
with vector state $\rho$. The converse follows by taking the vector state.

Put $\mathbb L=\HI(\pi_\phi)$. By the above, $\phi\in\mathcal S(C(\mathbb L))$ under pullback.
Thus $h_{\mathbb L}$ absorbs $\phi$ and, by associativity as in
Section~\ref{ss:generate}, absorbs every member of $\qs{\phi}$. Therefore
$\qs{\phi}\subseteq\mathcal S(C(\mathbb L))$ by \eqref{eq:vaes}.
Conversely, if $\qs{\phi}\subseteq\mathcal S(C(\HH))$, then
$\phi$ factors through $\pi_\HH$. Hence $\pi_\phi$ factors through $\HH$ and
$\mathbb L\leq\HH$. This proves existence of $\HH_\phi$ and gives
$\HH_\phi=\mathbb L$.

Finally, if $\qs{\phi}$ is generated by $h_\K$ and $\varphi$, then
$\mathcal S(C(\HH))$ contains $\qs{\phi}$ precisely when it contains both generators.
The condition on $\varphi$ is $\HI(\pi_\varphi)\leq\HH$. The condition on
$h_\K$ is $\K\leq\HH$. Indeed if $h_\K$ factors through $\HH$, the polynomial
kernel of restriction to $\HH$ is contained in $I_{h_\K}$, which by Haar
faithfulness is the kernel of restriction to $\K$. The converse is immediate.
Taking the smallest such $\HH$ gives \eqref{eq:join}.
\end{proof}

\begin{definition}\label{def:generated}
For $\varphi\in\mathcal S(C(\G))$, let $\phi_\varphi$ be the idempotent
of the smallest quasi-subgroup containing $\varphi$. Define the
\emph{quantum subgroup generated by $\varphi$} by
\[
                    \langle\varphi\rangle=\HH_{\phi_\varphi}.
\]
\end{definition}

Taking $\K$ trivial in \eqref{eq:join} gives
\begin{equation}\label{eq:single}
           \langle\varphi\rangle=\HH_{\phi_\varphi}=\HI(\pi_\varphi).
\end{equation}
Indeed, every quasi-subgroup already contains the counit. Thus the
quantum subgroup generated by $\varphi$ is the smallest one through
which $\varphi$ factors. The identification of its state space by
measurement will be proved in Section~\ref{sec:foundations}.

For a probability measure $\nu$ on an ordinary compact group $G$,
the associated state is $\varphi_\nu(f)=\int_G f\,d\nu$.
Its GNS representation is multiplication on $L^2(G,\nu)$, with kernel
the continuous functions vanishing on $\supp\nu$. This representation factors
through restriction to a closed subgroup $H$ if and only if $\supp\nu\subseteq H$.
Thus $\langle\varphi_\nu\rangle$ is the closed subgroup generated by the support.
In particular $\langle\ev_\sigma\rangle$ is the usual cyclic subgroup
generated by $\sigma$, with uniform distribution the convolution Ces\`aro
limit of $\ev_\sigma$. The same identification holds inside $S_N^+$, since
the representation already factors through $S_N$.

\subsection{The two quantum subgroups associated with the punctured cube}
The quantum subgroup generated by $\varphi_r$ can be read off from the
permutations $s_i$ in \eqref{eq:magic}. For a discrete group $\Gamma$ recall
that $\Pol(\widehat\Gamma)=\C[\Gamma]$ with $\Delta(g)=g\otimes g$.
Let $\Gamma_r$ be the permutation group of $X_r$ generated by the $s_i$.
Taking the blocks of \eqref{eq:magic} with $P_i=(1+s_i)/2$ now in
$\C[\Gamma_r]$ gives a quantum subgroup $\widehat{\Gamma_r}\leq S_N^+$.
For example
\[
 \Delta(P_i)=P_i\otimes P_i+(1-P_i)\otimes(1-P_i),
\]
and the entries generate the group algebra as $s_i=2P_i-1$.

\begin{proposition}[The group generated by the toggles]\label{prop:toggle}
For $m=2^r-1$ one has $\Gamma_r=S_m$. In the action just described,
\begin{equation}\label{eq:cubecompletion}
   \langle\varphi_r\rangle=\langle\varphi_r^Q\rangle=\widehat{S_m},
       \qquad
   \HH_{\phi_r}=\langle S_N,\widehat{S_m}\rangle .
\end{equation}
\end{proposition}
\begin{proof}
Complement all bits to identify $X_r$ with $\mathbb F_2^r\setminus\{0\}$.
Then $s_i$ adds $\epsilon_i$ except at $\epsilon_i$, which it fixes.
For $i\ne j$ the restrictions of $s_i,s_j$ to
$\{\epsilon_i,\epsilon_j,\epsilon_i+\epsilon_j\}$ are the two transpositions
\[
  (\epsilon_j\ \ \epsilon_i+\epsilon_j),\qquad
  (\epsilon_i\ \ \epsilon_i+\epsilon_j)
\]
respectively. On the other vertices these two toggles commute in complete
squares. Thus $s_is_js_i^{-1}s_j^{-1}$ is a $3$-cycle supported on this triple.

Take these triples and all their images under $\Gamma_r$. There is a $3$-cycle
in $\Gamma_r$ supported on each, by conjugation. Join two vertices when they
belong to a common triple. The $\epsilon_i$ all lie in one connected component
$Y$. Each $s_i$ permutes the triples and fixes $\epsilon_i\in Y$, hence maps
$Y$ onto $Y$. By transitivity $Y$ contains every vertex.

The $3$-cycles on a connected family of triples generate
the alternating group on their union. Indeed the generated group is
transitive, so this is Wilson's criterion \cite[Lemma~2]{wilson}.
Here is the induction in this setting. Start with one triple and suppose the
alternating group on a set $D$ of at least three vertices has been obtained.
Until the union is exhausted, connectedness supplies a triple meeting both
$D$ and its complement.
\begin{enumerate}
\item[(i)] Suppose two of its vertices lie in $D$ and the third is $x$.
The alternating group on $D$ is transitive on its unordered pairs, including
when $|D|=3$. Thus conjugation and inversion give $(a\,b\,x)$ for all distinct
$a,b\in D$. Together with the $3$-cycles on $D$ these generate the alternating
group on $D\cup\{x\}$.
\item[(ii)] Suppose only $a$ lies in $D$ and the cycle is $(a\,x\,y)$.
Conjugating by a permutation in the alternating group on $D$ carrying $a$
to $b\ne a$ gives $(b\,x\,y)$. Now
$(a\,x\,y)(b\,x\,y)^{-1}=(b\,a\,x)$. Apply (i) first to add $x$ and
then, using the original cycle, to add $y$.
\end{enumerate}
This proves the assertion by induction. Each toggle has a single fixed
vertex, hence is a product of $(m-1)/2=2^{r-1}-1$ transpositions.
This is odd, so $\Gamma_r=S_m$.

The representation at the origin factors through $\C[\Gamma_r]$ by
the permutation representation on $\ell^2(X_r)$. This representation is
faithful on group elements. It has a non-zero kernel as a linear map on
the group algebra, since $m!>m^2$ here. However every proper Hopf quotient
of a group algebra identifies two distinct group elements, by linear
independence of distinct group-like elements. Thus its kernel contains
no non-zero Hopf $*$-ideal of $\C[\Gamma_r]$, giving Hopf image
$\widehat{\Gamma_r}$ as in \cite[Proposition~3.1]{hopf}.

For the centred vector the cyclic space is the orthogonal complement of
the constants. Indeed its translates are the projected standard basis
vectors up to normalisation. A permutation acting trivially on this
complement also fixes the constants, so is the identity. This gives
the same Hopf image. Apply \eqref{eq:single} to the two
states and \eqref{eq:join} to $h_{S_N}$ and $\varphi_r$ to obtain
\eqref{eq:cubecompletion}.
\end{proof}

In particular on six labels $\langle\varphi_3\rangle=\widehat{S_7}$.
The group $S_7$ permutes the seven vertices, whilst its dual acts on three
pairs of labels. On group elements $\varphi_r(g)=\one_{\{go=o\}}$ and
by \eqref{eq:mixed},
\[
          \varphi_r^Q(g)=\frac{m\one_{\{go=o\}}-1}{m-1}.
\]
Thus the centred state takes the value $1$ on the stabiliser and
$-1/(m-1)$ elsewhere. Convolution
on group elements is pointwise multiplication. Thus
$\phi_{\varphi_r^Q}=\phi_{\varphi_r}=\varphi_r$. Adjoining the random
permutations gives $\phi_r$ and the second group in \eqref{eq:cubecompletion}.

\subsection{Consequences of maximality}\label{ss:max}
Here maximality refers to quantum subgroups. The following corollary
takes the proposed result of \cite{virtual} as a hypothesis.
Call a quantum subgroup non-classical if its algebra of regular
functions is noncommutative.

\begin{corollary}[Assuming maximality]\label{cor:max}
Suppose $S_N$ is maximal in $S_N^+$, $N\geq4$.
For every exotic quasi-subgroup $\qs{\phi}$ the quantum subgroup completion
is $S_N^+$ and the measurement closure is $\mathcal S(C(S_N^+))$. In particular these conclusions
apply to $\qs{\phi_r}$ for $3\leq r\leq\lfloor N/2\rfloor$.
For any non-classical quantum subgroup $\K\leq S_N^+$ and any genuinely
quantum permutation $\varphi$,
\[
             \langle S_N,\K\rangle=S_N^+
                =\langle S_N,\langle\varphi\rangle\rangle.
\]
The first equality applies in particular to any faithfully acting
dual of a non-abelian discrete group.
\end{corollary}
\begin{proof}
The state space of $\HH_\phi$ contains $h_{S_N}$, hence
$S_N\leq\HH_\phi$ by the proof of Proposition~\ref{prop:join}.
That state space also contains a genuinely quantum permutation, so
$S_N\lneq\HH_\phi$. Maximality gives $\HH_\phi=S_N^+$. The conclusion concerning
measurement follows from Theorem~\ref{main:C} below.

Likewise $\langle S_N,\K\rangle$ contains $S_N$ properly since the
function algebra of $\K$ is noncommutative. For a dual $\widehat\Gamma$
this follows from noncommutativity of $\C[\Gamma]$ when $\Gamma$ is
non-abelian. Finally $\langle\varphi\rangle$ must be non-classical,
since otherwise $\varphi$ would factor through the abelianisation.
\end{proof}

Thus on six labels the quasi-subgroup generated by $h_{S_6}$ and
$\varphi_3^Q$ has sixth moment $199$ for $\chi$ in its invariant state.
Under the hypothesis of Corollary~\ref{cor:max} this becomes $132$
on passing to the measurement closure.

\clearpage
\part{Quasi-subgroups and random walks on compact quantum groups}
\section{Measurement closure and the Hopf image}\label{sec:foundations}
In Part~II write $A=C(\G)$ for the specified admissible
$\mathrm C^*$-completion and $\mathcal S(A)$ for its state space.

\subsection{Algebras of continuous functions}
As in \cite[Definition~1.1 and Section~1.2]{analysis}, an algebra
of continuous functions on $\G$ is a unital $\mathrm C^*$-algebra
$A=C(\G)$ together with a coassociative unital $*$-homomorphism
$\Delta:A\to A\otimes A$ such that
\[
 \overline{\operatorname{span}\{\Delta(a)(1\otimes b):a,b\in A\}}
 = A\otimes A =
 \overline{\operatorname{span}\{\Delta(a)(b\otimes1):a,b\in A\}}.
\]
Here $\otimes$ denotes the minimal tensor product and $\odot$ the
algebraic tensor product. For background see Woronowicz
\cite{Woronowicz1998}, Van Daele \cite{VanDaele1995} and Maes--Van Daele \cite{MaesVanDaele1998},
and for compact matrix quantum groups see also Banica \cite{banicabook}
and Freslon \cite{freslon}. The Haar state $h$ is characterised by
\[
 (h\otimes\id)\Delta(a)=h(a)1=(\id\otimes h)\Delta(a)\qquad(a\in A).
\]

The dense Hopf $*$-algebra of regular functions $\mathcal O(\G)$ has
counit $\varepsilon$ and antipode $S$. The canonical surjections
\[
 C_{\mathrm u}(\G)\overset{q_{\mathrm u}}{\longrightarrow} A
       \overset{q_{\mathrm r}}{\longrightarrow}C_{\mathrm r}(\G)
\]
restrict to the identity on $\mathcal O(\G)$. The counit extends to the
universal algebra. The reduced algebra need not admit any character.
Haar is faithful on the reduced algebra although
it need not be faithful on the universal algebra. In particular for
$a\in\mathcal O(\G)$ positive in $A$,
\begin{equation}\label{eq:regular-faithful}
 h(a)=0\ \Longrightarrow\ h_{\mathrm r}(q_{\mathrm r}(a))=0
 \ \Longrightarrow\ q_{\mathrm r}(a)=0
 \ \Longrightarrow\ a=0 .
\end{equation}
The last implication uses injectivity on $\mathcal O(\G)$.
A state on $A$ pulls back to a state on $C_{\mathrm u}(\G)$.
A state on $C_{\mathrm u}(\G)$ need not descend to $A$.

For an idempotent $\phi\in\mathcal S(A)$ write, as in
Definition~\ref{def:pal},
\begin{equation}\label{eq:quasi-subgroup}
   \mathbb S_\phi=\{\rho\in\mathcal S(A)\mid
        \rho\star\phi=\phi=\phi\star\rho\}.
\end{equation}
The map $\rho\mapsto\rho\circ q_{\mathrm u}$ is an affine weak-$*$
homeomorphism onto its image and respects convolution. Its image is
a Pal set, being compact and closed under convolution. Hence the
Pal-set theorem \cite[Theorem~2.8]{analysis} applies also on $A$.
For $\phi$ as above,
\[
 \{\rho\circ q_{\mathrm u}\mid\rho\in\qs{\phi}\}
  =\qs{\phi\circ q_{\mathrm u}}\cap
      \{\rho\circ q_{\mathrm u}\mid\rho\in\mathcal S(A)\}.
\]
Thus one must retain the condition that a state on $\Cu(\G)$
descend to $A$.

\subsection{Measurement closure}\label{sec:close}
For the rest of this section take $A=\Cu(\G)$. For $\HH\leq\G$ identify
$\States{\HH}$ with its pullback along $\pi_\HH\colon
\Cu(\G)\twoheadrightarrow\Cu(\HH)$. By \eqref{eq:vaes} this set
is $\qs{h_\HH}$. It is stable under wave-function collapse
\cite[Theorem~2.23(i)]{analysis}. Recall
Definition~\ref{def:closure} and Proposition~\ref{prop:join}.

\begin{mainresult}[Measurement closure and the Hopf image]\label{main:C}
Let $\phi\in\mathcal S(\Cu(\G))$ be idempotent. Then
\[
       \HH_\phi=\HI(\pi_\phi),\qquad
       \mc{\qs{\phi}}=\States{\HH_\phi}.
\]
For a quantum permutation group the same measurement closure is
obtained by requiring stability only under positive-probability
measurements of entries of the fundamental magic unitary.
\end{mainresult}

Theorem~\ref{main:B} tests the idempotent itself. In Theorem~\ref{main:C}
one requires stability of the containing quasi-subgroup, so a measurement
may be followed by another measurement.

\subsection{Successive measurements and the Hopf image}
Suppose that, in order, the outcomes of two measurements are that $j_1$ is
mapped to $i_1$ and $j_2$ is mapped to $i_2$. With $p_s=u_{i_sj_s}$ and
$\varphi(p_1)>0$ the joint probability is
\[
  \varphi(p_1)(\coll{p_1}\varphi)(p_2)
   =\varphi(p_1p_2p_1)=\|\pi_\varphi(p_2p_1)\xi_\varphi\|^2 .
\]
When positive, the resulting quantum permutation is the vector state given
by normalising $\pi_\varphi(p_2p_1)\xi_\varphi$. More generally put
\begin{equation}\label{eq:word}
      \zeta_0=\xi_\varphi,\qquad
      \zeta_n=\pi_\varphi(p_n\cdots p_1)\xi_\varphi .
\end{equation}
Conditional on the first $n-1$ outcomes, the probability of the $n$-th is
$\|\zeta_n\|^2/\|\zeta_{n-1}\|^2$. Multiplying gives $\|\zeta_n\|^2$ for the
joint probability. If $\zeta_n\ne0$, all the preceding vectors are non-zero.
Thus every such vector gives, on normalising, an attainable quantum permutation.
The empty succession gives $\varphi$.

Banica, Franz and Skalski \cite[Theorem~2.2]{bfs} recovered the Haar
idempotent of the Hopf image of a matrix representation by taking convolution
Ces\`aro means of the normalised trace composed with the representation.
Simeng Wang \cite[Theorem~3.4]{wangmodel} proved the corresponding result for
a unital $*$-homomorphism into a unital $\mathrm C^*$-algebra equipped with
a faithful state. In the GNS representation of $\varphi$ the vector state
need not be faithful on the image. Successive measurements supply a family of
vector states whose vectors have dense linear span.

\begin{proposition}[States obtained by measurement]\label{prop:recovery}
Let $\G$ be a compact quantum group, $\K\leq\G$ and $\varphi\in\mathcal S(A)$. Put
$\HH=\langle\K,\HI(\pi_\varphi)\rangle$. The quasi-subgroup generated by
$h_\K$ and the states
\begin{equation}\label{eq:collapses}
 \coll q\varphi,\qquad q\in A^{**}\text{ a projection},\qquad
                                  \omega_\varphi(q)>0,
\end{equation}
is $\States{\HH}$. For $\G\leq S_N^+$ one may replace \eqref{eq:collapses}
by the states obtained from $\varphi$ by all finite successions
of entry measurements as in \eqref{eq:word}, including the empty succession.
\end{proposition}
\begin{proof}
Since $\K\leq\HH$, $h_\K$ factors through $\pi_\HH$. The same
holds for $\varphi$ by \eqref{eq:single}, and therefore for each
of its collapses by \cite[proof of Theorem~2.23(i)]{analysis}. Conversely, suppose an idempotent
$\theta$ absorbs $h_\K$ and all the indicated states. It suffices to prove
$\States{\HH}\subseteq\qs{\theta}$.

\smallskip\noindent
\emph{The measured vectors.}

Take a finite-dimensional unitary representation $U$ on $V$ and
$v\in\ran M_U(\theta)$. For any one of the measured states $\rho$,
$M_U(\rho)v=v$ by \eqref{eq:fixed}. If $\rho$ is given by the unit vector
$\xi$ in the GNS space of $\varphi$, the calculation in \eqref{eq:norm} gives
\[
   \|(\id\otimes\pi_\varphi)(U)(v\otimes\xi)-v\otimes\xi\|^2
       =2\|v\|^2-2\operatorname{Re}\langle v,M_U(\rho)v\rangle=0 .
\]
In the bidual case the vectors $\xi$ are the normalisations of the non-zero
$\overline\pi_\varphi(q)\xi_\varphi$. Their linear span is dense in $\Hs\varphi$.
Indeed every self-adjoint element of $C(\G)^{**}$ can be approximated in norm
by finite linear combinations of its spectral projections. Decomposing
$f\in C(\G)$ into its real and imaginary parts therefore places $\pi_\varphi(f)\xi_\varphi$
in the closed span. Now use cyclicity.

For a quantum permutation group one can use instead the vectors in
\eqref{eq:word}. As the $u_{ij}$ are self-adjoint generators, the linear span of
the products $p_n\cdots p_1$ including the empty product is $\Pol(\G)$. Thus
the non-zero vectors in \eqref{eq:word} also have dense linear span.

\smallskip\noindent
\emph{The subgroup fixing the vector.}
By linearity and continuity $(\id\otimes\pi_\varphi)(U)$ therefore
fixes $v\otimes\xi$ for every
$\xi\in\Hs\varphi$. In particular the $i$-th coordinate of the difference
is zero for every $\xi$, giving
\begin{equation}\label{eq:stabilise}
         \pi_\varphi(x_i)=0,\qquad x_i=\sum_j U_{ij}v_j-v_i\one .
\end{equation}
These particular relations define a quantum subgroup, the subgroup fixing
$v$. Indeed $\eps(x_i)=\sum_j\delta_{ij}v_j-v_i=0$ and
\[
 \Delta(x_i)=\sum_{j,a} U_{ia}\otimes U_{aj}v_j-v_i\one\otimes\one
           =x_i\otimes\one+\sum_a U_{ia}\otimes x_a .
\]
Write $J_v$ for the closed two-sided $*$-ideal generated by the $x_i$,
and $q_v\colon A\to A/J_v$ for the quotient map. As the counit is
bounded here, $J_v\subseteq\ker\eps$ is proper. The displayed formula
shows that $(q_v\otimes q_v)\Delta$ kills each $x_i$ and hence $J_v$.
The coproduct descends and cancellation follows from \eqref{eq:cancel}. The image of $\Pol(\G)$ is the algebra
of regular functions of the quotient. Indeed it is dense and spanned by the
coefficients of restricted representations. An irreducible missing from all
these restrictions would have its coefficients Haar orthogonal to this dense
subspace, contradicting polynomial Haar faithfulness.

Denote the subgroup so obtained by $\mathbb F_v$. As in the proof
of Theorem~\ref{main:B}, restriction of $q_v$ to the regular functions
induces $\pi_{\mathbb F_v}\colon A\to\Cu(\mathbb F_v)$, and
$q_v=\lambda_v\circ\pi_{\mathbb F_v}$ for the canonical surjection
$\lambda_v\colon\Cu(\mathbb F_v)\to A/J_v$. Equation~\eqref{eq:stabilise}
gives $J_v\subseteq\ker\pi_\varphi$, so for a representation $\pi'$ of $A/J_v$,
\[
          \pi_\varphi=\pi'\circ q_v
               =(\pi'\circ\lambda_v)\circ\pi_{\mathbb F_v}.
\]
Minimality of the Hopf image yields $\HI(\pi_\varphi)\leq\mathbb F_v$.

Also $M_U(h_\K)v=v$ since $h_\K\in\qs{\theta}$. By \eqref{eq:norm} and
polynomial Haar faithfulness on $\K$, each $x_i$ vanishes on restriction
to $\K$. Thus $\K\leq\mathbb F_v$ and hence $\HH\leq\mathbb F_v$.
For $\psi\in\States{\HH}$, $\rho=\psi\circ\pi_\HH$ therefore
satisfies $\rho(x_i)=0$ for every $i$, or $M_U(\rho)v=v$.
As $U$ and $v\in\ran M_U(\theta)$ were arbitrary,
\[
 \ran M_U(\theta)\subseteq\Fix M_U(\rho)\quad\text{for every }U
       \quad\Longrightarrow\quad \rho\in\qs{\theta}
\]
by Lemma~\ref{lem:fixed}. This proves the claimed minimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:C}]
Proposition~\ref{prop:join} gives $\HH_\phi=\HI(\pi_\phi)$.
Its state space $\States{\HH_\phi}$ contains $\qs{\phi}$ and is
stable under wave-function collapse by \cite[Theorem~2.23(i)]{analysis}.

Let $\qs{\theta}$ be any quasi-subgroup containing $\qs{\phi}$ and
stable under wave-function collapse. Since $\phi\in\qs{\theta}$,
all the states in \eqref{eq:collapses} with $\varphi=\phi$ belong
to $\qs{\theta}$. Taking $\K$ trivial in
Proposition~\ref{prop:recovery}, and recalling that $\eps$ belongs to
every quasi-subgroup, gives $\States{\HH_\phi}\subseteq\qs{\theta}$.
For a quantum permutation group, stability under entry measurements
alone admits the vector states in \eqref{eq:word} by induction. The
same proposition then gives the same inclusion.
\end{proof}

\begin{corollary}\label{cor:allprojections}
For an idempotent $\phi\in\States{\G}$, $\qs{\phi}$ is stable
under all bidual projection collapses if and only if $\phi$ is Haar.
\end{corollary}
\begin{proof}
Stability gives
$\qs{\phi}=\mc{\qs{\phi}}=\States{\HH_\phi}=\qs{h_{\HH_\phi}}$.
Two idempotents with the same quasi-subgroup coincide. The converse follows
from \cite[Theorem~2.23(i)]{analysis}.
\end{proof}

\begin{corollary}\label{cor:generated}
For $\varphi\in\States{\G}$ one has
\[
   \langle\varphi\rangle=\HI(\pi_\varphi),\qquad
   \mc{\qs{\phi_\varphi}}=\States{\langle\varphi\rangle}.
\]
This state space is the quasi-subgroup generated by all the single
collapses in \eqref{eq:collapses}. In the quantum permutation case it
is also generated by all finite successions of entry measurements
of $\varphi$, including the empty succession.
\end{corollary}
\begin{proof}
Apply \eqref{eq:single}, Theorem~\ref{main:C} and
Proposition~\ref{prop:recovery} with $\K$ trivial.
\end{proof}

For a state $\varphi$ on a different completion $A$, these subgroup
statements apply to $\varphi\circ q_{\mathrm u}$. They concern states on
the universal algebra. To study the powers of $\varphi$ itself one can
work directly on $A$.

\section{The quasi-subgroup generated by a random walk}\label{sec:quasi}
Let $A=C(\G)$ be any of the completions of Section~\ref{sec:foundations}.
For an idempotent $\phi$, $\qs{\phi}$ is a Pal set with invariant state
$\phi$. There can be smaller Pal sets with the same invariant state.
For example $\{h\}$ and $\mathbb S_h=\mathcal S(A)$ have the same
invariant state.

The random walk driven by $\varphi\in\mathcal S(A)$ has state
$\varphi^{\star n}$ at time $n\geq1$. The smallest Pal set containing
$\varphi$ is
\[
 \mathbb P_\varphi=
 \overline{\operatorname{conv}\{\varphi^{\star n}:n\geq1\}}^{\,w^*}.
\]

By Lemma~\ref{lem:fixed}(ii) its invariant state is $\phi_\varphi$.
The quasi-subgroup generated by $\varphi$ is $\mathbb S_{\phi_\varphi}$.
Thus the two sets associated with $\varphi$ are respectively the smallest
Pal set containing $\varphi$ and the largest Pal set having the same
invariant state.

\begin{definition}\label{def:irreducible}
The walk is \emph{irreducible} if $\varphi$ belongs to no proper
quasi-subgroup. It is \emph{ergodic} if $\varphi^{\star n}\to h$ weak-$*$.
\end{definition}

More generally, the walk is \emph{irreducible relative to}
$\mathbb S_\phi$ if this is the smallest quasi-subgroup containing
$\varphi$, equivalently if $\phi_\varphi=\phi$. For example, the walk
\eqref{eq:origin} is irreducible relative to $\mathbb S_{\phi_r}$
and reducible on $S_N^+$. In this case even the ordinary powers
converge to $\phi_r$ by Proposition~\ref{prop:loss}.

\subsection{The stochastic operator}
Following \cite[Section~2]{McCarthy2021}, put
$T_\rho=(\rho\otimes\id)\Delta$. For a compact group $G$ this reads
$T_\rho f(t)=\int_G f(st)\,d\rho(s)$. The stochastic operator $T_\rho$
is unital, completely positive, contractive and Haar preserving.
As $T_\rho T_\sigma(a)=(\sigma\otimes\rho\otimes\id)(\Delta\otimes\id)\Delta(a)$,
coassociativity gives
\begin{equation}\label{eq:composition}
 T_\rho T_\sigma=T_{\sigma\star\rho},\qquad
 T_\varphi^n=T_{\varphi^{\star n}},\qquad
 (T_\rho\otimes\id)\Delta=\Delta T_\rho.
\end{equation}
For $a\in\mathcal O(\G)$, $\varepsilon(T_\rho(a))=\rho(a)$.

For each $\alpha\in\Irr(\G)$ take a representative irreducible
unitary representation $u^\alpha=(u^\alpha_{ij})\in M_{d_\alpha}(A)$.
Its coefficients satisfy
\[
 \Delta(u^\alpha_{ij})=\sum_{k=1}^{d_\alpha}u^\alpha_{ik}\otimes u^\alpha_{kj}.
\]
Over all $\alpha,i,j$ they form a basis of $\mathcal O(\G)$.
Haar vanishes on the coefficients of a non-trivial irreducible
representation. Define the Fourier matrices by
\[
 M_\alpha(\rho)=M_{u^\alpha}(\rho)=(\rho(u^\alpha_{ij}))_{i,j=1}^{d_\alpha},
 \qquad M_\alpha=M_\alpha(\varphi).
\]

These are the contractions of Section~\ref{ss:matrices}. In particular
$M_\alpha(\rho\star\sigma)=M_\alpha(\rho)M_\alpha(\sigma)$, so
\begin{equation}\label{eq:coefficient-iterate}
 \varphi^{\star n}(u^\alpha_{ij})=(M_\alpha^n)_{ij},\qquad
 T_\varphi^n(u^\alpha_{ij})=\sum_k (M_\alpha^n)_{ik}u^\alpha_{kj}.
\end{equation}

For later use, if $(\rho_i)$ is a net in $\mathcal S(A)$ and
$\rho\in\mathcal S(A)$, then
\begin{equation}\label{eq:convergence}
 \rho_i\xrightarrow{w^*}\rho
 \quad\Longleftrightarrow\quad
 M_\alpha(\rho_i)\to M_\alpha(\rho)\ \text{for all }\alpha
 \quad\Longleftrightarrow\quad T_{\rho_i}\to T_\rho
 \ \text{in point-norm}.
\end{equation}
The first equivalence follows from the basis property and density,
as all states have norm one. The second follows on each coefficient
space from the formula for $T_{\rho_i}(u^\alpha_{kj})$. In one direction
use contractivity to extend norm convergence to each $a\in A$.
In the other, fix $j$. The $u^\alpha_{kj}$ are linearly independent,
so norm convergence in their finite-dimensional span gives convergence
of each coordinate. This avoids applying the counit on $A$.

\subsection{Peripheral eigenvalues and fixed points}
In their study of convolution operators, Franz and Skalski
\cite[Theorem~2.2 and Proposition~2.5]{FranzSkalski2008Ergodic}
obtain a mean ergodic theorem for normal states in the von Neumann
algebra setting. They ask in \cite[\S4]{FranzSkalski2008Ergodic} about
ordinary powers without symmetry and suggest the use of Fourier analysis.
Here convergence on $A$ can be read from finite matrices.

An eigenvalue $\lambda$ of a Fourier matrix is called
\emph{peripheral} if $|\lambda|=1$. No normality of the Fourier matrices is
assumed.

\begin{lemma}\label{lem:contraction}
Write $P_{\alpha,\lambda}$ for the orthogonal projection onto
$\ker(M_\alpha-\lambda I)$, taken to be zero if $\lambda$ is not an
eigenvalue. For $\lambda\in\T$ these eigenspaces are mutually
orthogonal and reducing. For $n\geq1$,
\begin{equation}\label{eq:asymp-matrix}
 M_\alpha^n=
 \sum_{\lambda\in\sigma(M_\alpha)\cap\T}\lambda^nP_{\alpha,\lambda}
 +R_{\alpha,n},\qquad
 \lim_{n\to\infty}\|R_{\alpha,n}\|=0 .
\end{equation}
In particular the Ces\`aro means of the positive powers of $M_\alpha$
converge to $P_{\alpha,1}$.
\end{lemma}
\begin{proof}
Write $M=M_\alpha$. If $M\xi=\lambda\xi$, $|\lambda|=1$, then
\[
 \langle\xi,(I-M^*M)\xi\rangle=\|\xi\|^2-\|M\xi\|^2=0.
\]

Thus $(I-M^*M)^{1/2}\xi=0$ and
$\xi=M^*M\xi=\lambda M^*\xi$, whence $M^*\xi=\overline\lambda\xi$.
The eigenspace reduces $M$. For $M\zeta=\mu\zeta$ with $|\mu|=1$,
\[
 \mu\langle\xi,\zeta\rangle=\langle\xi,M\zeta\rangle
   =\langle M^*\xi,\zeta\rangle=\lambda\langle\xi,\zeta\rangle,
\]
giving orthogonality when $\mu\ne\lambda$. The orthogonal complement
of the sum of these eigenspaces is reducing. If non-zero, the restriction
to it has spectral radius less than one, since any eigenvector of modulus
one would already be in the sum. Its powers tend to zero by the spectral
radius formula. Extended by zero these give $R_{\alpha,n}$. Averaging
\eqref{eq:asymp-matrix} kills the phases $\lambda\ne1$, since the
partial sums of $\lambda^n$ are bounded.
\end{proof}

Classically Kawada--It\^o \cite[Theorem~7]{ki} proved Ces\`aro
convergence to Haar when the support generates the group. In the
present setting Lemma~\ref{lem:fixed} identifies the limit for any
driving state.

\begin{theorem}\label{thm:cesaro}
The invariant state of $\mathbb P_\varphi$ is
\[
 \phi_\varphi=w^*\text{-}\lim_{n\to\infty}
       \frac1n\sum_{k=1}^n\varphi^{\star k},
 \qquad M_\alpha(\phi_\varphi)=P_{\alpha,1}.
\]
The smallest quasi-subgroup containing $\varphi$ is $\mathbb S_{\phi_\varphi}$.
In particular
\[
 \text{the walk is irreducible}
 \quad\Longleftrightarrow\quad\phi_\varphi=h
 \quad\Longleftrightarrow\quad\Fix(T_\varphi)=\C1 .
\]
\end{theorem}
\begin{proof}
The existence, invariance and minimality assertions are
Lemma~\ref{lem:fixed}(ii) for $U=u^\alpha$. For clarity, if
$\varphi\in\mathbb S_\phi$, then $\phi$ absorbs all the averages of the
powers, hence $\phi_\varphi\star\phi=\phi=\phi\star\phi_\varphi$. Thus
$\mathbb S_{\phi_\varphi}\subseteq\mathbb S_\phi$ by associativity as in
Section~\ref{ss:generate}. In particular, irreducibility is equivalent
to $\mathbb S_{\phi_\varphi}=\mathcal S(A)=\mathbb S_h$, hence to
$\phi_\varphi=h$ by uniqueness of the invariant state.

By~\eqref{eq:convergence} the Ces\`aro means of $T_\varphi^k$ converge
in point-norm to $T_{\phi_\varphi}$. Every fixed point is preserved by
these averages, and absorption gives $T_\varphi T_{\phi_\varphi}=T_{\phi_\varphi}$.
Thus $T_{\phi_\varphi}(A)=\Fix(T_\varphi)$. If $\phi_\varphi=h$ this is $\C1$.
Conversely, if the range is scalar, Haar preservation forces
$T_{\phi_\varphi}(a)=h(a)1$. For $a\in\Pol(\G)$
this gives $\phi_\varphi(a)=\eps(T_{\phi_\varphi}(a))=h(a)$. Density gives
$\phi_\varphi=h$ on $A$.
\end{proof}

\begin{proposition}\label{prop:fourier-convergence}
The convolution powers converge weak-$*$ if and only if $1$ is the only
peripheral eigenvalue amongst the $M_\alpha$. In this case the limit is
$\phi_\varphi$, and $T_\varphi^n\to T_{\phi_\varphi}$ in point-norm.
\end{proposition}
\begin{proof}
If the powers converge, their limit is the Ces\`aro limit. An eigenvalue
$\lambda\in\T$ would require convergence of $\lambda^n$, so $\lambda=1$.
Conversely, if the only peripheral eigenvalue is $1$, then
\eqref{eq:asymp-matrix} gives $M_\alpha^n\to P_{\alpha,1}$ for every
$\alpha$. Apply~\eqref{eq:convergence}.
\end{proof}

The walk will be called \emph{aperiodic} when the spectral condition
of Proposition~\ref{prop:fourier-convergence} holds. Thus ergodicity
is equivalent to irreducibility and aperiodicity. For reducible walks
aperiodicity refers to convergence to the generated idempotent.

\section{The ergodic theorem}\label{sec:peripheral}

In the proof of Kawada--It\^o \cite[Theorem~8, pp.~987--990]{ki}
the obstruction to convergence comes from an invariant line.
Suppose that the support of a probability measure $\nu$ generates
a compact group $G$ as a closed subgroup. If a unitary representation
$U$ has a unit vector $\xi$ with
$\int_G U(s)\xi\,d\nu(s)=\lambda\xi$, $|\lambda|=1$, then
\[
 \int_G\|U(s)\xi-\lambda\xi\|^2\,d\nu(s)=0 .
\]
Thus $U(s)\xi=\lambda\xi$ on the support. The line $\C\xi$ is invariant
under $G$, so the action on it is a character. In particular, if $U$
is irreducible it is one-dimensional.

A group-like unitary is a one-dimensional unitary representation
of $\G$, i.e.\ a unitary $v$ with $\Delta(v)=v\otimes v$.
In particular $v\in\mathcal O(\G)$, and
\[
 T_\varphi(v)=\varphi(v)v,\qquad \varphi^{\star n}(v)=\varphi(v)^n .
\]
If $v\ne1$, then $h(v)v=h(v)1$ gives $h(v)=0$. Thus $|\varphi(v)|=1$
prevents convergence to Haar. Conversely, for an irreducible walk,
how does an eigenvalue of modulus one of a matrix $M_\alpha$ give
rise to such a unitary?

\subsection{Eigenfunctions of the stochastic operator}
For $|\lambda|=1$, the equation $T_\varphi(x)=\lambda x$ is a fixed
point equation for the convolution operator associated to
$\overline\lambda\varphi$. Neufang, Salmi, Skalski and Spronk
\cite{NSSS2021} study such fixed spaces. For a non-degenerate
contractive functional a non-zero fixed point in their universal space of left uniformly
continuous functions gives a group-like unitary
\cite[Theorem~2.7]{NSSS2021}. Under the same non-degeneracy assumption, in the compact case the fixed space
in $L^\infty(\G)$ is zero or the span of a group-like unitary in
$C_{\mathrm r}(\G)$ \cite[Corollary~4.6]{NSSS2021}.

Here the argument starts on $\Pol(\G)$, where Haar is faithful.
This allows irreducibility to be used in place of non-degeneracy
on the universal algebra (Remark~\ref{prop:nondegenerate-completion}).

\begin{lemma}\label{lem:polynomial-md}
Let $x\in\mathcal O(\mathbb G)$ satisfy $T_\varphi(x)=\lambda x$, where
$|\lambda|=1$. Then
\[
 T_\varphi(x^*x)=x^*x,\qquad T_\varphi(xx^*)=xx^*,
\]
and $x$ belongs to the multiplicative domain of $T_\varphi$.
\end{lemma}
\begin{proof}
The Schwarz inequality for a unital completely positive map gives
\[
 d:=T_\varphi(x^*x)-T_\varphi(x)^*T_\varphi(x)
   =T_\varphi(x^*x)-x^*x\geq0.
\]
Now $d$ is regular since $T_\varphi$ maps regular functions to regular
functions. Also $h(d)=h(T_\varphi(x^*x))-h(x^*x)=0$. Therefore $d=0$
by~\eqref{eq:regular-faithful}, even if $h$ is not faithful on $A$.
Applying the same argument to $x^*$, with eigenvalue $\overline\lambda$,
gives equality also for $xx^*$. To see the multiplicative domain
criterion here, put $D(b,c)=T_\varphi(b^*c)-T_\varphi(b)^*T_\varphi(c)$.
For every state $\rho$, $\rho D$ is a positive sesquilinear form.
Since $D(x,x)=D(x^*,x^*)=0$, Cauchy--Schwarz and separation by states
give $D(x^*,a)=D(a^*,x)=0$ for all $a\in A$. That is,
\[
 T_\varphi(xa)=T_\varphi(x)T_\varphi(a),\qquad
 T_\varphi(ax)=T_\varphi(a)T_\varphi(x).
\]
\end{proof}

\begin{proposition}\label{prop:peripheral-group-like}
Suppose that $\phi_\varphi=h$. For each $\lambda\in\mathbb T$, the regular
$\lambda$-eigenspace of $T_\varphi$ is either zero or one-dimensional. If it is
non-zero, it is spanned by a unique group-like unitary $v$ satisfying
\[
 \Delta(v)=v\otimes v,\qquad \varphi(v)=\lambda.
\]
For $\lambda=1$ this unitary is $1$.
\end{proposition}
\begin{proof}
Let $x\ne0$ be a regular eigenvector. The preceding lemma shows that
$x^*x$ and $xx^*$ are fixed. Since the Ces\`aro means of $T_\varphi$ converge
pointwise in norm to $a\mapsto h(a)1$, there are scalars $c,d>0$ such that
\[
 x^*x=c1,\qquad xx^*=d1.
\]

Both scalars are strictly positive since $x^*x$ and $xx^*$ are
positive and neither vanishes. By associativity,
$dx=(xx^*)x=x(x^*x)=cx$, so $c=d$ without any traciality assumption.
Replacing $x$ by $x/\sqrt c$ gives a unitary.

If $y$ is another regular $\lambda$-eigenvector, the multiplicative-domain
identity gives
\[
 T_\varphi(x^*y)=T_\varphi(x)^*T_\varphi(y)=x^*y.
\]
Thus $x^*y$ is scalar, and $y$ is a scalar multiple of $x$.

Write $\Delta(x)=\sum_i a_i\otimes b_i$ in
$\mathcal O(\G)\odot\mathcal O(\G)$, choosing the $b_i$ linearly
independent. By~\eqref{eq:composition},
\[
 \sum_i T_\varphi(a_i)\otimes b_i
 =\Delta(T_\varphi(x))=\lambda\sum_i a_i\otimes b_i .
\]

Apply $\id\otimes\ell_i$, where $\ell_i$ is the coordinate functional
$\ell_i(b_j)=\delta_{ij}$ on the finite-dimensional span of the $b_j$.
This gives $T_\varphi(a_i)=\lambda a_i$, so each $a_i$ is a scalar
multiple of $x$. Hence $\Delta(x)=x\otimes z$ for some $z\in\Pol(\G)$.
Applying the algebraic counit on the first leg gives $x=\eps(x)z$.
As the algebraic counit is a $*$-homomorphism,
$|\varepsilon(x)|=1$. Substituting $z=x/\varepsilon(x)$ gives
\[
 v=\frac{x}{\varepsilon(x)}
 \quad\hbox{satisfies}\quad
 \Delta(v)=v\otimes v.
\]
Now $T_\varphi(v)=\varphi(v)v=\lambda v$. A group-like element has counit one,
so the normalisation also proves uniqueness. Finally, the only scalar group-like unitary is $1$.
\end{proof}

\begin{remark}\label{prop:nondegenerate-completion}
Call $\varphi$ non-degenerate on $A$ if for each $0\ne a\in A_+$,
$\varphi^{\star n}(a)>0$ for some $n\geq1$. By Wang
\cite[Lemma~3.3]{wangmodel} this implies $\phi_\varphi=h$, and the
converse holds when $h$ is faithful on $A$. To see the connection with
regular eigenfunctions, take a regular fixed point $x$.
Lemma~\ref{lem:polynomial-md} gives a positive fixed point
$b=(x-\varepsilon(x)1)^*(x-\varepsilon(x)1)$. For every $n\geq1$,
\[
 \varphi^{\star n}(b)=\varepsilon(T_\varphi^n(b))=\varepsilon(b)=0 .
\]
Non-degeneracy gives $b=0$, so $x$ is scalar. The regular fixed
points are dense in the fixed space, by applying $T_{\phi_\varphi}$ to
regular approximations. Conversely, if $\phi_\varphi=h$ and $h$ is
faithful, the averages of $\varphi^{\star n}(a)$ tend to $h(a)>0$.

For $\overline\lambda\varphi$ pulled back to the universal algebra,
both absolute values in the non-degeneracy condition of
\cite{NSSS2021} are the pullback of $\varphi$. The test there is on
\emph{all} non-zero positive elements of $C_{\mathrm u}(\G)$.
In finite dimension the preceding group-like conclusion is therefore
already available from their results. On the universal
algebra of a non-coamenable compact quantum group, $\varphi=h$ is
irreducible but every power vanishes on the positive elements of
the non-zero Haar kernel.
\end{remark}

\subsection{Classical quotients}
A \emph{classical quotient} $q:\G\to K$ is given by a compact group
$K$ and an injective unital $*$-homomorphism
\[
 q^*:C(K)\longrightarrow A,\qquad
 \Delta q^*=(q^*\otimes q^*)\Delta_K .
\]
Write $q_*\varphi=\varphi\circ q^*$. Classically $q^*f=f\circ q$, and $q^*$
is injective precisely when $q$ is surjective.

A compact group topologically generated by a single element is
\emph{monothetic}. It is abelian, by continuity of multiplication.
The following elementary fact will also be used for limit states.

\begin{lemma}\label{lem:positive-tails}
If $g$ topologically generates a compact group $K$, then
$\{g^n:n\geq N\}$ is dense in $K$ for each $N\geq1$.
\end{lemma}
\begin{proof}
Given a neighbourhood $U$ of the identity, choose an open neighbourhood
$V$ with $V^{-1}V\subseteq U$. Finitely many left translates of $V$
cover $K$, so two terms of $1,g^N,g^{2N},\ldots$ lie in the same
translate. Their quotient gives $g^{jN}\in U$ for some $j\geq1$.
Thus arbitrarily late powers approximate the identity. Multiplying
by $g^k$, $k\in\Z$, gives the assertion for every $g^k$ and hence
for $K$.
\end{proof}

For an irreducible walk, the group-like unitaries on which the
driving state has modulus one determine a single classical
quotient accounting for all point mass images.

\begin{theorem}[The monothetic quotient]\label{thm:deterministic-factor}
Suppose $\phi_\varphi=h$ and define
\[
 D_\varphi=\{v\in\mathcal O(\mathbb G):
   v\text{ unitary},\ \Delta(v)=v\otimes v,\ |\varphi(v)|=1\}.
\]
Then $D_\varphi$ is an abelian group and
$\chi_\varphi:D_\varphi\to\mathbb T$, $\chi_\varphi(v)=\varphi(v)$, is an injective
group homomorphism. Give $D_\varphi$ the discrete topology and put
$K=\widehat{D_\varphi}$. There is an injective unital coproduct-preserving
$*$-homomorphism
\[
 \iota:C(K)\longrightarrow A
\]
whose range is the $\mathrm C^*$-algebra generated in $A$ by $D_\varphi$, and
\[
 \varphi\circ\iota=\delta_{s_0},\qquad s_0=\chi_\varphi\in K.
\]
The powers of $s_0$ are dense in $K$. If $j:C(L)\to A$ defines
any classical quotient on which the image of $\varphi$ is a point mass,
then $j(C(L))\subseteq\iota(C(K))$.
\end{theorem}
\begin{proof}
For $v\in D_\varphi$ one has
\[
  \varphi(v^*v)=1=|\varphi(v)|^2=\varphi(vv^*).
\]
Thus $v$ is in the multiplicative domain of the \emph{state} $\varphi$.
In particular $\varphi(vw)=\varphi(v)\varphi(w)$ and
$\varphi(v^{-1})=\overline{\varphi(v)}$ for $v,w\in D_\varphi$.
Since $\Delta$ is a $*$-homomorphism, $vw$ and $v^{-1}$ are also
group-like, with values of modulus one. Hence $D_\varphi$ is a group and
$\chi_\varphi$ a homomorphism. If $\chi_\varphi(v)=1$, all powers of $\varphi$
take value one at $v$. Taking Ces\`aro means gives $h(v)=1$, whence
$v=1$ by Haar invariance. Thus $\chi_\varphi$ is injective, so $D_\varphi$
is abelian.

With the topology of pointwise convergence, the homomorphisms
$t:D_\varphi\to\T$ form the compact abelian group $K$. Write
$\widehat v(t)=t(v)$. The characters of the commutative full group
$\mathrm C^*$-algebra $C^*(D_\varphi)$ are exactly these $t$, and its
Gelfand transform sends the canonical unitary at $v$ to $\widehat v$.
The representation $D_\varphi\to\mathcal U(A)$, $v\mapsto v$, therefore
induces a unital $*$-homomorphism
\[
         \iota:C(K)\longrightarrow A,\qquad \widehat v\longmapsto v .
\]
The coproducts agree on the generators. Also $h(\iota(\widehat v))$
is one for $v=1$ and zero otherwise, so $h\circ\iota$ is Haar on $K$
by density of the span of the $\widehat v$. A non-zero positive
continuous function on $K$ is bounded below by a positive constant
on some non-empty open set. This set has positive Haar measure, as
finitely many of its translates cover $K$. Thus $h\circ\iota$ is
faithful, proving injectivity of $\iota$ even if $h$ is not faithful
on $A$. Finally,
$\varphi(\iota(\widehat v))=\chi_\varphi(v)=\widehat v(s_0)$ gives
$\varphi\circ\iota=\delta_{s_0}$.

By Pontryagin duality \cite[Theorem~14.14]{EFHN}, every character of
$K$ has the form $\widehat v$ for $v\in D_\varphi$. If it is trivial on
$K_0=\overline{\langle s_0\rangle}$, then $\chi_\varphi(v)=1$, so $v=1$.
Were $K/K_0$ non-trivial, a character separating a non-identity point
from the identity would pull back to a non-trivial character trivial
on $K_0$. Thus $K_0=K$, and the positive powers are dense by
Lemma~\ref{lem:positive-tails}.

For maximality, suppose $j:C(L)\to A$ defines a classical quotient
with $\varphi\circ j=\delta_\ell$. The state $h\circ j$ is Haar on $L$. Indeed,
\[
 j\big((\id\otimes(h\circ j))\Delta_L(f)\big)
   =(\id\otimes h)\Delta(j(f))=h(j(f))1
\]
and similarly on the other side. By injectivity, the Haar invariance
identities hold in $C(L)$. Since $\varphi^{\star k}\circ j=\delta_{\ell^k}$
and $\phi_\varphi=h$, the Ces\`aro means of these point masses converge
to Haar on $L$. Every continuous function vanishing on
$\overline{\langle\ell\rangle}$ integrates to zero against the means,
hence against Haar. Full support of Haar forces
$\overline{\langle\ell\rangle}=L$. In particular $L$ is abelian.
For each character $\gamma$ of $L$, $j(\gamma)$ is group-like and
$\varphi(j(\gamma))=\gamma(\ell)$ has modulus one. Thus $j(\gamma)\in D_\varphi$.
The characters span a dense subalgebra of $C(L)$, proving the inclusion.
\end{proof}

A single non-trivial $v\in D_\varphi$ gives a finite cyclic quotient or a
circle quotient according as $v$ has finite or infinite order. The
quotient accounting for \emph{all} the $v$ can be larger. For example,
if $1,\theta_1,\theta_2$ are rationally independent, the point
$(e^{2\pi i\theta_1},e^{2\pi i\theta_2})$ generates a dense subgroup
of $\T^2$, since no non-trivial character is one at this point.
Let $\nu$ be the point mass there. Its Ces\`aro means converge
to Haar, since on each non-trivial character they are the means of
powers of a number of modulus one different from one. The characters
span a dense subalgebra, so the walk is irreducible. The identity map
already gives a quotient with a point mass image, whence $K=\T^2$.

\subsection{Convergence to Haar}
\begin{mainresult}[Ergodic theorem for compact quantum groups]\label{thm:compact-ergodic}
Let $\varphi\in\mathcal S(A)$, where $A=C(\G)$ is any of the completions
in Section~\ref{sec:foundations}. The following are equivalent.

\begin{enumerate}
\item $\varphi^{\star n}\longrightarrow h$ in the weak-$*$ topology,
\item $T_\varphi^n(a)\longrightarrow h(a)1$ in norm for every $a\in A$,
\item $\phi_\varphi=h$ and $|\varphi(v)|<1$ for every non-trivial group-like
unitary $v\in\mathcal O(\mathbb G)$,
\item $M_\alpha$ has spectral radius strictly less than one for each
non-trivial $\alpha\in\Irr(\G)$,
\item $\varphi$ belongs to no proper quasi-subgroup and there is no
non-trivial classical quotient of $\G$ on which the image of $\varphi$
is a point mass.
\end{enumerate}
\end{mainresult}

\begin{proof}
The equivalence of (i) and (ii) follows from~\eqref{eq:convergence},
as $T_h(a)=h(a)1$. By Theorem~\ref{thm:cesaro} the first condition
in (iii) says precisely that the walk is irreducible.

If (i) holds, the Ces\`aro means of the powers converge to $h$. For a non-trivial group-like
unitary, Haar invariance gives $h(v)=0$, whereas
$\varphi^{\star n}(v)=\varphi(v)^n$. Thus $|\varphi(v)|<1$, proving (iii).

Conversely suppose (iii). For a non-trivial irreducible $u^\alpha$, the matrix
$M_\alpha$ has no eigenvalue $1$, because its Ces\`aro projection is zero.
Suppose that $M_\alpha$ has an eigenvalue $\lambda\in\T$. The
transpose of $M_\alpha$ has the same characteristic polynomial,
so there is a non-zero row vector $c$ satisfying
$cM_\alpha=\lambda c$. Fix $j$. By linear independence of the
coefficients, $x=\sum_i c_i u^\alpha_{ij}\ne0$, and
\[
 T_\varphi(x)=\sum_{i,k}c_i(M_\alpha)_{ik}u^\alpha_{kj}
         =\sum_k(cM_\alpha)_k u^\alpha_{kj}=\lambda x.
\]
Here $\lambda\ne1$.
Proposition~\ref{prop:peripheral-group-like} produces a non-trivial
group-like unitary $v$ with $\varphi(v)=\lambda$, contradicting (iii).
This proves (iv).

Under (iv), $M_\alpha^n\to0$ on each non-trivial irreducible,
while on the trivial representation the matrix is $(1)$. These are
the Fourier matrices of $h$, so \eqref{eq:convergence} gives (i).
Each regular function involves only finitely many matrices. No
uniform spectral gap is needed.

Finally, if (i) holds, the walk is irreducible. If $q_*\varphi=\delta_s$
on a quotient $K$, the powers $\delta_{s^n}$ converge weak-$*$ to
Haar on $K$, by the restriction calculation in
Theorem~\ref{thm:deterministic-factor}. The point masses are weak-$*$
closed, being the continuous image of $K$. Haar can be a point mass
only on the trivial group. This proves (v). Conversely (v) gives
$\phi_\varphi=h$. If (iii) fails, then $D_\varphi\ne\{1\}$, and
Theorem~\ref{thm:deterministic-factor} supplies a non-trivial
quotient with a point mass image, contradicting (v).
\end{proof}

\begin{corollary}\label{cor:no-group-likes}
If $\mathbb G$ has no non-trivial one-dimensional unitary representations,
then every irreducible walk on $\mathbb G$ converges weak-$*$ to Haar.
\end{corollary}

\subsection{Continuous eigenfunctions}
For a cyclic partition the projections belong initially to $A$.
To apply the counit it suffices to prove the following.

\begin{proposition}\label{prop:continuous-peripheral}
Suppose $\phi_\varphi=h$. Every $x\in A$ satisfying
$T_\varphi(x)=\lambda x$, $|\lambda|=1$, is regular. The full eigenspace
in $A$ is therefore the eigenspace described in
Proposition~\ref{prop:peripheral-group-like}.
\end{proposition}
\begin{proof}
For $\lambda\in\mathbb T$, define
\[
 Q_{\lambda,n}=\frac1n\sum_{k=1}^n\lambda^{-k}T_\varphi^k.
\]
These maps have norm at most one. On a column of $u^\alpha$ the
matrix in~\eqref{eq:coefficient-iterate} is replaced by
\[
 \frac1n\sum_{k=1}^n\lambda^{-k}M_\alpha^k
       \longrightarrow P_{\alpha,\lambda}.
\]
Indeed apply Lemma~\ref{lem:contraction} to $\overline\lambda M_\alpha$.
Thus for $b\in\mathcal O(\G)$ the limit $Q_\lambda(b)$ exists and
is regular. Since $P_{\alpha,\lambda}M_\alpha=\lambda P_{\alpha,\lambda}$,
$T_\varphi Q_\lambda(b)=\lambda Q_\lambda(b)$. By contractivity and
density $Q_{\lambda,n}$ converges in point-norm on $A$ to a map
$Q_\lambda$. Its range lies in the closure of the regular
$\lambda$-eigenspace. By Proposition~\ref{prop:peripheral-group-like}
this space has dimension at most one and is already closed.
For a continuous $\lambda$-eigenvector $x$, one has $Q_{\lambda,n}(x)=x$
for each $n$. Thus $x=Q_\lambda(x)$ is regular.
\end{proof}

\section{Cyclic partitions and the finite ergodic theorem}\label{sec:cyclic-quotient}
The question in \cite[\S4.3]{McCarthy2021} is whether the projections
in a cyclic partition have the same coproduct as the indicators of
singletons in the function algebra of a cyclic group. The regularity result just proved allows the algebraic
counit to be used to number the projections.

\subsection{The cyclic coproduct formula}

Following the shift condition of Fagnola--Pellicer
\cite[Proposition~4.1]{FagnolaPellicer2009}, let
$p_0,\dots,p_{d-1}\in A$ be non-zero, pairwise orthogonal
projections with sum $1$. Such a partition of unity is
\emph{$T_\varphi$-cyclic} if $T_\varphi(p_j)=p_{j-1}$, with indices modulo
$d$. Equivalently,
\[
 T_\varphi(p_j A p_j)\subseteq p_{j-1} A p_{j-1}
 \qquad (j\in\Z_d).
\]
Indeed, if $T_\varphi(p_j)=p_{j-1}$, $p_j$ is in the multiplicative
domain of $T_\varphi$. Conversely, the inclusions imply
$T_\varphi(p_j)\leq p_{j-1}$, and the differences sum to zero.

The distinction between inclusion and equality matters here.
Definition~2.6 of Fagnola--Pellicer \cite{FagnolaPellicer2009} and
\cite[Definition~4.1]{McCarthy2021} display equality of the corner
images. The shift condition only gives inclusion. The counterexample in the Lean formalisation
notes for the finite paper \cite[Formalization Notes, item~1]{FormalPapers}
is particularly simple. On $\Z_4$ take the state $\varphi$ associated with
$(\delta_1+\delta_3)/2$.
The support generates $\Z_4$, and
\[
 (T_\varphi f)(j)=\tfrac12\big(f(j+1)+f(j+3)\big)=(T_\varphi f)(j+2).
\]
Thus $T_\varphi$ interchanges the parity projections but maps each
two-dimensional parity corner onto the one-dimensional space of
multiples of the opposite projection.

\begin{mainresult}[Cyclic coproduct formula]\label{thm:cyclic-coproduct}
Let the walk driven by $\varphi$ be irreducible. Every finite continuous $T_\varphi$-cyclic partition
consists of regular functions. After a cyclic relabelling it satisfies
\begin{equation}\label{eq:cyclic-coproduct}
 \boxed{\displaystyle
 \Delta(p_j)=\sum_{i=0}^{d-1}p_i\otimes p_{j-i}.}
\end{equation}
In addition,
\[
 \varepsilon(p_j)=\delta_{j0},\quad
 \varphi(p_j)=\delta_{j1},\quad h(p_j)=\frac1d.
\]
Their span is a Hopf $*$-subalgebra isomorphic to $C(\mathbb Z_d)$,
with $q_*\varphi=\delta_1$ on this quotient.
Conversely, an element of order $d$ in $D_\varphi$ determines such a partition.
\end{mainresult}
\begin{proof}
The Fourier unitary associated to a cyclic partition is used in
\cite[Lemma~4.2 and Theorem~4.3]{FagnolaPellicer2009}.
For the classical group $\Z_d$ the character $j\mapsto\omega^j$,
where $\omega=e^{2\pi i/d}$, distinguishes all $d$ points. Form the
corresponding linear combination of the projections,
\[
 v=\sum_{j=0}^{d-1}\omega^j p_j .
\]
Orthogonality gives $v^*v=vv^*=\sum_jp_j=1$ and
$v^r=\sum_j\omega^{jr}p_j$. Moreover
\[
 T_\varphi(v)=\sum_j\omega^jp_{j-1}
          =\sum_i\omega^{i+1}p_i=\omega v.
\]
By Proposition~\ref{prop:continuous-peripheral}, $v\in\mathcal O(\G)$.
The individual $p_j$ can be recovered from $v$. Indeed,
\begin{equation}\label{eq:cyclic-fourier}
 \frac1d\sum_{r=0}^{d-1}\omega^{-jr}v^r
 =\sum_{\ell=0}^{d-1}\left(\frac1d
   \sum_{r=0}^{d-1}\omega^{(\ell-j)r}\right)p_\ell=p_j.
\end{equation}
In particular the $p_j$ belong to $\mathcal O(\G)$.
The counit takes the value one on
exactly one of these projections. A cyclic relabelling makes that
projection $p_0$. With $v$ formed anew from the relabelled
projections, $T_\varphi(v)=\omega v$ still holds and $\varepsilon(v)=1$.
Proposition~\ref{prop:peripheral-group-like} now gives
$\Delta(v)=v\otimes v$.

Using~\eqref{eq:cyclic-fourier} a second time gives
\begin{align*}
 \Delta(p_j)
 &=\frac1d\sum_{r=0}^{d-1}\omega^{-jr}v^r\otimes v^r\\
 &=\sum_{i,\ell=0}^{d-1}
  \left(\frac1d\sum_{r=0}^{d-1}\omega^{(i+\ell-j)r}\right)
                    p_i\otimes p_\ell\\
 &=\sum_{i=0}^{d-1}p_i\otimes p_{j-i}.
\end{align*}
Only those pairs $(i,\ell)$ with $i+\ell=j$ in $\Z_d$ contribute.
The counit values have already been established, and
$\varphi(p_j)=\varepsilon(T_\varphi(p_j))=\delta_{j1}$.
Haar invariance makes all $h(p_j)$ equal, so each is $1/d$.
The coproduct, counit and antipode on their span are those of
$C(\mathbb Z_d)$, with $S(p_j)=p_{-j}$.

Conversely let $v\in D_\varphi$ have order $d$. Injectivity of $\chi_\varphi$
makes $\varphi(v)$ a primitive $d$th root of unity. Replacing $v$ by a suitable
power gives $\varphi(v)=\omega$. Define $p_j$ by the first sum in~\eqref{eq:cyclic-fourier}. Reindexing the sum gives $vp_j=\omega^jp_j$ and
$p_j^*=p_j$. Hence
\[
 p_ip_j=\frac1d\sum_{r=0}^{d-1}\omega^{(j-i)r}p_j
       =\delta_{ij}p_j,\qquad \sum_j p_j=1 .
\]
Their Haar values are $1/d$, since $h(v^r)=0$ for $0<r<d$. Thus none is zero.
Finally $T_\varphi(v^r)=\varphi(v^r)v^r=\omega^rv^r$, since $v$ is
in the multiplicative domain of $\varphi$. Substitution in
\eqref{eq:cyclic-fourier} gives $T_\varphi(p_j)=p_{j-1}$.
\end{proof}

Continue to assume irreducibility. In finite dimension distinct
group-like unitaries are Haar-orthogonal, so
$D_\varphi$ is finite. It embeds in $\T$ via $\chi_\varphi$, so is cyclic.
By Proposition~\ref{prop:peripheral-group-like} and the row
calculation in Theorem~\ref{thm:compact-ergodic}, the peripheral
eigenvalues are precisely $\chi_\varphi(D_\varphi)$. Thus for an irreducible
finite walk aperiodicity is equivalent to the absence of a cyclic
partition of length greater than one. The order of $D_\varphi$ is the
maximal period, and all other cyclic partition
lengths divide it. For an infinite compact quantum group there need not
be a maximal finite period. A cyclic partition of length $d$ exists
precisely when $D_\varphi$ has an element of order $d$. There may also be no non-trivial
finite-order element, as for an irrational rotation on the circle.

As suggested in \cite[Section~4.3]{McCarthy2021}, in the terminology of Kasprzak
\cite[Definition~1.11]{Kasprzak2018Shifts}, each $p_j$ is both a
right and a left shift of $p_0$. Multiplying~\eqref{eq:cyclic-coproduct}
on the right by $1\otimes p_j$ and by $p_j\otimes1$, respectively, gives
\[
 \Delta(p_j)(1\otimes p_j)=p_0\otimes p_j,\qquad
 \Delta(p_j)(p_j\otimes1)=p_j\otimes p_0.
\]
Taking $j=0$ recovers the group-like projection of
\cite[Theorem~4.4]{McCarthy2021}. Together the projections
give the quotient of Theorem~\ref{thm:cyclic-coproduct}. For the indicator
$1_{\{j\}}\in C(\Z_d)$,
\[
 q^*(1_{\{j\}})=p_j,\qquad
 q_*\varphi=\delta_1,\qquad q_*(\varphi^{\star n})=\delta_{n\bmod d}.
\]
Thus the position on the quotient is known with certainty at every
step. In particular, if $d>1$ the walk cannot be ergodic.

For comparison, if $\pi:C_{\mathrm u}(\G)\to C_{\mathrm u}(\mathbb H)$
defines a quantum subgroup, the algebra of right coinvariants is
\[
 \{a\in C_{\mathrm u}(\G):
          (\id\otimes\pi)\Delta(a)=a\otimes1\}.
\]
For a quotient by a normal quantum subgroup one asks that the
functions on the quotient give this full algebra, with the analogous
left coinvariants agreeing. The construction of $q^*$ used only the
cyclic partition. It does not imply this additional assertion, or
centrality of $p_0$. Both points can be checked directly on
$\widehat{S_3}$ in Section~\ref{subsec:dual-S3}.

\subsection{Comparison with finite support projections}

In finite dimension Franz--Skalski \cite[Corollary~4.2]{fs}
identified the idempotent states with the group-like projections.
In the finite ergodic theorem \cite[Propositions~3.4--3.5 and
Theorem~3.13]{McCarthy2021} these projections give the irreducibility
criterion. On the universal algebra $A=\Cu(\G)$ of a compact
quantum group, \cite[Theorem~2.19]{analysis} gives one inclusion.
If the support $p_\phi\in A^{**}$ of the idempotent $\phi$ is
group-like, then
\[
        \mathbb S_\phi\subseteq
        \{\rho\in\mathcal S(A):\omega_\rho(p_\phi)=1\}.
\]
In finite dimension equality follows from Lemma~\ref{lem:null}.

Suppose now that $A$ is finite-dimensional, so $A^{**}=A$.
The correspondence above associates to $\phi$ its support $p=p_\phi$.
Since Haar is tracial, the formulas are
\begin{equation}\label{eq:finite-idempotent-support}
 \phi(a)=\frac{h(pa)}{h(p)},\qquad
 \Delta(p)(p\otimes1)=p\otimes p
   =\Delta(p)(1\otimes p).
\end{equation}
Conversely every non-zero projection satisfying these coproduct
identities is the support of the idempotent given by the first formula.

\begin{proposition}[Finite irreducibility criterion]\label{prop:finite-support-absorption}
In finite dimension,
\[
 \mathbb S_\phi=\{\rho\in\mathcal S(A):\rho(p_\phi)=1\}
             =\{\rho:p_\rho\leq p_\phi\}.
\]
Consequently $\phi_\varphi=h$ if and only if $\varphi$ is supported on no proper
group-like projection.
\end{proposition}
\begin{proof}
Here $\Pol(\G)=A$ and $I_\rho=N_\rho=A(1-p_\rho)$, since
$\rho(x^*x)=0$ precisely when $xp_\rho=0$. Hence by Lemma~\ref{lem:null},
\[
 \rho\in\mathbb S_\phi
 \ \Longleftrightarrow\ A(1-p_\phi)\subseteq A(1-p_\rho)
 \ \Longleftrightarrow\ (1-p_\phi)p_\rho=0
 \ \Longleftrightarrow\ p_\rho\leq p_\phi .
\]
The last condition is equivalent to $\rho(p_\phi)=1$ by minimality
of the support. Since $p_\phi=1$ in \eqref{eq:finite-idempotent-support}
precisely when $\phi=h$, the criterion follows.
\end{proof}

To see the second obstruction of \cite[Definition~4.5 and Theorem~4.6]{McCarthy2021},
suppose the finite walk is irreducible but not ergodic.
Theorem~\ref{thm:cyclic-coproduct} gives $d>1$ and orthogonal
$p_0,p_1$ with $p_0$ group-like, $\varphi(p_1)=1$,
$T_\varphi(p_1)=p_0$ and $T_\varphi^d(p_1)=p_1$.
Conversely such a pair prevents ergodicity since the iterates of
$p_1$ cannot converge to a constant. These are precisely the cyclic
coset conditions in the finite theorem.

\subsection{The classical theorem}\label{sec:classical}
Theorems~7 and~8 of Kawada--It\^o \cite{ki} concern Ces\`aro means
and ordinary powers, respectively, in the compact metrisable case.
For general compact groups see Urbanik \cite{Urbanik1957},
Kloss \cite{Kloss1959} and Stromberg \cite{Stromberg1960}.
Theorem~\ref{thm:compact-ergodic} recovers the classical criterion
in the following form.
As in Section~\ref{sec:completion}, write $\varphi_\nu$ for the state
of $C(G)$ associated with $\nu$.

\begin{corollary}[Classical ergodic theorem]\label{thm:classical-compact}
Let $\nu$ be a regular Borel probability measure on a compact group $G$.
Then $\nu^{\star n}$ converges weak-$*$ to Haar probability if and
only if $\nu$ is adapted and strictly aperiodic. That is,
$\operatorname{supp}\nu$ generates $G$ as a closed subgroup and is
contained in no coset of a proper closed normal subgroup.
\end{corollary}
\begin{proof}
The idempotents are the $h_H$ for closed subgroups $H\leq G$.
For metrisable $G$ this is Kawada--It\^o \cite[Theorem~3]{ki}.
In full generality it follows at once from
\cite[Theorem~3.3]{fst}, since every left ideal of $C(G)$ is
two-sided. By the absorption calculation in the introduction,
$\varphi_\nu\in\mathbb S_{h_H}$ if and only if $\supp\nu\subseteq H$.
Thus irreducibility is adaptedness.

A quotient $q\colon G\to K$ carries $\nu$ to a point mass precisely
when $\supp\nu$ lies in one coset of $\ker q$. Conversely each
closed normal subgroup is such a kernel. Since
$\varphi_{\nu^{\star n}}=\varphi_\nu^{\star n}$, the result follows
from Theorem~\ref{thm:compact-ergodic}(v).
\end{proof}

The word \emph{normal} in the coset condition is essential
(compare the wording of \cite[Theorem~8(1)]{ki}). On $S_3$ take
$s=(12)$, $r=(123)$ and $\nu=(\delta_s+\delta_r)/2$. The support
is the coset $s\langle s^{-1}r\rangle$ of a subgroup of order two.
It generates $S_3$ and meets both cosets of $A_3$, the only proper
non-trivial normal subgroup. Thus the walk is ergodic.

\subsection{Zhang convergence and an example on the circle}\label{sec:topologies}
Haonan Zhang \cite[Proposition~4.1]{Zhang2019} proved convergence of
the convolution powers of a state on a Sekine quantum group when
its coefficient at the counit is positive. This inspired the
finite quantum group result called \emph{Zhang convergence}
in \cite[\S5.2, Theorem~5.1]{McCarthy2021}.

Suppose that the counit is bounded on $A$. For any
$\psi\in\mathcal S(A)$ and $0<t<1$,
\[
 \varphi=t\varepsilon+(1-t)\psi
 \quad\Longrightarrow\quad
 \varphi^{\star n}\xrightarrow{w^*}\phi_\psi=\phi_\varphi .
\]
Indeed $M_\alpha(\varphi)=tI+(1-t)M_\alpha(\psi)$. Its spectrum
lies in the closed disc with centre $t$ and radius $1-t$, which
meets $\T$ only at $1$. The two matrices have the same fixed vectors,
so the assertion follows from Proposition~\ref{prop:fourier-convergence}
and Theorem~\ref{thm:cesaro}.

Any faithful state $\varphi$ on $A$ drives an ergodic walk. Indeed it is non-degenerate on $A$, and
if $|\varphi(v)|=1$ for a group-like unitary $v$, then
$\varphi((v-\varphi(v)1)^*(v-\varphi(v)1))=0$, so $v=\varphi(v)1=1$.

For an irrational $\theta$ put $a=e^{2\pi i\theta}\in\T$. The walk
driven by $\delta_a$ is irreducible but its powers fail to converge,
although the connected group $\T$ has no non-trivial finite quotient.
For $\nu=(\delta_1+\delta_a)/2$ the walk is ergodic. For the coordinate
function $z$ one has
\[
 |\varphi_\nu(z^k)|=\tfrac12|1+a^k|<1\quad(k\ne0),\qquad
 \sup_{k\ne0}|\varphi_\nu(z^k)|=1.
\]
Every power has finite support, so is singular to Haar probability.
Although $T_{\varphi_\nu}^n\to T_h$ in point-norm,
\[
 \|T_{\varphi_\nu}^n-T_h\|=\|\nu^{\star n}-h\|_{C(\T)^*}=2.
\]
For the first equality use contractivity of translations for one
inequality and evaluation at the identity for the other. The total
variation distance, with the factor $1/2$, is one.

\section{The group of limit states}\label{sec:asymptotic}

Consider the random walk driven by $\delta_1$ on $\Z_2$. The limit
points of the sequence of convolution powers are $\delta_0$ and
$\delta_1$. Under convolution these form a group with identity
$\delta_0$, whereas the Ces\`aro limit is $(\delta_0+\delta_1)/2$.
Which two idempotents arise for an arbitrary $\varphi\in\mathcal S(A)$?

Write
\[
 \mathcal K_\varphi=
 \bigcap_{N\geq1}\overline{\{\varphi^{\star n}:n\geq N\}}^{\,w^*}.
\]
Taking the intersection excludes any powers which occur only at the
beginning of the walk and are isolated from the later powers.
The members of $\mathcal K_\varphi$ are precisely the weak-$*$ limits of
nets $\varphi^{\star n_i}$ with $n_i\to\infty$.
The fact that $\mathcal K_\varphi$ is a compact group follows from
the results of Numakura and Koch on compact monothetic semigroups
as presented by
Paalman-de Miranda \cite[Theorems~3.1.1--3.1.2]{Paalman1964},
applied to the weak-$*$ closure of all the powers. Here convolution is jointly continuous by Section~\ref{ss:generate}.
To identify its members, collect the peripheral eigenvalues of
\emph{all} the Fourier matrices. Put
\begin{equation}\label{eq:asymp-group}
 \mathcal E_\varphi=\bigcup_{\alpha\in\Irr(\G)}
     \bigl(\sigma(M_\alpha)\cap\T\bigr),\qquad
 g_\varphi=(\lambda)_{\lambda\in\mathcal E_\varphi},\qquad
 K_\varphi=\overline{\langle g_\varphi\rangle}\leq\T^{\mathcal E_\varphi}.
\end{equation}
The index set $\mathcal E_\varphi$ need not be countable. The product
of circles is compact in the product topology by Tychonoff's theorem,
so $K_\varphi$ is a compact group. Write
$t_\lambda$ for the coordinate of $t\in K_\varphi$ indexed by
$\lambda$. In particular $1\in\mathcal E_\varphi$ by the trivial representation.

The elements of $K_\varphi$ are tuples of complex numbers. Those of
$\mathcal K_\varphi$ are states on $A$.

\begin{theorem}\label{thm:asymptotic-group}
There is an isomorphism of compact groups $K_\varphi\to\mathcal K_\varphi$,
$t\mapsto\rho_t$, determined by
\begin{equation}\label{eq:rho-Fourier}
 M_\alpha(\rho_t)=
 \sum_{\lambda\in\sigma(M_\alpha)\cap\T} t_\lambda P_{\alpha,\lambda}.
\end{equation}
The identity is $e_\varphi=\rho_1$, a topological generator is
$\rho_{g_\varphi}=\varphi\star e_\varphi=e_\varphi\star\varphi$, and for each $a\in A$,
\begin{equation}\label{eq:tracking}
 \varphi^{\star n}(a)-\rho_{g_\varphi^n}(a)\longrightarrow0,\qquad
 \|T_\varphi^n(a)-T_{\rho_{g_\varphi^n}}(a)\|\longrightarrow0.
\end{equation}
The invariant state of the Pal set $\mathbb P_\varphi$ generated by the powers of $\varphi$
is the Haar barycentre of the group of limit states. That is, for
Haar probability $m_{K_\varphi}$ on $K_\varphi$,
\begin{equation}\label{eq:barycentre}
 \phi_\varphi(a)=\int_{K_\varphi}\rho_t(a)\,dm_{K_\varphi}(t)\qquad(a\in A).
\end{equation}
\end{theorem}
\begin{proof}
Fix $t\in K_\varphi$. For each neighbourhood $U$ of $t$ and each
integer $N\geq1$ choose $n(U,N)\geq N$ such that
$g_\varphi^{n(U,N)}\in U$, using Lemma~\ref{lem:positive-tails}.
Order these pairs by shrinking $U$ and increasing $N$. The resulting
net has $n_i\to\infty$ and $g_\varphi^{n_i}\to t$. This use of nets
requires no sequential compactness assumption.

For each $\alpha$, \eqref{eq:asymp-matrix} gives
\[
  \lim_i M_\alpha^{n_i}
   =\sum_{\lambda\in\sigma(M_\alpha)\cap\T}t_\lambda P_{\alpha,\lambda}.
\]
Thus $\varphi^{\star n_i}$ converges on $\Pol(\G)$. The estimate
\eqref{eq:density} applies to any two states of this net, so it
converges on $A$. Its limit $\rho_t$ is positive and takes value one
at the unit, as each state of the net does. Its coefficient values
determine it uniquely, independently of the chosen net. Each tail
contains the net eventually, so $\rho_t\in\mathcal K_\varphi$.

Conversely, given $\rho\in\mathcal K_\varphi$, every weak-$*$ neighbourhood
of $\rho$ meets every tail. The same choice of neighbourhoods and
lower bounds gives a net $\varphi^{\star n_i}\to\rho$ with $n_i\to\infty$.
By compactness a subnet of $g_\varphi^{n_i}$ converges to some $t\in K_\varphi$,
and the preceding calculation gives $\rho=\rho_t$.

For $\lambda\in\mathcal E_\varphi$ take a unit eigenvector $\xi$ in
a corresponding eigenspace of some $M_\alpha$. Then
$\langle\xi,M_\alpha(\rho_t)\xi\rangle=t_\lambda$ by
\eqref{eq:rho-Fourier}, proving injectivity.

The map $t\mapsto\rho_t$ is continuous on each coefficient, hence by uniform approximation at each
$a\in A$, so is a homeomorphism by compactness. Orthogonality of
the projections gives
\[
 M_\alpha(\rho_s)M_\alpha(\rho_t)=
 \sum_{\lambda\in\sigma(M_\alpha)\cap\T}s_\lambda t_\lambda
 P_{\alpha,\lambda}=M_\alpha(\rho_{st}).
\]
It follows that $\rho_s\star\rho_t=\rho_{st}$. In particular the
identity is $\rho_1$, the inverse of $\rho_t$ is $\rho_{t^{-1}}$,
and $\rho_{g_\varphi}$ generates a dense subgroup. Multiplying
$M_\alpha(e_\varphi)$ on either side by $M_\alpha$ gives
$M_\alpha(\rho_{g_\varphi})$. In~\eqref{eq:tracking} the differences on
each coefficient tend to zero by~\eqref{eq:asymp-matrix}, and
contractivity gives both limits on $A$.

For $\lambda\ne1$, the character $t\mapsto t_\lambda$ has value
$\lambda$ at $g_\varphi$. By translation invariance its Haar integral
$I$ satisfies $I=\lambda I$, so $I=0$. The coordinate
$t_1$ is identically one. Thus integration of~\eqref{eq:rho-Fourier}
gives $P_{\alpha,1}=M_\alpha(\phi_\varphi)$, proving~\eqref{eq:barycentre}.
\end{proof}

In particular,
\begin{equation}\label{eq:idempotent-matrices}
 M_\alpha(e_\varphi)=\sum_{\lambda\in\sigma(M_\alpha)\cap\T}P_{\alpha,\lambda},
 \qquad M_\alpha(\phi_\varphi)=P_{\alpha,1}.
\end{equation}
Thus $e_\varphi=\phi_\varphi$ precisely when $\mathcal E_\varphi=\{1\}$, i.e.\
when $K_\varphi$ is trivial. By Proposition~\ref{prop:fourier-convergence}
this is equivalent to weak-$*$ convergence of the powers. For each $t\in K_\varphi$,
$\rho_t\star e_\varphi=\rho_t$ and $\rho_t\star\phi_\varphi=\phi_\varphi$.

For an irreducible walk $K_\varphi$ can be identified with the
quotient $K=\widehat{D_\varphi}$ of Theorem~\ref{thm:deterministic-factor}.
Indeed every $\lambda\in\mathcal E_\varphi$ is $\varphi(v)$ for some
$v\in D_\varphi$. Consequently $t\mapsto(v\mapsto t_{\varphi(v)})$ is
injective. It sends $g_\varphi^n$ to $\chi_\varphi^n$, so by continuity its
values are characters of $D_\varphi$ and its compact image is all of $K$.

A different result of Zhang \cite[Proposition~5.10]{Zhang2020}
bounds the order of a state invertible under convolution relative
to an idempotent. Applied to $\rho_{g_\varphi}$ it gives the following.

\begin{corollary}\label{cor:finite-relative-period}
For any random walk on a finite quantum group, $\mathcal K_\varphi$ is
cyclic of order $d\leq\dim A$. Writing $\rho^{(j)}=\rho_{g_\varphi^j}$
for $j\in\Z_d$,
\[
 \varphi^{\star(nd+j)}\longrightarrow\rho^{(j)}\ \text{in norm},\qquad
 e_\varphi=\rho^{(0)},\qquad \phi_\varphi=\frac1d\sum_{j=0}^{d-1}\rho^{(j)}.
\]
\end{corollary}
\begin{proof}
Put $u=\rho_{g_\varphi}$ and $v=\rho_{g_\varphi^{-1}}$. Then
$u\star e_\varphi=e_\varphi\star u=u$ and $u\star v=e_\varphi$.
Thus Zhang's result gives $u^{\star m}=e_\varphi$ for some
$1\leq m\leq\dim\widehat A=\dim A$, since the finite dual has the same vector space dimension. The cyclic subgroup generated
by $u$ is therefore closed and equals $\mathcal K_\varphi$. Now apply
\eqref{eq:tracking} and \eqref{eq:barycentre}, noting that weak-$*$
and norm convergence agree in finite dimension.
\end{proof}

This is \emph{asymptotic} periodicity. The terms tending to zero
in~\eqref{eq:asymp-matrix} can prevent exact periodicity, as in
the walk on $\widehat{S_3}$ below.

\subsection{The case of a Haar idempotent}\label{sec:relative}
The walk is always irreducible relative to $\mathbb S_{\phi_\varphi}$.
When does this amount to an irreducible walk on a quantum subgroup?
For the specified completion $A$, call $\phi$ a \emph{Haar idempotent} if
$\phi\circ q_{\mathrm u}=h_{\mathbb H}\circ\pi_{\mathrm u}$ for
a quantum subgroup morphism
$\pi_{\mathrm u}:\Cu(\G)\to\Cu(\HH)$.
Suppose first that there is a surjective unital $*$-homomorphism
$\pi:A\to\Cu(\HH)$ intertwining the coproducts and
$\phi=h_\HH\circ\pi$. Vaes's factorisation
\cite{Vaes2023} (see \cite[Proposition~6.6]{analysis}) gives
\[
 \qs{\phi}=\{\rho\circ\pi\mid\rho\in\States{\HH}\}.
\]
Here $\varphi\star\phi=\phi$ suffices for factorisation. For the
universal target see \cite[Remark~1.5]{analysis}.

\begin{corollary}\label{cor:relative-haar}
If $\phi_\varphi=h_{\mathbb H}\circ\pi$ as above, then
$\varphi=\varphi_{\mathbb H}\circ\pi$ for a unique state $\varphi_{\mathbb H}$
driving an irreducible walk on $\mathbb H$. The powers of $\varphi$
converge weak-$*$ to $\phi_\varphi$ if and only if $|\varphi_{\mathbb H}(v)|<1$
for every non-trivial group-like unitary $v$ of $\mathbb H$.
\end{corollary}
\begin{proof}
Apply Vaes's result to $\varphi\in\mathbb S_{\phi_\varphi}$. Since
$\varphi^{\star n}=\varphi_{\mathbb H}^{\star n}\circ\pi$, taking Ces\`aro
limits gives $\phi_{\varphi_{\mathbb H}}\circ\pi=h_{\mathbb H}\circ\pi$.
Surjectivity of $\pi$ gives uniqueness, $\phi_{\varphi_{\mathbb H}}=h_{\mathbb H}$
and equivalence of weak-$*$ convergence before and after pullback.
Apply Theorem~\ref{thm:compact-ergodic} on $\mathbb H$.
\end{proof}

If the subgroup morphism is given only on $C_{\mathrm u}(\G)$,
apply the corollary there. Explicitly,
\[
  (\varphi\circ q_{\mathrm u})^{\star n}=\varphi^{\star n}\circ q_{\mathrm u},
  \qquad
  \phi_{\varphi\circ q_{\mathrm u}}=\phi_\varphi\circ q_{\mathrm u}
               =h_\HH\circ\pi_{\mathrm u}.
\]
The resulting factorisation is $\varphi\circ q_{\mathrm u}
=\varphi_\HH\circ\pi_{\mathrm u}$. Surjectivity of $q_{\mathrm u}$
allows convergence to be checked after pullback. This does not require
$\pi_{\mathrm u}$ to descend to $A$.

If convergence to $\phi_\varphi$ fails, the deterministic quotient of $\mathbb H$
given by Theorem~\ref{thm:deterministic-factor} need not extend to
$\G$. For example, take $\nu=\delta_{(123)}$
on $S_3$. The Ces\`aro limit is Haar on $H=\langle(123)\rangle$.
The isomorphism $H\to\Z_3$ cannot extend to $S_3$, whose
abelianisation is $\Z_2$.

Without irreducibility, $D_\varphi$ is still a group and $\chi_\varphi$
a homomorphism by the same multiplicative domain argument. There is
a classical \emph{abelian} quotient of $\G$ on which $\varphi$ gives a
point mass away from the identity precisely when some $v\in D_\varphi$
has $\varphi(v)\ne1$. In one direction use a character separating the
point from the identity. In the other, $v$ generates the functions
on a finite cyclic group or the circle. Indeed $h(v^k)=0$ whenever
$v^k\ne1$, so the Haar distribution of $v$ has full support on
the corresponding group, and $\varphi$ restricts to evaluation at $\varphi(v)$.
The abelian hypothesis is essential. On $A_5$ a point mass away
from the identity is already deterministic on $A_5$ itself, although
$A_5$ has no non-trivial characters of degree one.

\begin{remark}
Even a largest such abelian quotient can fail to exist. On $C^*(S_3)$
put $\varphi(\lambda_s)=\operatorname{sgn}(s)$ for the canonical unitaries.
Here $\chi_\varphi(\lambda_s)=1$ for every even $s$.
Each transposition gives a copy of $C(\Z_2)$ on which $\varphi$ is a
point mass at the non-identity element. No commutative algebra
can contain two such copies since distinct transpositions do not commute.
\end{remark}

For non-Haar $\phi_\varphi$ there is no reduction to an irreducible walk
on a subgroup with this quasi-subgroup as its state space. Such a
factorisation would make the Ces\`aro limit after pullback a subgroup
Haar idempotent. The group $\mathcal K_\varphi$ still exists.
As the examples below show, a non-Haar Ces\`aro limit is compatible
both with an ambient cyclic quotient detecting the period and with
the absence of any non-trivial finite cyclic quotient.

\begin{remark}\label{rem:compression}
For a finite quantum group and an idempotent state $\phi$ with
support $p$, Franz--Skalski \cite[Corollary~4.2 and Theorem~4.4]{fs}
realise $\phi$ as Haar on a quantum subhypergroup. The algebra is
$pAp$ with unit $p$. Its coproduct $b\mapsto(p\otimes p)\Delta(b)(p\otimes p)$
is completely positive and coassociative, but need not be multiplicative.
The range of two-sided averaging by $\phi$ in
\cite[Lemmas~3.2--3.4 and Proposition~3.5]{Zhang2020} contains $1$
and in general differs from this corner.
\end{remark}

\section{Freslon's ergodic theorem for discrete group duals}\label{sec:discrete-duals}

Amaury Freslon \cite[\S3.1, Definition~3.1 and Proposition~3.1]{Freslon2021}
proved the ergodic theorem for the dual of a discrete group $\Gamma$,
possibly infinite. A normalised positive definite function $f$ on
$\Gamma$ is \emph{strict} if $|f(g)|<1$ for every $g\ne1_\Gamma$.
Its powers converge pointwise to $\mathbf1_{\{1_\Gamma\}}$ precisely
when $f$ is strict. Freslon showed that the obstruction is agreement
with a character on a non-trivial subgroup.

In the finite formulation \cite[\S5.3, Proposition~5.2]{McCarthy2021}
the subgroup must be allowed to be $\Gamma$ itself
\cite[Formalization Notes, item~4]{FormalPapers}. For example the
sign character of $\Z_2$ gives period two, and $\Z_2$ has no proper
non-trivial subgroup.

For $\G=\widehat\Gamma$ take $A=C_{\mathrm u}(\G)=C^*(\Gamma)$.
The canonical unitaries $\lambda_g$, $g\in\Gamma$, are precisely
the irreducible unitary representations of $\G$, up to equivalence.
Indeed, they are one-dimensional representations whose coefficients
already span $\mathcal O(\G)=\C[\Gamma]$. Thus
\[
 \Delta(\lambda_g)=\lambda_g\otimes\lambda_g,\qquad
 h(\lambda_g)=\mathbf1_{\{1_\Gamma\}}(g).
\]
Identify $\varphi\in\mathcal S(A)$ with the normalised positive definite
function $f(g)=\varphi(\lambda_g)$. Every such function gives a state on
the full group algebra. Since
\[
   (\rho\star\varphi)(\lambda_g)=\rho(\lambda_g)\varphi(\lambda_g),
      \qquad \varphi^{\star n}(\lambda_g)=f(g)^n ,
\]
density of $\C[\Gamma]$ in $A$ shows that weak-$*$ convergence of the powers is
precisely pointwise convergence on $\Gamma$.

Put
\[
 L=\{g\in\Gamma:|f(g)|=1\},\qquad \chi=f|_L,\qquad
 H=\{g\in\Gamma:f(g)=1\}.
\]
By the proof of Freslon's Proposition~3.1, $L$ is a subgroup,
$\chi$ is a character and $f$ is bimodular in the sense that
\[
 f(agb)=\chi(a)f(g)\chi(b)\qquad(a,b\in L,\ g\in\Gamma).
\]
In particular $H=\ker\chi$. The same data determine both idempotents
and the entire group of limit states in Theorem~\ref{thm:asymptotic-group}.

\begin{proposition}\label{thm:dual-model}
The two idempotents are $\phi_\varphi=\mathbf1_H$ and $e_\varphi=\mathbf1_L$.
The walk is irreducible if and only if $H=\{1_\Gamma\}$, and ergodic
if and only if $L=\{1_\Gamma\}$. With the discrete topology on
$\chi(L)$, the group of limit states is given by
\[
 K_\varphi=\widehat{\chi(L)},\qquad
 \rho_t(\lambda_g)=
 \begin{cases}
 t(\chi(g))&g\in L,\\
 0&g\notin L
 \end{cases}
 \qquad(t\in K_\varphi).
\]
\end{proposition}
\begin{proof}
The Ces\`aro averages of $f(g)^n$ tend to one for $g\in H$ and
to zero otherwise. The powers themselves tend to zero precisely
off $L$. The eigenvalues of modulus one are the elements of
$\chi(L)$, so $g_\varphi$ is the character $z\mapsto z$ of $\chi(L)$.
Regard $\widehat{\chi(L)}$ as a closed subgroup of $\T^{\chi(L)}$.
Its characters are the evaluations $t\mapsto t(z)$, $z\in\chi(L)$.
If such a character is trivial on $\langle g_\varphi\rangle$, then
$1=g_\varphi(z)=z$. Thus $\langle g_\varphi\rangle$ is dense in
$\widehat{\chi(L)}$. Applying Theorem~\ref{thm:asymptotic-group}
to the one-dimensional matrices $(f(g))$ gives the formula for
$\rho_t$. Taking $t$ to be the trivial character gives $e_\varphi$.
\end{proof}

For the examples below, any character $\chi$ of a subgroup $L$
extended by zero off $L$ gives a state. Write $f$ for the extension.
For $g_1,\ldots,g_n\in\Gamma$, grouping the $g_i$
according to the cosets $g_iL$ makes $(f(g_i^{-1}g_j))_{i,j}$
block diagonal. On writing $g_i=r\ell_i$ in one coset, the block is
$(\overline{\chi(\ell_i)}\chi(\ell_j))_{i,j}$, which is positive.

For the subgroup description of idempotents and the Haar criterion
for amenable $\Gamma$, see Franz--Skalski--Tomatsu
\cite[Theorem~3.7]{fst}. On $C^*(\Gamma)$
the criterion holds for arbitrary $\Gamma$.
\begin{proposition}\label{prop:dual-haar}
For $J\leq\Gamma$, $\mathbf1_J$ is a Haar idempotent if and only
if $J$ is normal in $\Gamma$.
\end{proposition}
\begin{proof}
For normal $J$, pull back Haar under
$C^*(\Gamma)\to C^*(\Gamma/J)$. Conversely suppose that
$\mathbf1_J=h_{\mathbb H}\circ\pi$ for a quantum subgroup
$\mathbb H$. Each $\pi(\lambda_g)$ is group-like, so its Haar
value is zero unless $\pi(\lambda_g)=1$. Thus $J$ is the kernel
of the group homomorphism $g\mapsto\pi(\lambda_g)$.
\end{proof}

\subsection{The periodic walk on \texorpdfstring{$\widehat{S_3}$}{the dual of S3}}
\label{subsec:dual-S3}
The periodic example in \cite[\S4.1]{McCarthy2021} illustrates
the distinction between the two idempotents. With the permutation
representation $P(g)e_i=e_{g(i)}$ on $\C^3$ and
$\xi=(1,-1,0)/\sqrt2$, the coefficients of the vector state
$f(g)=\langle\xi,P(g)\xi\rangle$ are
\[
\begin{array}{c|rrrrrr}
 g&1&(12)&(13)&(23)&(123)&(132)\\ \hline
 f(g)&1&-1&\tfrac12&\tfrac12&-\tfrac12&-\tfrac12
\end{array}
\]
Writing $s=(12)$ gives $H=\{1\}$ and $L=\langle s\rangle$.
The even powers tend to $\mathbf1_L$ and the odd powers to
$\chi\mathbf1_L$, where $\chi(s)=-1$. Hence the walk is
irreducible with asymptotic period two. The coefficient $2^{-n}$
at $(13)$ precludes exact periodicity. The average of the two limits
is $\phi_\varphi=h$, whereas their convolution identity
$e_\varphi=\mathbf1_L$ is non-Haar since $L$ is not normal. For example,
the coefficient indexed by $s$ belongs to the phase $-1$. Thus
\[
    \phi_\varphi(\lambda_s)=\tfrac12(1-1)=0,\qquad
    e_\varphi(\lambda_s)=1,\qquad
    e_\varphi(\lambda_{(13)})=0\ne1=\eps(\lambda_{(13)}).
\]
In particular the identity of the group of limit states is distinct
from the counit as well as from the Ces\`aro limit.

Put $v=\lambda_s$, $p_0=(1+v)/2$ and $p_1=(1-v)/2$.
As $v$ is a self-adjoint unitary, $p_0,p_1$ are orthogonal
projections with sum one. Since $T_\varphi(v)=-v$, the stochastic
operator interchanges them. From $\Delta(v)=v\otimes v$,
\[
 \begin{aligned}
 \Delta(p_0)&=\tfrac12(1\otimes1+v\otimes v)
             =p_0\otimes p_0+p_1\otimes p_1,\\
 \Delta(p_1)&=\tfrac12(1\otimes1-v\otimes v)
             =p_0\otimes p_1+p_1\otimes p_0.
 \end{aligned}
\]
Thus $\operatorname{span}\{p_0,p_1\}\cong C(\Z_2)$ is a Hopf
$*$-subalgebra, with $\varepsilon(p_0)=\varphi(p_1)=1$. On this
quotient the image of the driving state is the point mass at the
non-identity element. The support of $e_\varphi$ is $p_0$, as is
seen by checking $e_\varphi(a)=2h(p_0ap_0)$ on the $\lambda_g$.
This projection need not be central. Indeed,
\[
 \lambda_{(23)}p_0\lambda_{(23)}^*
 =\frac{1+\lambda_{(13)}}2\ne p_0.
\]

To find the kernel of this cyclic morphism impose $v=1$.
All the transpositions are conjugate to $s$ and together generate
$S_3$. Thus the resulting map is the counit
$C^*(S_3)\to\C$ and the kernel quantum subgroup is trivial.
In particular,
\[
 \{a\in C^*(S_3):(\id\otimes\varepsilon)\Delta(a)=a\otimes1\}
 =C^*(S_3).
\]
The full coinvariant algebra is strictly larger than the
two-dimensional Hopf algebra above.

Now take $e_\varphi$ itself as driving state. Its powers are constant,
so the walk is reducible. Yet if $e_\varphi$ factors through a quantum
subgroup via $\pi$, the kernel of $g\mapsto\pi(\lambda_g)$ is a
normal subgroup of $S_3$ contained in $L$, hence trivial. The six
images are distinct group-like unitaries and therefore linearly
independent by Haar orthogonality. Thus $\pi$ is injective. In the notation of
Corollary~\ref{cor:generated} this gives
\[
  \HI(\pi_{e_\varphi})=\widehat{S_3},\qquad
  \qs{e_\varphi}\subsetneq\mathcal S(C^*(S_3)).
\]
Thus the full Hopf image does not imply irreducibility. This example
uses only a finite group.

\smallskip\noindent
\emph{The pure state in \cite[\S4.3.1]{McCarthy2021}.}
The second example needs a correction to the coefficients of the
three-cycles \cite[Formalization Notes, item~2]{FormalPapers}.
Write $r=(123)$, $\zeta=e^{2\pi i/3}$, let $R(s)$ interchange the
two standard basis vectors and put $R(r)=\operatorname{diag}
(\zeta,\overline\zeta)$. For $\xi=(1,\sqrt2)/\sqrt3$ the corrected
coefficients of $q(g)=\langle\xi,R(g)\xi\rangle$ are
\[
 q(s)=\frac{2\sqrt2}{3},\quad q(sr)=q(sr^2)=-\frac{\sqrt2}{3},
 \qquad q(r)=\overline{q(r^2)}
 =\frac{\zeta+2\overline\zeta}{3}=-\frac12-\frac{i\sqrt3}{6}.
\]
Thus the two three-cycle coefficients are
$e^{\mp5\pi i/6}/\sqrt3$. The $i$ missing in the preprint is
necessary since $q(r^{-1})=\overline{q(r)}$.
The two eigenspaces of $R(r)$ are interchanged by $R(s)$, so $R$ is
irreducible. This gives a pure state with minimal support.
All five moduli are strictly less than one, so the walk is ergodic.
Minimal support on a quotient, here the quotient by the trivial
subgroup, is therefore insufficient for a coset obstruction.

The correction to the assertion following (13) in
\cite[\S5.1]{McCarthy2021} is explained in
\cite[Formalization Notes, item~3]{FormalPapers}. Indeed
$C^*(S_3)\cong\C\oplus\C\oplus M_2(\C)$ has two scalar summands
and a single matrix summand of size two. That algebra decomposition
alone cannot preclude an ergodic pure state. The argument using (13)
requires the stated inclusions for the coproduct.

\subsection{Which of the idempotents are Haar?}\label{subsec:nonhaar-cyclic}
All four possibilities occur with asymptotic period two. Apart from
the preceding periodic example, take the non-trivial character of
$L/H\cong\Z_2$, pull it back to $L$ and extend by zero. In the table
$V_4$ denotes the Klein four-group in $A_4$, and $\Z_2$ is written
multiplicatively.
\[
\begin{array}{c|cc|cc}
 \Gamma& L&H&e_\varphi&\phi_\varphi\\ \hline
 \Z_2&\Z_2&\{1\}&\text{Haar}&\text{Haar}\\
 S_3&\langle s\rangle&\{1\}&\text{non-Haar}&\text{Haar}\\
 A_4&V_4&\langle(12)(34)\rangle&\text{Haar}&\text{non-Haar}\\
 S_3\times\Z_2&\langle s\rangle\times\Z_2&
       \langle s\rangle\times\{1\}&\text{non-Haar}&\text{non-Haar}
\end{array}
\]
The entries follow by testing normality in $\Gamma$. In particular,
conjugation in $A_4$ permutes the three non-identity elements of
$V_4$ transitively. In the last row, for $t$ the non-identity element
of $\Z_2$, the central group-like unitary $\lambda_{(1,t)}$ has
value $-1$. Indeed,
\[
 C^*(S_3\times\Z_2)\cong C^*(S_3)\otimes C^*(\Z_2),\qquad
 \lambda_{(1,t)}\longmapsto 1\otimes\lambda_t.
\]
The direct product projection onto $\widehat{\Z_2}
\cong\Z_2$ detects the full period and is a quotient by a normal
quantum subgroup, even though $\phi_\varphi$ is non-Haar.

Finally let $\Gamma=F_2=\langle a,b\rangle$ be free, and extend
$\chi(a^j)=(-1)^j$ by zero off $\langle a\rangle$. The powers
alternate between $f$ and $\mathbf1_{\langle a\rangle}$, with
$\phi_\varphi=\mathbf1_{\langle a^2\rangle}$. Neither subgroup is
normal. An inclusion $C(\Z_d)\to C^*(F_2)$ preserving coproducts
would send a generating character to a group-like unitary of
order $d$. As $F_2$ is torsion-free this forces $d=1$. The
circle quotient given by $z\mapsto\lambda_a$ nevertheless carries
the driving state to the point mass at $-1$.

\section{Random walks on quantum permutation groups}\label{sec:quantum-examples}

Return to the fundamental magic unitary $u$ of Section~\ref{ss:groups}.
The characters of the algebra $\Cu(S_N^+)$ are precisely the $N!$
evaluations $\ev_\sigma$, since the scalar magic unitaries are the
permutation matrices. What are the group-like unitaries?

\begin{corollary}\label{prop:sn-no-grouplikes}
For $N\geq4$ the only one-dimensional unitary representation of the
\emph{quantum group} $S_N^+$ is the trivial representation.
Every irreducible random walk on $S_N^+$ is ergodic.
\end{corollary}
\begin{proof}
By Banica's fusion theorem \cite[Theorem~4.1]{Banica1999}, the
irreducible representations are $r_0=1,r_1,r_2,\ldots$, where
$u\cong 1\oplus r_1$ and
$r_1\otimes r_k\cong r_{k-1}\oplus r_k\oplus r_{k+1}$ for $k\geq1$.
Their dimensions satisfy
\[
 d_0=1,\qquad d_1=N-1,\qquad
 d_{k+1}-d_k=(N-3)d_k-d_{k-1}\geq d_k-d_{k-1}.
\]
Thus the dimensions are strictly increasing. There is no non-trivial
group-like unitary and Theorem~\ref{thm:compact-ergodic} applies on
any completion.
\end{proof}

Consequently for $N\geq4$ the only obstruction to convergence to
Haar on $S_N^+$ is membership in a proper quasi-subgroup.
On the universal algebra, for example, $\psi_r$ in \eqref{eq:origin} satisfies
\[
   \phi_{\psi_r}=\phi_r\ne h_{S_N^+},\qquad
   \HI(\pi_{\psi_r})=\HH_{\phi_r}=\langle S_N,\widehat{S_{2^r-1}}\rangle
\]
by Proposition~\ref{prop:loss}, \eqref{eq:single} and
Proposition~\ref{prop:toggle}. The ordinary powers converge to
$\phi_r$ by the positivity calculation in Proposition~\ref{prop:loss},
irrespective of the size of the join.

\begin{remark}
Corollary~\ref{prop:sn-no-grouplikes} holds also for $O_N^+$, $N\geq2$,
where $d_0=1$,
$d_1=N$ and $d_{k+1}=Nd_k-d_{k-1}$ \cite[Theorem~1]{Banica1996}.
For $SU_q(2)$ and $SO_q(3)$, $0<q<1$, the dimensions are $k+1$
and $2k+1$, respectively, for $k\geq0$
\cite[Sections~2.3.3 and 2.4]{fst}.
\end{remark}

For the remainder of this section take $A=C_{\mathrm u}(S_N^+)$.

Recall from Definition~\ref{def:quantum} that the truly quantum
mass of $\rho\in\mathcal S(A)$ is $\omega_\rho(p_Q)$, where
$p_Q=1-\sum_{\sigma\in S_N}p_\sigma$ and $p_\sigma$ is the support
of $\ev_\sigma$.

Both examples below use a quantum subgroup given by a surjective
morphism $\pi:A\to B$ with $\dim B<\infty$. A character of $B$ pulls back to
a character of $A$. An irreducible representation of $B$ of dimension
greater than one remains irreducible on composing with $\pi$, since
the image algebra is unchanged. Its normal extension annihilates each
$p_\sigma$. Indeed these projections are central, so a non-zero image
would be the identity, forcing the representation to factor through
$p_\sigma A^{**}=\C p_\sigma$. Thus its unit vector states pull back
to pure, truly quantum permutations.

\subsection{The Kac--Paljutkin example}\label{subsec:kp}
Pal's idempotents \cite{pal} on the Kac--Paljutkin quantum group
$G_0$ were considered in \cite[\S3.1.2]{McCarthy2021}. For a pure state
on the matrix summand, \cite[\S5.1]{McCarthy2021} explains why
successive powers alternate between the matrix and scalar summands.
To identify the two limit states, use the magic unitary for
$G_0\leq S_4^+$ in \cite[Example~4.7, (4.6)]{state}. In that notation
\[
 C(G_0)=\C f_1\oplus\C f_2\oplus\C f_3\oplus\C f_4\oplus M_2(\C).
\]
Write $f^i,E^{ij}$ for the dual basis to the scalar units $f_i$ and
matrix units $E_{ij}$. Put $\varepsilon=f^1$, $a=f^4$ and
$\varphi_0=E^{11}$. Here $a$ corresponds to $(12)(34)$.
By \cite[Example~2.5]{analysis}, the convex hull of
$\varepsilon,a,\varphi_0$ is closed under convolution. Two
evaluations suffice to distinguish the states in this convex hull.

\begin{example}[The powers of $E^{11}$]\label{prop:kp-exact}
The walk driven by $\varphi_0$ has period two. Its convolution table is
\[
\begin{array}{c|ccc}
 \star&\varepsilon&a&\varphi_0\\ \hline
 \varepsilon&\varepsilon&a&\varphi_0\\
 a&a&\varepsilon&\varphi_0\\
 \varphi_0&\varphi_0&\varphi_0&\tfrac12(\varepsilon+a)
\end{array}
\]
For $F=\sum_{i=1}^4f_i$ and
$X=f_1+f_2$ a state $s\varepsilon+ta+(1-s-t)\varphi_0$ takes values
$s+t$ on $F$ and $s$ on $X$. Write $I_2=1-F$. In the magic unitary of \cite[(4.6)]{state}, $X=u_{11}$, $F=u_{11}+u_{12}$,
$u_{13}=p$ and $u_{31}=p^{\mathsf T}$ with
$p=\tfrac12\left(\begin{smallmatrix}1&e^{-i\pi/4}\\e^{i\pi/4}&1\end{smallmatrix}\right)$.
The row and column formulas give
\begin{align*}
 \Delta(F)&=F\otimes F+I_2\otimes I_2,\\
 \Delta(X)&=X\otimes X+(F-X)\otimes(F-X)
       +p\otimes p^{\mathsf T}+(I_2-p)\otimes(I_2-p^{\mathsf T}).
\end{align*}
Indeed $u_{k1}+u_{k2}$ is $F$ for $k=1,2$ and $I_2$ for $k=3,4$.
The first formula gives zero on applying either $a\otimes\varphi_0$ or
$\varphi_0\otimes a$, so both products are $\varphi_0$. Applying
$\varphi_0\otimes\varphi_0$ gives one on $\Delta(F)$ and
$1/4+1/4=1/2$ on $\Delta(X)$, proving the last entry. Finally $a\star a=\varepsilon$ as
$(12)(34)$ has order two.

Thus odd powers are $\varphi_0$ and even powers are the Haar idempotent
$e_{\varphi_0}=(\varepsilon+a)/2$ of the two-element subgroup.
Their Ces\`aro limit is one of Pal's two non-Haar idempotents,
\[
 \phi_{\varphi_0}=\tfrac14 f^1+\tfrac14 f^4+\tfrac12 E^{11},
 \qquad p_{\phi_{\varphi_0}}=f_1+f_4+E_{11}.
\]
To apply the null space criterion \cite[Theorem~4.5]{fs},
take $x=E_{12}$. Then $\phi_{\varphi_0}(x^*x)=0$
and $\phi_{\varphi_0}(xx^*)=1/2$. Nevertheless $F-I_2$ is group-like by
the formula for $\Delta(F)$, and $\varphi_0(F-I_2)=-1$.

Pulling back to $S_N^+$, $N\geq4$, by fixing any extra labels gives
alternately a truly quantum and a classically random permutation.
By the compact criterion \cite[Theorem~3.3]{fst} the Ces\`aro limit
remains non-Haar, since any lift of $x$ gives the same two values.
The cyclic quotient of $G_0$ cannot extend to $S_N^+$ by
Corollary~\ref{prop:sn-no-grouplikes}.
\end{example}

\subsection{The first classically random power}\label{subsec:higher-classical-powers}
Suppose that a truly quantum permutation has a classically random
convolution power, and let $k_0$ be the least such exponent.
By \cite[Corollary~5.14]{analysis} the classically random powers
occur at the multiples of $k_0$ and all other powers are truly quantum.
The question immediately following that corollary asks whether $k_0$
can be greater than two.

\begin{theorem}\label{thm:all-classical-periods}
For every integer $m\geq2$ there is a pure, truly quantum permutation
$\varphi\in\mathcal S(C_{\mathrm u}(S_4^+))$ with $k_0=m$. More precisely,
\[
 \omega_{\varphi^{\star k}}(p_Q)=
 \begin{cases}0&\text{if }m\mid k,\\1&\text{otherwise},\end{cases}
 \qquad k\geq1.
\]
The convolution period is $2m$ and $\phi_\varphi$ is the Haar idempotent
of a proper quantum subgroup. There is also a pure example with
$k_0$ and the period both equal to three.
\end{theorem}
\begin{proof}
For $n\geq3$ let $\Gamma_n=\langle r,s\mid r^n=s^2=1,\ srs=r^{-1}\rangle$
be the dihedral group of order $2n$. To realise its dual as a quantum
subgroup of $S_4^+$, take the involutions $a=s$, $b=sr$, and put
$P=(1+\lambda_a)/2$, $Q=(1+\lambda_b)/2$ in $C^*(\Gamma_n)$.

Use the two blocks $V=\operatorname{diag}(B(P),B(Q))$ of
\eqref{eq:magic}, as in \cite[proof of Theorem~3.3, (3.5)]{state}.
Both $P$ and $Q$ are projections, since $s^2=(sr)^2=1$. Thus $V$ is magic.
For the first block,
\[
 \begin{aligned}
 \Delta(P)&=\tfrac12(1\otimes1+\lambda_a\otimes\lambda_a)
            =P\otimes P+(1-P)\otimes(1-P),\\
 \Delta(1-P)&=P\otimes(1-P)+(1-P)\otimes P.
 \end{aligned}
\]
The same identities hold for $Q$. Off the two blocks both sides of
$\Delta(V_{ij})=\sum_k V_{ik}\otimes V_{kj}$ vanish. Thus
$u_{ij}\mapsto V_{ij}$ preserves the coproduct. Its image contains
$\lambda_a=2P-1$ and $\lambda_b=2Q-1$. As $ab=r$, this gives a
surjection $\pi_n:C_{\mathrm u}(S_4^+)\to C^*(\Gamma_n)$.

Put $\zeta=\exp(2\pi i/n)$. Consider the representation
\[
 R(r)=\begin{pmatrix}\zeta&0\\0&\zeta^{-1}\end{pmatrix},\qquad
 R(s)=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
These matrices satisfy $R(s)^2=R(r)^n=I$ and
$R(s)R(r)R(s)=R(r)^{-1}$. The representation is irreducible since
$R(s)$ interchanges the two distinct
eigenspaces of $R(r)$. Hence the vector state given by
$f(g)=\langle e_1,R(g)e_1\rangle$ pulls back to a pure, truly
quantum permutation $\varphi=f\circ\pi_n$. Now
$R(r^j)e_1=\zeta^j e_1$ and $R(r^js)e_1=\zeta^{-j}e_2$.
Taking pointwise powers gives
\begin{equation}\label{eq:dihedral-powers}
 f^{\star k}(r^j)=\zeta^{kj},\qquad f^{\star k}(r^js)=0,
 \qquad \varphi^{\star k}=f^{\star k}\circ\pi_n.
\end{equation}
If $\zeta^k\neq\zeta^{-k}$, replacing $\zeta$ by $\zeta^k$ in $R$
again gives an irreducible representation and $\varphi^{\star k}$ is
truly quantum. Otherwise $c=\zeta^k=\pm1$. The rotation matrix is now scalar
and the lines through $e_1+e_2$ and $e_1-e_2$ give the two characters
$\alpha_\pm$ with $\alpha_\pm(r)=c$, $\alpha_\pm(s)=\pm1$.
On rotations both take the value $c^j$ and on reflections their
values cancel. Hence
\[
 f^{\star k}=\tfrac12(\alpha_++\alpha_-).
\]
The pullback is classically random precisely when $\zeta^{2k}=1$,
that is, when $n\mid 2k$.

By \eqref{eq:dihedral-powers} the period is $n$, since evaluation
at $\lambda_r$ rules out any smaller period and $\pi_n$ is onto.

The coefficients on reflections vanish throughout. On rotations
the average is
\[
       \frac1n\sum_{k=1}^n\zeta^{kj}=
          \begin{cases}1&j=0\bmod n,\\0&j\ne0\bmod n.\end{cases}
\]
Only the identity survives, so $\phi_\varphi$ is the Haar idempotent of $\widehat{\Gamma_n}$.
This subgroup is proper since $C^*(\Gamma_n)$ is finite-dimensional
and $C_{\mathrm u}(S_4^+)$ is infinite-dimensional
\cite[Theorem~3.3]{state}.

Taking $n=2m$ gives $k_0=m$. Taking $n=3$ gives $\Gamma_3\cong S_3$,
with $f^{\star3}=(\varepsilon+\operatorname{sgn})/2$ and both
$k_0$ and the period equal to three.
\end{proof}

The accumulation at one in the five-point example of
\cite[Example~5.11]{analysis} therefore occurs already on four points.
\begin{corollary}\label{cor:chi-four}
For every integer $m\geq2$ there is a Haar idempotent $\phi$ on
$C_{\mathrm u}(S_4^+)$ such that $\omega_\phi(p_Q)=1-1/m$.
\end{corollary}
\begin{proof}
For $n=2m$ the classically random powers in the first period occur
at $k=m$ and $k=2m$. Averaging all $2m$ states gives the Haar
idempotent $\phi=\phi_\varphi$ with truly quantum mass $(2m-2)/(2m)$.
\end{proof}

In fact, all the powers in \eqref{eq:dihedral-powers} have the same
Birkhoff slice $\Phi(\varphi^{\star k})$. Both $a$ and $b$
are reflections, so every non-zero entry of $V$ has expectation $1/2$.
The product $(2u_{11}-1)(2u_{33}-1)$, on the other hand, has expectation
$\zeta^k$ and distinguishes all $n$ states.

\section*{Declaration of generative AI and AI-assisted technologies
\mbox{in the manuscript preparation process}}
The starting points of this work are the author's finite ergodic
theorem and question about cyclic partitions \cite{McCarthy2021},
the generation question in \cite{state}, and the study of Pal sets,
quasi-subgroups and wave-function collapse in \cite{analysis}.
The author proposed extending the finite ergodic theorem by means of
quasi-subgroups and group-like unitaries. He asked ChatGPT to investigate
periodicity, cyclic quotients, Haar and non-Haar limits, and examples.
In parallel with work on maximality he asked ChatGPT to investigate
exotic quasi-subgroups, the distinction between the two notions of
generation and the effect of measurement.

Under the author's direction, ChatGPT developed the punctured-cube
construction and its proofs, the entry criterion and the arguments
relating measurement closure to GNS Hopf images. It also developed the
compact ergodic and cyclic quotient arguments, the description of the
limit states by their coefficients, and examples and counterexamples.
It compared results with the literature, carried out mathematical and
computational checks, and drafted the two manuscripts and the present
combined text. The formalisation cited in \cite{FormalPapers} concerns
the earlier finite paper. Its notes were consulted for corrections.

The author directed the investigations through successive questions,
considered the results, reviewed drafts and decided on the scope and
notation. He chose to combine the manuscripts because generation by
convolution is precisely the issue in deciding irreducibility. Separate
arguments for generation as a quantum subgroup in the examples have
been set aside in view of the proposed proof in \cite{virtual}.
An initial version may appear on Hexagon. The new arguments still
await the author's complete personal verification. He intends to check the proofs and references and revise
the manuscript before submission to the arXiv or a journal.

\renewcommand{\bibliofont}{\fontsize{10}{11.8}\selectfont}

\end{document}